\PassOptionsToPackage{hyperfootnotes=false}{hyperref}
\IfFileExists{stix.sty}{}{\RequirePackage{fix-cm}}
\documentclass[a4paper,fleqn]{cas-sc}
\IfFileExists{stix.sty}{%
  \ifdefined\pdfmapfile\pdfmapfile{=stix.map}\fi
}{\usepackage{mathptmx}}
\IfFileExists{t1lmss.fd}{}{}
\IfFileExists{t1lmtt.fd}{\renewcommand{\ttdefault}{lmtt}}{\renewcommand{\ttdefault}{pcr}}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{mathtools,amsthm}
\usepackage{microtype,needspace}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\usepackage{bookmark}
\hypersetup{bookmarksnumbered,bookmarksdepth=3,pdfdisplaydoctitle,pdflinkmargin=0pt,
    pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type IV: Effective enumeration and classification in small rank},pdfauthor={Yang Shen},
    pdfsubject={Vertex operator algebras},pdfkeywords={Vertex operator algebra, Effective classification, Finite presentation, Field of definition, Higher Zhu algebra, Intertwining operator, Braided fusion category}}
\ExplSyntaxOn
\keys_set:nn { stm / mktitle } { nologo = true }
\cs_set:Npn \__first_footerline: { \mbox{} }
\cs_set_eq:NN \JournalPrintOrcid \printorcid
\RenewDocumentCommand \printorcid { }
  { \seq_if_empty:NF \g_stm_orcid_seq { \JournalPrintOrcid } }
\RenewDocumentEnvironment { Abstract } { o }
  {
    \par\noindent
    \box_use:N \g_stm_key_box
    \hfill
    \begin{minipage}[t]{.65\textwidth}
    \noindent\IfNoValueTF{#1}{\abstractname}{#1}\par
    \vskip -4pt
    \noindent\rule{\linewidth}{.2pt}\par
    \footnotesize
    \setlength{\mathindent}{0pt}
    \setlength{\abovedisplayskip}{4pt}
    \setlength{\belowdisplayskip}{4pt}
    \setlength{\abovedisplayshortskip}{3pt}
    \setlength{\belowdisplayshortskip}{3pt}
    \setlength{\parindent}{1.5em}
    \ignorespaces
  }
  { \par\end{minipage}\par }
\ExplSyntaxOff
\AtBeginDocument{%
 \setlength{\bibsep}{3pt plus 1pt minus 1pt}}
\AtBeginEnvironment{thebibliography}{\interlinepenalty=10000}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\makeatletter
\newcommand{\reserveheading}[1]{%
  \BeforeBeginEnvironment{#1}{\if@nobreak\else\Needspace{5\baselineskip}\fi}}
\forcsvlist{\reserveheading}{theorem,proposition,lemma,corollary,definition,example,remark}
\makeatother
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\vac}{\mathbf 1}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}
\newcommand{\sh}{\mathsf S}
\newcommand{\tht}{\mathsf T}

\newcommand{\id}{\mathrm{id}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\proj}{\operatorname{pr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\e}{\varepsilon}
\newcommand{\duals}{\C[\e]/(\e^2)}

\newcommand{\technicalappendix}{%
  \appendix
  \renewcommand{\thetheorem}{\Alph{section}.\arabic{theorem}}%
  \renewcommand{\thesubsection}{\Alph{section}.\arabic{subsection}}%
}
\newcommand{\compref}[3]{\href{https://hexagonmath.org/pdf/2612.07761v2\#page=#2}{#3}}
\begin{document}

\shorttitle{IV: Effective enumeration and classification in small rank}
\shortauthors{Y. Shen}
\title[mode=title]{Finiteness and deformation rigidity\texorpdfstring{\\}{ }%
of regular vertex operator algebras of CFT type}
\title[mode=sub,size=\Large,color=black]{IV: Effective enumeration and classification in small rank}
\author[1]{Yang Shen}
\cormark[1]
\ead{2411837@tongji.edu.cn}
\affiliation[1]{organization={School of Mathematical Sciences, Tongji University},
  addressline={1239 Siping Road},city={Shanghai},postcode={200092},country={China}}
\cortext[cor1]{Corresponding author}

\begin{abstract}
Given an integer $D\ge1$, we give a terminating algorithm that lists, without repetition up to isomorphism, all regular vertex operator algebras $V$ of CFT type with $\dim(V/C_2(V))\le D$. It constructs finite presentations, simple modules and bases of intertwining operators over a common number field and computes the braided module categories up to equivalence. With at most three simple modules, the only numerical input needed is a rational upper bound on the effective central charge, or on the central charge in the strongly rational case. When the category of modules is weakly group-theoretical, a charge bound of the same kind and an upper bound on the number of distinct lowest weights modulo integers suffice at arbitrary rank. The proof combines finite realization tests for singular products and truncated modules with a semisimplicity test and elimination of the isomorphism relation. We also enumerate conformal extensions and finite group actions under explicit bounds.
\end{abstract}

\begin{keywords}
Vertex operator algebra \sep
Effective classification \sep
Finite presentation \sep
Field of definition \sep
Higher Zhu algebra \sep
Intertwining operator \sep
Braided fusion category
\MSC[2020]{17B69, 18M20, 68W30, 81T40}
\end{keywords}
\maketitle
\hypersetup{pdfauthor={Yang Shen},pdfsubject={Vertex operator algebras},
  pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type IV: Effective enumeration and classification in small rank},pdfkeywords={Vertex operator algebra, Effective classification, Finite presentation, Field of definition, Higher Zhu algebra, Intertwining operator, Braided fusion category}}

\bookmark[dest=Doc-Start,level=0]{Selected results}
\newcommand{\resultbookmark}[2]{%
  \bookmark[dest=\getrefbykeydefault{#1}{anchor}{Doc-Start},level=1]%
    {\getrefnumber{#1}\space #2}}
\resultbookmark{thm:arithmetic}{Enumeration from a quotient dimension bound}
\resultbookmark{cor:fulltrunc}{Extending homomorphisms from truncations}
\resultbookmark{thm:algcat}{Computing the braided category}
\resultbookmark{cor:inputsearch}{Finding a presentation from low products}
\resultbookmark{thm:embedding}{The scheme of graded embeddings}
\resultbookmark{thm:extlist}{Conformal extensions and finite groups}
\resultbookmark{thm:wgt}{Weakly group-theoretical module categories}
\resultbookmark{thm:ranktwo}{Rank two}
\resultbookmark{thm:rankthree}{Rank at most three}
\resultbookmark{cor:smallvanish}{Vanishing for selected small ranks}
\resultbookmark{thm:doublefib}{Two equal Fibonacci factors}
\resultbookmark{thm:finitecheck}{The test for singular products}
\resultbookmark{thm:modtest}{The test for truncated modules}
\bookmarksetup{startatroot}

\section{Introduction}

Suppose a finite collection of states and their singular products are given by structure constants. Can one decide whether they generate a simple vertex operator algebra? Even after constructing the algebra, one must still recognize regularity, find its simple modules and decide when two sets of structure constants give the same object. These questions are needed to turn a finiteness theorem into a terminating enumeration.

\subsection{Inputs and outputs}

A vertex operator algebra (VOA) of CFT type over $\C$ is nonnegatively graded with $V_0=\C\vac$. It is regular if every weak module is a direct sum of irreducible ordinary modules. For CFT type, this is equivalent to rationality and $C_2$-cofiniteness and implies simplicity \cite{ABD,SY}. We call such a regular VOA strongly rational if it is self-contragredient. Write $\omega$ for the conformal vector, $L(n)=\omega_{n+1}$ and $T=L(-1)$. With $Y(a,z)=\sum_m a_m z^{-m-1}$ put
\[
 R_V=V/C_2(V),\qquad C_2(V)=\operatorname{span}\{a_{-2}b\}.
\]
Write $r(V)$ for the number of simple modules up to isomorphism, $h_i$ for their lowest conformal weights, and $c_{\rm eff}=c-24\min_i h_i$ for the effective central charge. The homogeneous space of weight $s$ in a module $M$ is $M_s$. For a simple module of lowest weight $h_M$ we put $M(j)=M_{h_M+j}$ for $j\in\Z_{\ge0}$ and write $M^\prime$ for its contragredient. A positive VOA has $h_i>0$ for every nonvacuum label. The term holomorphic here means that $V$ itself is the only simple ordinary module up to isomorphism.

Our general input is just an integer $D$ bounding $\dim R_V$. We compute a finite list of representatives, defined over a number field, together with their simple modules, the mode maps and the coefficients of intertwining operators in any requested weights (\cref{thm:arithmetic}). All isomorphism classes in the statement are taken over $\C$. The following are sufficient inputs for some classes. Charge bounds in the table are rational upper bounds.

\begin{center}
\small
\begin{tabular}{@{}p{.52\linewidth}@{\hspace{.035\linewidth}}p{.435\linewidth}@{}}
\hline
Class of VOAs & Input\\
\hline
Strongly rational holomorphic & Central charge $c$\\[3pt]
Regular, $r(V)\le3$ & Bound on $c_{\rm eff}$\\[3pt]
Strongly rational, $r(V)\le3$ & Bound on $c$\\[3pt]
Regular with weakly group-theoretical module category & Bounds on $c_{\rm eff}$ and on the number of distinct $h_i+\Z$\\
\hline
\end{tabular}
\end{center}

For the first row use \compref{thm:c2}{7}{Theorem~II.1.1}. The other rows follow from \cref{thm:rankthree,thm:wgt}. In the last row a bound on $c$ suffices in place of the one on $c_{\rm eff}$ for strongly rational VOAs. The restriction on the category in this row is material. Although \compref{thm:regular}{45}{Theorem~I.6.1} gives finiteness for bounded $c_{\rm eff}$ and rank in general, that proof supplies no algorithm for finding $D$ from these two bounds alone.

The matrices of the associator require a distinction. For the chosen intertwining bases we give certified approximations to the fusing matrices and compute the exchange matrices exactly. After complex changes of bases we compute a number-field model of the braided category (\cref{thm:algcat}). We do not assert that the changes of bases are algebraic.

\subsection{Why the search stops}

First we bound the number and weights of generators. For the finite test \compref{eq:dimensiontest}{44}{(I.5.17)} and for the rationality test we use
\[
 \begin{aligned}
 B_D&=\min\{2^{D-1},\lfloor 4(1.565)^D\rfloor\},\\
 H_D&=\lceil 5D(D-1)/48\rceil .
 \end{aligned}
\]
In particular $\dim R_V\le D$ can be checked through weight $B_{D+1}$, and then $R_V$ vanishes above $B_D$. The second number bounds the differences of lowest weights needed for the rationality test. The presentation in \cref{prop:presentation} controls which relations must be imposed.

Second, \cref{thm:finitecheck} tests the singular products, allowing relations between negative words. The test uses an auxiliary conformal grading. The original grading is recovered before testing the quotient dimension and rationality. The module test in \cref{thm:modtest} and the algebra of paths between levels give the semisimplicity criterion of \cref{prop:ratpaths}. This also recovers the full list of simple modules used in \cref{prop:computeio}. The Verlinde formula determines when enough equations have been imposed on intertwining operators.

Finally, both the admissible parameters and the isomorphism relation are constructible on finitely many strata. Quantifier elimination decides whether there is a class not yet represented. Whenever there is one, we take an algebraic point representing such a class. Finiteness at fixed $D$ proves termination without any prior count of the classes.

\subsection{Other ways to specify an object}

If the input is a low-weight table known to occur in a class covered by a reconstruction theorem, we can find a presentation without a supplied bound $D$ (\cref{cor:inputsearch}). For a marked conformal extension or a group action one must also control changes of the embedding. We use smoothness and finiteness of the orbits in \cref{thm:embedding} to obtain \cref{thm:extlist,cor:actionlist}. The small-rank arguments in \cref{sec:fusionlow,sec:threebounds} instead obtain a bound on $D$ from trace estimates. The case of two equal Fibonacci factors in \cref{sec:doublefib} shows how to proceed when distinct labels have the same twist.

\emph{Relation to the preprint.}
This article contains the enumeration and small-rank results of Sections~19--22, 25--27 and Appendices~A--B of \cite{Parent}, together with the smooth-fiber application of Corollary~C.11. The general finiteness, presentation and lifting results are in article~I \cite{ShenI}, the low-weight and trace estimates in article~II \cite{ShenII}, and the results on the original grading, extensions and path algebras in article~III \cite{ShenIII}. A Roman prefix gives the article number in this series. The reference uses the statement and numbering of that article. In the standalone PDF the link locates the related argument in \cite{Parent}, where some bounds and hypotheses differ.

For \cref{thm:finitecheck} we test symmetry and decay through $2N$ and use scalar collision tests beyond this range. For the module test in \cref{thm:modtest} we scale several points together, first about zero and then about a collision point. This reduces the weight bound $B(2N+4B+6)$ of Appendix~B of \cite{Parent} to at most $B(\lfloor\sqrt{8N+1}\rfloor+4B+2)$, with a further saving for large $B$ relative to $N$. In \cref{thm:doublefib} two estimates with the same leading coefficient improve the weight bound on $R_V/([\omega])$ from $39c+298$ to $15c+122$. The rank-five case of \cref{cor:smallvanish} uses the four-value form of the spectral criterion in article~I.

\section{Effective classification and fields of definition}\label{sec:arithmetic}

We now give an algorithm. It applies with a dimension bound for $R_V$ as the only input, so no central charges, ranks or conformal weights have to be specified. For strongly rational holomorphic VOAs the explicit dimension bound of \compref{thm:c2}{7}{Theorem~II.1.1} makes it possible to start with the central charge alone. No practical estimate on the running time is intended.

\begin{theorem}\label{thm:arithmetic}
Given an integer $D\ge1$, one can compute a number field and a finite list of VOAs over it whose complexifications represent exactly once each isomorphism class of regular VOAs of CFT type with $\dim R_V\le D$. For each complex VOA on the list one can compute a representative of every simple module up to isomorphism, with all these representatives defined over one common number field. The output includes finite presentations of the VOAs as vertex algebras and algorithms computing bases and all mode maps of the VOAs and modules in any specified weights. The fusion rules and bases of the intertwining spaces with all their formal coefficients are computable over the same field. The algorithm identifies the strongly rational members. It also computes the matrices $S,T$ on the complete one-point functions in the simple basis. Finally, it groups the list by isomorphism of the underlying vertex algebras, thereby listing all their conformal vectors of CFT type up to vertex algebra automorphisms.

Given $c\in8\Z_{\ge0}$ alone, one can do the same for the strongly rational holomorphic VOAs of charge $c$ over a number field $K_c$. In particular the number of such classes, their characters and the maximum of $\dim R_V$ among them are computable.
\end{theorem}

The proof uses two finite tests. The first constructs the simple VOA from the singular products of generators. The second detects rationality by testing matrices between a bounded number of levels of a module. Both must accommodate relations among the negative mode strings.

Our module labels start at $M^0=V$. The space $\mathcal I_{ij}^p$ of intertwining operators with inputs $M^i,M^j$ and target $M^p$ has dimension $N_{ij}^p$. We use $S,T$ for the modular matrices on the complete one-point functions, $q=e^{2\pi i\tau}$, $\chi_M=\tr_M q^{L(0)-c/24}$ and $o(a)=a_{\wt a-1}$ for homogeneous $a$. In expressions involving states $T$ denotes the translation operator. Write $f_i=\operatorname{FPdim}M^i$ and $F(V)=\sum_i f_i^2$.
For later use define bracket modes by $Y[v,x]=Y(e^{xL(0)}v,e^x-1)=\sum_m v[m]x^{-m-1}$. Put $L[0]=\omega[1]$. With $Z_i(v,\tau)=\tr_{M^i}o(v)q^{L(0)-c/24}$ and $L[0]v=kv$, the convention for $S$ is
\[
       \tau^{-k}Z_i(v,-1/\tau)=\sum_j S_{ij}Z_j(v,\tau).
\]
The matrix $T$ on the traces has entries $\exp(2\pi i(h_i-c/24))$ on the diagonal. These conventions apply also when some characters coincide.

\subsection{Presentations}

We use presentations as vertex algebras, so the target of a homomorphism need not have a conformal grading. The qualitative criterion in \compref{prop:finitepresentation}{215}{Proposition~I.7.2} requires algebraicity of $[\omega]$ in Zhu's algebra $A(V)$. We first record a consequence for quasi-lisse VOAs and then bound the weights of the relations in the $C_2$-cofinite case.
Here strong generation means spanning by strings of negative modes on the vacuum. For a homogeneous $a$ of weight $m$, Zhu's products are
\[
 a*b=\sum_{j=0}^m\binom mj a_{j-1}b,\qquad
 a\circ b=\sum_{j=0}^m\binom mj a_{j-2}b.
\]
The quotient by the span of the circle products, with multiplication induced by $*$, is $A(V)$. A strongly finitely generated VOA is quasi-lisse when the maximal spectrum of its Poisson algebra $R_V$ has only finitely many symplectic leaves.

\begin{proposition}\label[proposition]{prop:presentation}
Every quasi-lisse VOA of CFT type has a finite presentation as a vertex algebra. The vacuum algebra has the empty presentation. For a nontrivial strongly finitely generated VOA of CFT type with $A(V)=\C$, take a finite homogeneous strong generating set $X$ of positive weights containing $\omega$ and satisfying $L(1)X\subseteq\operatorname{span}(X\cup\{\vac\})$. It suffices to prescribe the singular products of its generators and one relation expressing $\omega$ as a sum of circle products.

For the explicit bound, let $V\ne\C\vac$ be of CFT type, and take integers $D,B\ge2$ with $\dim R_V\le D$ and $(R_V)_j=0$ for $j>B$. Take a finite homogeneous strong generating set $X$ as above of weights at most $B$, without any restriction on $A(V)$. The singular products together with the relations among negative strings through weight
\begin{equation}\label{eq:actualcut}
                         K=\max(2B,H_D)
\end{equation}
give a presentation. All relations in this presentation are homogeneous and each term has total letter weight at most $K$. More precisely, for generators through $b$ with $2\le b\le B$, it suffices to impose the linear relations through $M=B+b$ and at the weights in the set
\[
 S=\{j\in\Z\mid M<j\le H_d,\ \det(jI-Z)=0\},\qquad d=\dim R_V ,
\]
where $Z$ is formed as in \compref{eq:resonantset}{44}{(I.5.16)} with $L=B$. Namely, lift a homogeneous basis of $R_V$ and express multiplication by $[\omega]$ on these spanning classes of $A(V)$ by reductions through weight $M$. The resulting $d$ by $d$ matrix $Z$ need not be unique.
\end{proposition}

\begin{proof}
Apply \compref{prop:finitepresentation}{215}{Proposition~I.7.2} to the algebraicity assertion of \compref{thm:qcenter}{211}{Theorem~III.7.3}. For $A(V)=\C$ take $f(t)=t$, which has no positive integral root, since $[\omega]$ acts on the vacuum line by zero. Here and below, prescribing the singular products of $a,b\in X$ means using the indices $0\le j<\wt a+\wt b$ and writing the outputs as negative words. As in \compref{prop:finitepresentation}{215}{Proposition~I.7.2}, pair the generators in $V$ with any solution in a target vertex algebra. Denote the subalgebra generated by these pairs by $U$. The argument there uses $L(1)$ and induction on the sum of the two weights to force all products of index $j\ge\wt a+\wt b$ to vanish in the target. Thus no grading on the target is implicit in this prescription.

For the last assertion use the singular products and just the linear relations in the indicated weights. The graph subalgebra $U$ is again a VOA of CFT type. Its map to $V$ is an isomorphism through $B+b$ and at the weights in $S$, by the imposed relations and spanning by negative strings. By \compref{lem:spread}{44}{Theorem~I.5.11}\textup{(1)} applied to $U$ with $L=B$, the algebra $R_U$ has no weights above $B$, since $U$ itself is generated through $b$. The construction of $Z$ uses only products through $B+b$, so we may use the same choices and the same $S$ for $U$ and $V$. Thus a kernel starting above $B+b$ would have first weight $j$ with $j\le H_d$ by \compref{prop:hd}{42}{Proposition~I.5.7} and $\det(jI-Z)=0$ by the action of $[\omega]$ on the first space. This puts $j$ in $S$, a contradiction. Taking $b=B$ gives the uniform assertion.
\end{proof}

\begin{corollary}\label[corollary]{cor:fulltrunc}
Let $V$ be any VOA of CFT type with $\dim R_V\le D$, let $A$ be a commutative $\C$-algebra and let $W$ be a VOA of CFT type over $A$, so the vacuum map $A\to W_0$ is an isomorphism. For every $n\ge2B_D$, restriction is a bijection from VOA homomorphisms $V\otimes_\C A\to W$ to graded $A$-linear maps through weight $n$ preserving the vacuum, the conformal vector and the products with inputs and output through $n$. For a nontrivial $V$ one may use $n\ge\max(2B,H_D)$ instead, with any $B\ge2$ bounding the weights of $R_V$. If $V$ is strongly generated through $b$, $2\le b\le B$, it even suffices to take
\[
              n\ge\max(\{B+b\}\cup S)
\]
with $S$ as in \compref{eq:resonantset}{44}{(I.5.16)} for $L=B$. To test a homomorphism for injectivity or surjectivity it suffices to test the corresponding property on the weight spaces at all positive integers that occur as lowest weights of simple $V$-modules. In particular every isomorphism of the indicated truncations extends uniquely to a VOA isomorphism.
\end{corollary}

\begin{proof}
For the vacuum VOA the assertion follows since preservation of the conformal vector forces all positive weights of $W$ to vanish. Otherwise $D\ge2$, and $B=B_D$ gives $\max(2B_D,H_D)=2B_D$. Use bases of the positive weights through $b$ as generators in \cref{prop:presentation}, taking $b=B$ for the uniform claim. All prescribed singular products have output weights in $[0,2b-1]$. Negative strings of weight at most $n$ stay in $[0,n]$ at every intermediate step. The truncated map therefore preserves all the relations. Extending the resulting homomorphism $A$-linearly recovers the whole prescribed map by negative strings. Any nonzero kernel or cokernel, viewed over $\C$, is a $V$-module with a positive integral first weight $j$. Its space of weight $j$ is an $A(V)$-module. A nonzero cyclic submodule has a simple quotient, giving $j$ as a lowest weight. By \compref{prop:hd}{42}{Proposition~I.5.7} and the construction of $Z$, either $j\le B+b$ or $j\in S$. Thus $j\le n$.
\end{proof}

\subsection{A finite algebra for a truncation}

The use of several levels to detect rationality goes back to the higher Zhu algebras of Dong, Li and Mason \cite[Theorems 4.10 and 4.11]{DLMAn}. See also Dong and Jiang \cite[Theorem 6.7]{DJrat} for a criterion involving the ordinary Zhu algebra and ordinariness of the simple admissible modules. Huang \cite[Theorems 4.6, 5.6 and 5.13]{HA} studies a finite-dimensional algebra $A^N(V)$ and nondegenerate graded modules obtained from a filtration, with the differences of lowest weights controlling the number of levels required. We present the algebra acting on the level spaces $0,\ldots,N$ themselves by explicit finite relations. Its generators are the maps between these spaces induced by modes of a fixed set of states. This will also compute the higher Zhu algebras and the bimodules of \cite{LiBim}. We then apply the finite-level criterion of \compref{cor:singletest}{214}{Corollary~III.7.5}.

In the remainder of this subsection $V$ is a nontrivial simple $C_2$-cofinite VOA of CFT type with $\dim R_V\le D$. Put $B=B_D$. Choose homogeneous representatives $X$ of a basis of the positive part of $R_V$, including $\omega$, such that $L(1)x=0$ for $x\in X$ of weight $>1$. On letters of weight one, $L(1)$ takes values in $\C\vac$.

Indeed $L(1)T$ is invertible on $V_{j-1}$ for $j>1$ by \compref{eq:lastlowering}{52}{(II.2.14)}. Thus we may replace any lift $x$ of weight $j>1$ by
\begin{equation}\label{eq:primarylift}
                    x-T(L(1)T)^{-1}L(1)x .
\end{equation}
This kills its $L(1)$-image and preserves its class since $TV\subset C_2(V)$. Also $\omega\notin C_2(V)$, since otherwise $\omega\in TV_1$ and $T=\omega_0=0$, forcing $V=\C\vac$. By \compref{lem:spread}{44}{Theorem~I.5.11} the weights of $X$ are at most $B$, and $X$ strongly generates $V$ by \cite[Theorem 4.11]{LiFil}.

For $N\ge0$ take the path algebra with vertices $0,\ldots,N$ and one arrow $A^a_{kl}$ from $l$ to $k$ for each $a\in X$ and each ordered pair $k,l$. In a module the arrow is to act by $a_{\wt a+l-k-1}$. Multiplication is composition with the right factor first. Denote the vertex idempotents by $e_l$. Impose the finite conditions of \cref{thm:modtest} as relations, writing $e_l$ for the identity of level $l$. They are linear combinations of paths with fixed endpoints, since \eqref{eq:modrec} uses matrix products and linear combinations, and the coefficient extractions are linear. Denote the quotient by $P_N$. By that theorem the representations of $P_N$ are exactly the possible truncations of $\Z_{\ge0}$-graded weak $V$-modules, with maps of the modes of the letters between these levels.

\begin{proposition}\label[proposition]{prop:paths}
Let $V$ be a nontrivial simple $C_2$-cofinite VOA of CFT type with $\dim R_V\le D$. For $N\ge0$ and the generating set $X$ described above, the path algebra quotient $P_N$ satisfies
\[
        \dim P_N\le\sum_{l=0}^N D^{N+l+1}.
\]
The algebra has a computable multiplication table over any number field containing the coefficients of the tests. For $0\le n,m\le N$ there are natural identifications
\[
             e_nP_N e_n\simeq A_n(V),\qquad
             e_nP_N e_m\simeq A^\diamond_{n,m}(V)
\]
as algebras and as bimodules, respectively, with the notation of \cite{LiBim}.
\end{proposition}

\begin{proof}
Use \cref{thm:modtest} on the regular left module of $P_N$, initially allowing infinite-dimensional spaces. The column $P_N e_l$ is spanned by paths applied to $e_l$ in level $l$. In the module realizing this truncation, use the degree ordering proof of \compref{lem:gaps}{38}{Lemma~I.5.3} on $e_l$. It works for a vector of level $l$ with the last degree bounded below by $-l$ in place of zero. In a surviving string the sum of the absolute values of the negative degrees is at most $l$, since these modes act first. For output level at most $N$ the sum of the positive degrees is therefore at most $N$. Each integer degree from $-l$ through $N$ is used at most once, with at most $D-1$ choices of letter. This bounds the dimension of the column by $D^{N+l+1}$.

The path quotient $P_N$ equals the algebra $P_{1,N}$ of \compref{lem:pathwords}{209}{Lemma~III.7.2}, defined by all path relations valid on every actual truncation. Indeed all actual truncations satisfy the imposed relations and conversely the regular representation of $P_N$ is one of these truncations. Thus the identifications follow from \compref{lem:pathwords}{209}{Lemma~III.7.2}\textup{(2)}.

\emph{Computing the regular module by linear algebra.}
Let $\mathcal S$ be the spanning paths just counted, including the trivial paths $e_l$. Thus their mode degrees strictly increase in the order of application. Every suffix of such a path is again in $\mathcal S$, where a suffix consists of the rightmost arrows, which act first. There may be relations among these paths. We find all of them without choosing a basis in advance.

Take the vector space $F$ with formal basis $[s]$ for $s\in\mathcal S$, graded by the final vertex. For each arrow $a$ define a matrix on $F$ by reducing $as$ to a combination of paths in $\mathcal S$ with the same endpoints. Use zero for a noncomposable pair and $[as]$ itself if $as\in\mathcal S$. The sorting in \compref{lem:gaps}{38}{Lemma~I.5.3} supplies these reductions. If only the defining path relations over a number field $K$ are given, one may also find the reductions over $K$ by row reduction. Enumerate the products $uRv$ of relations $R$ by paths on both sides in order of total length of $u,v$. Stop when every $as$ lies in the span of $\mathcal S$ and the products listed so far. This terminates by spanning, since every ideal membership uses a finite sum and linear solvability descends to $K$.

The matrices so obtained need not satisfy the defining relations on $F$. Let $J$ be the span of the images of the relation matrices, enlarged repeatedly by its images under the arrows until stable. This takes at most $\dim F$ strict increases. Since the relations have fixed endpoints, $J$ is graded by vertices. The quotient $F/J$ is a $P_N$-module, and the following maps are inverse
\begin{equation}\label{eq:cyclicpath}
      F/J\longrightarrow P_N,\quad [s]\longmapsto s,
      \qquad
      P_N\longrightarrow F/J,\quad p\longmapsto p\sum_l[e_l].
\end{equation}
Indeed evaluation $F\to P_N$ intertwines each arrow by the choice of reductions, so kills $J$. Conversely, applying the arrows of $s$ to $[e_l]$ at its initial vertex gives $[s]$ at the end, since each intermediate suffix is retained. This proves \eqref{eq:cyclicpath}. Now choose a basis of surviving paths by row reduction and apply their matrices to the basis vectors to obtain the multiplication table.
\end{proof}

\subsection{The rationality test}

\begin{proposition}\label[proposition]{prop:ratpaths}
Under the hypotheses of \cref{prop:paths}, $V$ is rational if and only if $P_{H_D}$ is semisimple, or equivalently if and only if $A_{H_D}(V)$ is semisimple. The simple $V$-modules are recovered from the simple $P_0$-modules by \cref{thm:modtest}.
\end{proposition}

\begin{proof}
The spectrum of $[\omega]$ on $A(V)$ consists of the lowest weights of the simple modules. Indeed these are the scalars on its simple modules by Zhu's correspondence, and all simple factors occur in the regular representation. By \compref{prop:hd}{42}{Proposition~I.5.7} the bound $H_D$ covers the differences in \compref{cor:singletest}{214}{Corollary~III.7.5}. When $H_D<2$ we have $D\le3$ and the unrounded bound in \compref{eq:hd}{42}{(I.5.10)} is strictly less than one. Thus the exception in \compref{cor:singletest}{214}{Corollary~III.7.5}\textup{(2)} requires no increase. The proof of that corollary gives both criteria.

Finally for $N=0$ the construction on a simple $P_0$-module gives a module generated by its top and having every nonzero graded submodule meet that top. The operator $L(0)$ acts on the top by a scalar by centrality of $[\omega]$ in $A(V)$. It therefore acts by this scalar plus the level everywhere, so every submodule is graded. The constructed module is simple. Conversely any ordinary simple module has these properties, and \cref{thm:modtest} gives uniqueness.
\end{proof}

\begin{remark}\label[remark]{rem:rattest}
For simple self-contragredient VOAs of CFT type which have passed the $C_2$-test, \compref{cor:onekernel}{57}{Corollary~II.2.8} gives a second rationality test. In particular, to test for the holomorphic case it suffices that $P_0$ have only one simple module, by \compref{thm:only}{56}{Theorem~II.2.7}. This test requires no higher Zhu algebras.
\end{remark}

\subsection{Two gradings on the generators}\label{sec:twogradings}

We recall the reduction of \compref{prop:regreduction}{46}{Proposition~I.6.2}, in the notation needed for the two gradings. On a regular VOA $V$ of CFT type with conformal vector $\omega$, choose $a\in V_1$ satisfying $2a_1x=L(1)x$ for all $x\in V_1$. Put
\[
 \begin{aligned}
 \Omega&=\omega+Ta, & H&=\Omega_1=L(0)-a_0,\\
 \sigma&=e^{2\pi i a_0}, & U&=V^\sigma .
 \end{aligned}
\]
Then $a_0$ is semisimple on $V$ with half-integral spectrum and $d=\ord\sigma\le2$. The VOA $(U,\Omega)$ is strongly rational, $c_{\rm eff}(U)=c_{\rm eff}(V)$ and $r(U)=d^2 r(V)$. Unless specified otherwise, weights on $V$ use $\omega$ and those on $U$ use $\Omega$. Write $a_1a=\kappa\vac$, so $c(V)=c(U)-12\kappa$. If $d=2$, then $V=U\oplus J$ for an order-two simple current $J$ of half-odd-integral weights. For a simple $U$-module $X$ let $\mu_X$ denote the scalar of double braiding on $J\boxtimes X$.

We explain why the finite test in Appendix~\ref{app:ope} also gives an algorithm for regular VOAs of CFT type without self-contragredience. Its partial fraction argument uses quasi-primary generators for a grading in which vacuum matrix coefficients are M\"obius covariant. The given conformal vector need not have this property.

\begin{lemma}\label[lemma]{lem:twogradings}
Let $V\ne\C\vac$ be regular of CFT type with $\dim R_V\le D$. With $a,\Omega,H$ as in \compref{eq:correction}{46}{(I.6.1)}, there are simultaneous homogeneous representatives $\mathcal S$ of a basis of $R_{V,+}$ containing $\Omega$ and, if nonzero, $a$. Each $x\in\mathcal S$ is killed by $\Omega_2$. Its eigenvalues $d_x$ for $L(0)$ and $b_x$ for $H$ satisfy
\begin{equation}\label{eq:bidegrees}
       d_x,\ 2b_x-d_x\in\{1,\ldots,B_D\},\qquad
       b_x\in\tfrac12\Z,\qquad a_0 x=(d_x-b_x)x .
\end{equation}
In particular $1\le b_x\le B_D$.
\end{lemma}

\begin{proof}
The two commuting gradings $H+a_0$ and $H-a_0$ come from conformal vectors of CFT type by \compref{prop:regreduction}{46}{Proposition~I.6.2}. The subspace $C_2(V)$ is homogeneous for both and independent of the conformal vector. Apply \compref{lem:spread}{44}{Theorem~I.5.11} twice to obtain \eqref{eq:bidegrees} on the quotient. The class of $\Omega$ is that of $\omega$, which is nonzero since $C_2(V)_2=TV_1$ in the original grading. A nonzero $a$ has nonzero class in weight one.

Use \eqref{eq:primarylift} with $\Omega_2$ in place of $L(1)$. Indeed \compref{eq:lastlowering}{52}{(II.2.14)} uses only $[\Omega_2,T]=2H$, the weight relations and the absence of negative weights. Thus $\Omega_2 T$ is invertible on every positive $H$-weight space, including the half-integral ones. If $\Omega_2 x$ has weight zero, it already vanishes by \compref{eq:newone}{46}{(I.6.2)} and self-contragredience of $U$. The correction commutes with $a_0$, so the two degrees are preserved. The distinguished letters already have the desired property.
\end{proof}

For enumeration take at most $D-1$ letters with the pairs of weights in \eqref{eq:bidegrees}. Take $\Omega$ of weights $(2,2)$ and either $a=0$ or a letter $a$ of weights $(1,1)$. In \cref{thm:finitecheck} use the auxiliary weights $b_x$ and distinguished letter $\Omega$, and require each prescribed product also to respect $d_x$. Impose $a_0 x=(d_x-b_x)x$ on all letters, with the left side zero when $a=0$. These are finite tests of word identities in the simple realization.

For each passing realization, $a_0$ is a derivation, diagonal on the spanning words with eigenvalue the sum of the charges $d_x-b_x$ of their letters. Since $a$ is primary of auxiliary weight one when nonzero, $\omega=\Omega-Ta$ satisfies the Virasoro relations and gives translation $T$ and grading $H+a_0$. Explicitly, if $a_1a=\kappa\vac$, the new central charge is $c_\Omega-12\kappa$. This follows from the same commutators as in \compref{prop:regreduction}{46}{Proposition~I.6.2}. The negative strings have nonnegative integral weights for this grading and only the empty string has weight zero. There are finitely many strings of any given weight. Thus we have a simple VOA of CFT type in the required grading. Computing a mode map in this grading needs only finitely many negative strings, grouped by their auxiliary weights for the sphere test. Conversely \cref{lem:twogradings} supplies these inputs for every VOA sought. Singular products admit simultaneous homogeneous expressions by projecting the spanning strings onto the two prescribed degrees.

\subsection{Intertwining operators from their dimensions}\label{app:computeio}

The relation of fusion rules to bimodules over Zhu's algebra is due to Frenkel and Zhu \cite{FZ} and Li \cite{LiFusion}. For the description using $A^\infty(V)$ and, under additional module hypotheses, $A^N(V)$, see Huang \cite[Theorems 5.5 and 6.7]{HIO}.

In our enumeration, we obtain the simple modules, their lowest spaces and their mode maps from \cref{prop:paths,prop:ratpaths} and the truncation test in Appendix~\ref{app:truncated}. We use the ordinary Jacobi identity. First, trace functionals on the lowest spaces give a triangular matrix from which we compute $S$. Then we fix one input vector and one output functional in the lowest spaces. The resulting matrix entry is still a linear functional of the first input, and we need its values on only finitely many levels. We recover the column inputs with the output row still fixed, then all the rows by the commutator formula. All equations will be in the same finite set of unknowns. The dimension from \compref{eq:regverlinde}{162}{(III.2.1)} tells us when to stop.

\begin{proposition}\label[proposition]{prop:computeio}
Let $V$ be a regular VOA of CFT type. Suppose we are given a presentation of $V$, a bound on the weights of $R_V$ and a complete list of simple modules up to isomorphism with their lowest weights. Assume we can compute homogeneous bases and mode maps for $V$ and all these modules over a number field $K$ in any specified weights. For any three labels $U,M,Q$ one can compute the dimension of the intertwining space of type $\binom{Q}{U\,M}$ and a basis whose coefficients can all be computed over $K$. To compute $S,T$ we may first adjoin roots of unity to $K$.
\end{proposition}

\begin{proof}
\emph{One coefficient identity.}
For an intertwining operator, an input $c\in M$ and a row $\mu\in Q'$ write
\[
                 P(c,\mu)(u)=\langle\mu,\mathcal Y(u,1)c\rangle
                                  \qquad (u\in U).
\]
For homogeneous $c,\mu,u$ the matrix coefficient at $z$ is a single monomial of degree $\wt\mu-\wt c-\wt u$ by \compref{eq:weightout}{15}{(I.3.1)}. Thus evaluation at $1$ extracts its scalar coefficient and requires no convergence argument. For $a\in V_m$ and integers $s,n$ the Jacobi identity reads
\begin{equation}\label{eq:iojac}
\begin{aligned}
  &\sum_{i\ge0}\binom si P(c,\mu)(a_{n+i}u)\\
  &\qquad=\sum_{i\ge0}(-1)^i\binom ni
    \big(P(c,\mu a_{s+n-i})(u)-(-1)^n P(a_{s+i}c,\mu)(u)\big).
\end{aligned}
\end{equation}
Here $\mu a_j$ denotes composition with the mode on $Q$. Indeed expand $w^s(w-z)^n$ about $w=z$ on the left and in the two orders on the right, then cancel the common power of $z$. Conversely all coefficients of Jacobi are obtained this way. With $a=\omega$, $s=1$ and $n=0$ we also get
\[
     P(c,\mu)(Tu)=(\wt\mu-\wt c-\wt u)P(c,\mu)(u)
\]
on homogeneous inputs, the derivative identity.

\emph{Reducing the first input.}
Fix $b\in M(0)$, $\lambda\in Q'(0)$ and put $p=P(b,\lambda)$. Take $s=m$, $n=-2$ in \eqref{eq:iojac}. Both terms on the right vanish since $a_{m+i}b=0$ and $\lambda a_{m-2-i}=0$ for $i\ge0$. Thus
\begin{equation}\label{eq:topreduction}
           p(a_{-2}v)=-\sum_{i=1}^m\binom mi p(a_{i-2}v).
\end{equation}
All inputs on the right have lower level. Let $B\ge0$ be an integer bounding the weights of $R_V$ and set $J=\binom{B+1}2$. By \compref{lem:cn}{39}{Corollary~I.5.5} with $n=2$, the vectors $a_{-2}v$ span every $U(j)$ with $j>J$, using translation for indices below $-2$. In each level compute the expressions by finite linear algebra. For $U=V$ the cutoff is just $B$. In particular the same reduction applies to the trace of a zero mode on any simple top by summing diagonal entries of the module action.

\emph{Computing the one-point matrices.} The eigenvalues of $T$ follow from the lowest weights and central charge. Put $N=3\ord T$. For every $v$ of bracket weight $k$ in the chosen form over the number field, the traces $Z_i(v,\tau)$ of \compref{thm:regverlinde}{162}{Theorem~III.2.1} satisfy the hypotheses of \compref{lem:cuspcompute}{123}{Lemma~II.5.1}. Indeed the complete trace representation is trivial on $\Gamma(N)$, and all its components have order at least $-c_{\rm eff}/24$ at infinity, hence the same bound at every cusp. Thus multiplication by $\Delta^{\lceil c_{\rm eff}/24\rceil}$ clears all cusp poles. The trace coefficients are known by the mode calculations. This calculation takes place over $K(e^{2\pi i/N})$.

Order the labels temporarily by increasing lowest weight $h_i$, allowing ties. Choose $v_j\in V_{\le B}$ over $K$ by solving
\[
             \tr_{M^i(0)} o(v_j)=\delta_{ij} .
\]
Indeed the top traces are independent on $V$ by \compref{lem:traceweight}{37}{Lemma~I.5.2}. By \eqref{eq:topreduction} they remain independent on $V_{\le B}$. Put $\alpha_j=h_j-c/24$ and decompose $v_j=\sum_k v_{jk}$ by bracket weight $k$ using \compref{eq:bracketweight}{48}{(II.2.1)}. Compute
\begin{equation}\label{eq:tracecolumns}
 \begin{aligned}
        C_{ij}&=[q^{\alpha_j}]Z_i(v_j,\tau),\\
        C^S_{ij}&=[q^{\alpha_j}]\sum_k
                  \tau^{-k}Z_i(v_{jk},-1/\tau).
 \end{aligned}
\end{equation}
The second line uses \compref{lem:cuspcompute}{123}{Lemma~II.5.1} separately for each $k$. The first matrix $C$ is upper triangular with identity blocks for tied lowest weights. Indeed the coefficient vanishes for $h_i>h_j$, and for $h_i=h_j$ it is the prescribed top trace. Since $C^S=SC$, we recover $S=C^S C^{-1}$ even when some characters coincide. Compute $d=N_{UM}^Q$ from \compref{eq:regverlinde}{162}{(III.2.1)}. Only this integer enters the remaining calculation over $K$. If $d=0$ we are done.

\emph{Vary the column first.}
Take homogeneous bases over $K$ containing fixed nonzero $b\in M(0)$ and $\lambda\in Q'(0)$. The only unknowns are the entries of
\begin{equation}\label{eq:topentries}
                 p=P(b,\lambda)\big|_E,\qquad
                 E=\bigoplus_{j=0}^{J} U(j).
\end{equation}
Use \eqref{eq:topreduction} to evaluate $p$ on all of $U$. Keeping $\lambda$ fixed, write $R_c=P(c,\lambda)$. By simplicity and \compref{eq:singlemode}{36}{(I.5.2)}, every $c$ is a sum of $a_s b$ with $s\le m-1$ for $a\in V_m$. Then
\begin{equation}\label{eq:moveoneend}
  R_{a_s b}(u)=
  \begin{cases}
    -\displaystyle\sum_{i\ge0}\binom si p(a_i u),&s<m-1,\\[1mm]
     \displaystyle\sum_{i\ge0}\binom{m-1}i p(a_{i-1}u),&s=m-1.
  \end{cases}
\end{equation}
In the first case use the commutator, $n=0$ in \eqref{eq:iojac}, since $\lambda a_s=0$. In the second take $n=-1$. The row terms still vanish and on $b$ only the term $a_{m-1}b$ survives.

\emph{Vary the row.}
Write any $\mu$ as a sum of $\lambda y_t$ by simplicity of $Q'$, \compref{eq:singlemode}{36}{(I.5.2)} and the contragredient formula. For both the column and the row, enumerate modes of the required degree until their images span the known level. Now $n=0$ in \eqref{eq:iojac} gives
\begin{equation}\label{eq:movetop}
           P(c,\lambda y_t)(u)=R_{y_t c}(u)
                  +\sum_{i\ge0}\binom ti R_c(y_i u).
\end{equation}
Both terms are known since the column $c$ was already arbitrary.

\emph{When to stop.}
Fix the expressions on basis vectors, using $b=\vac_{-1}b$ and $\lambda=\lambda\vac_{-1}$ for the two fixed vectors. Thus the reconstruction retains the prescribed entries on $E$. Impose \eqref{eq:iojac} on all basis vectors and all integers $s,n$. Each row is finite by truncation, and the equations are enumerable over $K$ in $\dim E$ unknowns. Every intertwining operator is recovered by the reductions. Conversely a solution defines an operator by \compref{eq:weightout}{15}{(I.3.1)}, with lower truncation by the grading of $Q$. By the coefficient calculation leading to \eqref{eq:iojac}, the reconstructed series satisfies Jacobi and the derivative identity, so the operator is an intertwining operator with the prescribed entries.

If $A_n$ is the matrix of the first $n$ equations, stop when
\begin{equation}\label{eq:iostop}
                        \dim E-\rank A_n=d .
\end{equation}
The decreasing kernels have intersection of dimension $d$, so this happens after finitely many rows. A $K$-basis of that kernel gives the desired basis, and the same reductions compute every further coefficient.
\end{proof}

\subsection{Enumeration of the isomorphism classes}

\begin{proof}[\hypertarget{proof-arithmetic}{Proof} of \cref{thm:arithmetic}]
Include the vacuum algebra separately. For nontrivial $V$, enumerate the finitely many lists of letters $\mathcal S$ with the two weights and distinguished elements of \cref{sec:twogradings}. For each list take as variables the auxiliary central charge and the coefficients of the simultaneous homogeneous singular products written as negative strings. Impose the sphere test of \cref{thm:finitecheck} and the zero-mode identities of \cref{sec:twogradings}. Use $\omega=\Omega-Ta$ and the original integral grading for the $C_2$ and rationality tests.

We explain why all further tests on this parameter set are effective constructible conditions over $\Q$. In any specified weight the algorithm of \cref{thm:finitecheck} computes relations among words by a finite matrix with polynomial entries. Stratify according to the rank and a choice of nonzero maximal minor. On each stratum bases and products in that weight are given by rational functions with denominators nonzero there. This works for any finite number of weights and applies also to specified words whose mode indices are not negative. Require $\{\vac\}\cup\mathcal S$ to represent a basis of the quotient by $C_2$ through weight $B_{D+1}$. This is a finite rank test and suffices by \compref{eq:dimensiontest}{44}{(I.5.17)}, since the list has at most $D$ elements including the vacuum. Indeed this gives $\dim R_V\le D$, and then \compref{lem:spread}{44}{Theorem~I.5.11} bounds the top weight by $B_D$, so the same representatives give a basis of the full quotient. Now choose $X$ containing $\omega$ as in \cref{prop:paths}, by linear algebra on the same type of strata.

\emph{Testing rationality in families.}
Use \cref{prop:presentation} and the expressions $P_{-1}$ of Appendix~\ref{app:truncated} to write the path relations at $N=H_D$. On each stratum their coefficients are regular. Compute \eqref{eq:cyclicpath} on a finite refinement of these strata. Here we can use the sorting procedure directly. It is uniform for the finitely many paths $as$, since the starting levels bound the lowering modes and the induction in \compref{lem:gaps}{38}{Lemma~I.5.3} depends only on the degrees and letter weights. At a fixed weight the required expressions in representatives of $R_V$ and $C_2$-terms are found by row reduction. The remaining steps take spans and quotients of spaces of bounded dimension. Choosing nonzero minors as above gives a multiplication table on each stratum.

For a path basis $p_1,\ldots,p_m$ let $L_i$ be the matrix of left multiplication by $p_i$. Retain just the parameters for which
\begin{equation}\label{eq:graphpath}
                 \det\big(\tr(L_i L_j)\big)_{1\le i,j\le m}\ne0 .
\end{equation}
This tests semisimplicity. Every element of the radical pairs to zero with the whole algebra since its products lie in the nilpotent radical. Conversely, on a simple block of size $d$ the regular trace pairing is $d$ times the nondegenerate matrix trace pairing, and distinct blocks are orthogonal.

By \cref{prop:ratpaths} the remaining parameters give exactly the desired regular VOAs of CFT type. The further condition $L(1)V_1=0$ selects the strongly rational ones by \cite[Theorem 3.1]{LiForm}.

\emph{One table for the two isomorphism problems.}
Return to the auxiliary grading $H=\Omega_1$. For each surviving parameter take the graded spaces and all products with inputs and output through $H$-weight $2B_D-1$. To compare two tables, ask for an invertible graded map preserving the vacuum, $\Omega$ and all these products. We claim that
\begin{enumerate}
\item this test detects isomorphism of the underlying vertex algebras,
\item requiring in addition that the map match $\omega$ detects isomorphism of the VOAs.
\end{enumerate}
Both conditions are constructible on every pair of strata by the finite matrix calculations above and elimination of the change of basis.

First we show that every such map extends. The letters in the source have $H$-weights at most $B_D$, so every singular product of two letters has weight at most $2B_D-1$. In a negative string expressing this product, the weight increases at every step. All intermediate states therefore lie in the table. Hence the images of the letters satisfy the same prescribed singular products. By surjectivity on the table, negative strings in the images span the target through weight $B_D$. This includes every letter of the target. The images therefore generate the target. It is a second realization of the source data in the sense of Appendix~\ref{app:ope}, and uniqueness in \cref{thm:finitecheck} gives the isomorphism. It agrees with the given map on the whole table, again by negative strings.

Conversely, the underlying vertex algebra determines the pair $(V,\Omega)$ up to isomorphism by \compref{thm:conformal}{166}{Theorem~III.2.3}. This proves necessity for the first test. For the second, start with a VOA isomorphism. On each side the chosen $a$ solves $2a_1x=L(1)x$ on $V_1$. Indeed $\Omega_2$ maps $V_1$ into $V_0$ in the original grading, so only $H$-weight one can contribute. That space is spanned by letters killed by $\Omega_2$. Thus $L(1)=\Omega_2+2a_1$ gives the equation. Its solutions are conjugate by automorphisms fixing $\omega$, as proved in \compref{thm:conformal}{166}{Theorem~III.2.3}. Composing with such an automorphism in the target makes the isomorphism match $a$ and hence $\Omega=\omega+Ta$.

\emph{Choosing one point per isomorphism class.}
Use the second test to enumerate VOAs. Start with no representatives. At each step use quantifier elimination to test whether any parameter remains outside the classes already chosen. If so, choose one such point over $\overline{\Q}$ and add it to the list. Indeed the remaining set is constructible over $\overline{\Q}$, and a nonempty such set has an algebraic point, which can be found by enumeration. Each step adds a new class, so the equivalence between a bound on $\dim R_V$ and finiteness in \compref{thm:regular}{45}{Theorem~I.6.1} guarantees termination.

Group the resulting list by the first test. Since neither regularity nor $\dim R_V$ changes with the conformal vector of CFT type, each group gives all such vectors up to vertex algebra automorphisms.

\emph{Modules and fields of definition.}
For these representatives compute $P_0$ by \cref{prop:paths}. It is semisimple by the proof of \cref{prop:ratpaths}. Find matrix units for its simple factors over a finite extension of the field of the parameters, by solving the finite system for a basis of matrix units over $\overline{\Q}$. The possible sizes of the matrices are bounded by the dimension. This gives explicit simple tops, and \cref{thm:modtest} computes each simple module. All the entries required in the finite choices generate one number field. The presentations work over this field as well. Indeed for any assignment over the field the asserted homomorphism exists after scalar extension to $\C$, and the images of the words already lie in the original target. The bases and mode calculations over this field follow from \cref{thm:finitecheck,thm:modtest}.

We now know the simple modules. The calculation in \cref{prop:computeio} gives the one-point matrices, the fusion coefficients and bases of all the intertwining spaces with their formal coefficients. Adjoin the roots of unity used for the one-point matrices to the common number field.

\emph{The holomorphic case.}
For a given holomorphic charge $c$ use, for example, $D=2^{2c}$ by \compref{thm:c2}{7}{Theorem~II.1.1}, since $\pi/\sqrt6<2\log 2$. Retain the VOAs of charge $c$ with a single simple module. These are self-contragredient by \compref{thm:only}{56}{Theorem~II.2.7}. This list is nonempty by taking tensor powers of $V_{E_8}$ including the vacuum algebra. The calculations through $c/4$ give the dimensions of the $C_2$-algebras, and the character is determined by its coefficients through weight $\lfloor c/24\rfloor$ by \compref{eq:eta}{76}{(II.4.14)}. This completes the proof.
\end{proof}

\subsection{Computing the braided tensor category}\label{sec:algcat}

The formal coefficients from \cref{thm:arithmetic} permit a further comparison. The fusing matrices involve analytic continuation, and their entries in the chosen bases need not be given by the formal calculations. We first obtain approximations with certified errors. Then we use rigidity of fusion categories to identify an exact equivalence class. Our input includes the vertex operators. For a method starting from modular data in the unitary case with a self-dual simple generator, see \cite[Section 3]{BCPT}.

\begin{theorem}\label{thm:algcat}
For each regular VOA of CFT type on the list of \cref{thm:arithmetic}, one can compute the following data.
\begin{enumerate}
\item In the chosen bases of intertwining operators, one can approximate every fusing matrix to any prescribed positive rational error and compute the exchange matrices exactly.
\item Up to changes of the intertwining bases over $\C$, one can give all the matrices of the associator and braiding over a computable number field, with the simple labels retained. In particular one can decide braided equivalence, with or without preservation of the given twists, and group the strongly rational VOAs on the list by bulk genus.
\end{enumerate}
The second assertion gives a model of the category. It makes no algebraicity assertion about the change of bases from part~\textup{(1)}.
\end{theorem}

Two facts allow us to use one value of $z$ throughout. Varying the states at that point recovers the entire space of channels. A differential equation bounds the tails of the two series even when the chosen point is a zero of its leading coefficient.

Recall the channel convention of \compref{eq:modulefour}{16}{(I.3.8)}. Let $a,b,u$ be homogeneous inputs of weights $A,B,C$ and $v$ a homogeneous functional of weight $D$ in the restricted dual of the output. A product channel and an iterate channel have the respective forms
\[
 \langle v,\mathcal Y(a,1)\mathcal Z(b,z)u\rangle,\qquad
 \langle v,\mathcal W(\mathcal X(a,1-z)b,z)u\rangle .
\]
Each channel specifies an intermediate simple module and two basis intertwiners of the indicated types. Use the real logarithm on the positive axis for all powers. A column has one entry per channel for fixed external states.

\begin{lemma}\label[lemma]{lem:pointspan}
Take a finite list of pairwise inequivalent simple ordinary modules of a VOA. For each triple choose a finite linearly independent list of intertwining operators, possibly empty. Fix the four external labels in \compref{eq:modulefour}{16}{(I.3.8)}.
\begin{enumerate}
\item The formal product channels are linearly independent as the homogeneous inputs and output functionals vary. The same is true of the iterates.
\item If the series converge and the columns extend holomorphically along a common path, then at its endpoint, on the branch so obtained, the columns for varying inputs and functionals span the full coordinate space of the channels. This applies separately to products and to iterates.
\end{enumerate}
\end{lemma}

\begin{proof}
Form a single inner field with one component for each listed operator on the two inner inputs. Its coefficients as the inputs vary span the direct sum of the output modules with one copy for each component. Indeed their span is a submodule by the intertwining commutator formula. If proper, some nonzero module map to a simple summand would kill it, giving a linear relation on the list for that summand.

In a relation on products take the coefficient at intermediate weight $t$ in the expansion at zero. By the preceding paragraph the inner coefficients span the entire weight-$t$ space of the direct sum, even when exponents coincide. Testing one copy at a time gives a relation on the outer operators evaluated at $1$. Homogeneous matrix coefficients are monomials, so this relation is zero by independence. For iterates remove $z^{D-C-A-B}$ and use powers $((1-z)/z)^{t-A-B}$. This proves \textup{(1)}.

A row killing the columns at one point kills all their derivatives there, by applying powers of $L(-1)$ to the state at $z$. For iterates the derivative of $1-z$ cancels the part differentiating the first input in the translation of the inner product. The row therefore gives a relation of functions, and \textup{(1)} applies to their expansions.
\end{proof}

\begin{lemma}\label[lemma]{lem:analyticeval}
Let $V$ be a regular VOA of CFT type with the formal data of \cref{thm:arithmetic}. In \compref{eq:modulefour}{16}{(I.3.8)} fix homogeneous inputs over the resulting number field, taking $v$ in the restricted linear dual of the output. The vector of product channels, or that of iterate channels, can be evaluated with certified errors at any specified rational point $1/2<z<1$. In particular one can always use $z=2/3$.
\end{lemma}

\begin{proof}
\emph{One equation for both expansions.}
Write $f(z)$ for the product vector and $m$ for its length, assumed positive. By \cite[Theorems 3.5 and 3.7 and Remark 3.8]{HDiff} the expansions in \compref{sec:fusion}{15}{Section~I.3} apply. In particular the iterate vector is obtained from $f$ by a constant invertible matrix on the overlap. We do not know this matrix yet, but any scalar differential equation for $f$ works for the iterates as well.

Use the following local coordinates, with $\delta=D-A-B-C$. The third column gives the factor for intermediate weight $t$ in \compref{eq:modulefour}{16}{(I.3.8)} and its iterate.
\begin{equation}\label{eq:twocharts}
\begin{array}{c|c|c|c}
    & x & \text{factor} & \partial=z(1-z)\,d/dz\\ \hline
 \text{product} & z & x^{t-B-C} & (1-x)x\,d/dx\\
 \text{iterate} & (1-z)/z & z^\delta x^{t-A-B} & -x\,d/dx
\end{array}
\end{equation}
Thus after a known power and a common factor, each series is an ordinary Taylor series on $|x|<1$, with computable coefficients. At $z=2/3$ we need $x=2/3$ and $x=1/2$.

Let $\nu_0=h_{\min}-B-C$, $\nu_1=h_{\min}-A-B$ and $\nu_\infty=h_{\min}+B-D$ be the order bounds for $f$ in the $z$-sphere. Put $\nu=\nu_0+\nu_1+\nu_\infty$ and
\begin{equation}\label{eq:odedegree}
            l=\max\{0,\lfloor m(m+1)/2-m\nu\rfloor\}.
\end{equation}
Using only the expansion of $f$ at zero, solve for polynomials satisfying
\begin{equation}\label{eq:algode}
    \sum_{j=0}^d p_j(z)\partial^j f=0,\qquad
    d\le m,\quad \deg p_j\le l-j,\quad p_d(0)=1 .
\end{equation}
Here a negative degree bound requires the zero polynomial. The choice of $\partial$ preserves orders at $0,1$ and loses at most one at infinity. Thus the left side has orders at least $\nu_1,\nu_\infty-l$ at $1,\infty$. Its components span a space stable under continuation of dimension at most $m$. By \compref{eq:sphereorders}{17}{(I.3.9)} it is enough to kill all terms at zero of order below any $K_0$ satisfying
\[
                  K_0+\nu_1+\nu_\infty-l>(m-1)/2 .
\]
This gives finite linear systems over the number field.

To see that one is solvable, take a basis $f_i$ of the scalar span of $f$, of size $d$. If $d=0$ take $p_0=1$. Otherwise the signed minors $W_j$ deleting column $j$ of $(\partial^j f_i)_{1\le i\le d,\,0\le j\le d}$ give an equation by determinant expansion. At zero choose the basis with distinct leading exponents. By the Vandermonde determinant, $W_d$ has order $\alpha$ equal to their sum and no other minor has smaller order. At one repeat this argument in a basis adapted there, using the negatives of the exponents. A basis change scales all minors by the same constant. Write $\beta$ for the order of $W_d$ there.

The minors have common scalar monodromy. Dividing them by $z^\alpha(1-z)^\beta$ removes it, since loops at zero and one generate. The quotients are entire. At infinity the orders of the minors are at least $d\nu_\infty-d(d+1)/2+j$, by adding the differentiation orders in the surviving columns. Since $\alpha\ge d\nu_0$ and $\beta\ge d\nu_1$, the quotients are polynomials of degrees at most
\[
              \lfloor d(d+1)/2-d\nu\rfloor-j\ \le\ l-j
\]
by convexity on $[0,m]$. The quotient formed from $W_d$ is nonzero at zero by the definition of $\alpha$. Scaling all quotients by the same constant gives $p_d(0)=1$.

\emph{A tail estimate on one circle.}
For $d=0$ all components vanish. Otherwise write a component in \eqref{eq:twocharts} as $a(x)x^\lambda h(x)$, with $a=1$ or $(1+x)^{-\delta}$, taking $\lambda$ from the lowest intermediate weight. Put $E=x\,d/dx$. Conjugating by $a(x)x^\lambda$ replaces $E$ by $E+\lambda+(Ea)/a$ with rational coefficients. Solving for $E^dh$ gives a computable rational system
\[
             EY=M(x)Y,\qquad
             Y=(h,Eh,\ldots,E^{d-1}h)^{\mathsf t}
                  =\sum_{j\ge0} y_j x^j .
\]

For the desired argument $x_*$ choose a rational $R$ with $x_*<R<1$, avoiding the moduli of the finitely many poles of $M$. The matrix $M$ may have poles inside the circle. The vector $Y$ itself is holomorphic on $|x|<1$ by convergence of the channel expansion, so the maximum principle below applies to $Y$ and its Taylor remainder.

Write $\|\cdot\|_R$ for the maximum on the circle, using the maximum norm on vectors and the row sum norm on matrices. Compute $K\ge\|M\|_R$ by bounding numerators and the distances to denominator roots. For $n>K$ put
\[
             P=\sum_{j<n}y_jx^j,\qquad Z=Y-P .
\]
Both $Z$ and $EZ$ vanish to order at least $n$. Thus $\|(EZ)(tx)\|\le t^n\|EZ\|_R$ for $|x|=R$, $0\le t\le1$, by the maximum principle applied to $x^{-n}EZ$. Integrating in $dt/t$ gives $n\|Z\|_R\le\|EZ\|_R$. Since $EZ=MZ+MP-EP$, applying the same maximum principle to $x^{-n}Z$ gives
\begin{equation}\label{eq:eulertail}
     \|Y(x_*)-P(x_*)\|\le
         \left(\frac{x_*}{R}\right)^n\frac{\|MP-EP\|_R}{n-K}.
\end{equation}
We may use $\sum_{j<n}(K+j)\|y_j\|R^j$ for the numerator. This stays bounded by convergence on a larger disc. For a smaller bound, after clearing the denominator of $M$ only terms of degree at least $n$ remain in the residual. Restore the known factor $a(x_*)x_*^\lambda$. This also works when $x_*$ itself is an apparent singularity of the equation.
\end{proof}

\begin{proof}[\hypertarget{proof-algcat}{Proof} of \cref{thm:algcat}]
Normalize the two unit channels by the module and opposite operators. The exchange matrices are algebraic and computable by the half-turn $\mathcal Y(a,z)b\mapsto e^{zL(-1)}\mathcal Y(a,e^{\pi i}z)b$ with the inputs interchanged as in \compref{eq:skewio}{15}{(I.3.2)}, since the powers are rational and each coefficient uses only finitely many translations. For each target space, add coefficient rows in order of increasing weight cutoff until the basis matrix has full column rank. A vector in the common kernel would give a zero operator, so this stops. The same rows then give the coordinates of every exchanged operator.

For each set of four labels use $z=2/3$. By \cref{lem:pointspan} the iterate columns at this one point span the channel space. It suffices to use inputs in the chosen number field bases by multilinearity. Enumerate such inputs, increasing both their number and the precision in \cref{lem:analyticeval}, until a square matrix of iterate columns has determinant certified to be nonzero. Spanning proves termination. Invert this matrix and use the matching product columns to compute the fusing matrix with arbitrarily small certified errors. By the vertex tensor category identification these matrices and the exchanges give the associator and braiding, with the choices in \compref{sec:fusion}{15}{Section~I.3}.

\emph{Passing from approximations to a category over a number field.}
Use the given simple labels and fusion spaces, fixing the unit bases. The arrays of associators and braidings for braided fusion categories with these data form a constructible set over $\overline{\Q}$. Indeed take the invertible matrices between the indicated direct sums of tensor products of fusion spaces and impose the unit, pentagon and hexagon identities on simple labels. Require duality maps solving the two duality identities for each simple label. These are finite polynomial conditions with existential variables, since the additive category consists of sums of the finitely many labels. Extend all maps additively. The prescribed scalar twists can also be imposed by the balancing identity.

The product of the general linear groups changing the nonunit fusion bases has finitely many orbits by \cite[Theorem 2.28 and Remark 2.33]{ENO1}, since the number of labelings is finite. Each orbit is relatively open. For closedness of the orbits of associators see \cite[Lemma 3.3]{HT}. We include the dimension argument for the braided case, since the algorithm needs to distinguish orbits at finite precision.

A stabilizer consists of the tensor structures on the identity functor respecting the braiding, normalized at the unit. There are finitely many up to tensor isomorphism by \cite[Theorem 2.31]{ENO1}. Within one isomorphism class the structures are obtained by changing one scalar per nonunit label. The kernel of this action consists of the monoidal automorphisms of the identity. If such an automorphism acts by $u$ on a simple $X$, it acts by $u^m$ on each summand of $X^{\otimes m}$. For $0\le m\le r(V)$ choose one simple summand in each tensor power, starting with the unit. Two chosen labels coincide, so the corresponding powers of $u$ agree. Hence $u$ has order at most $r(V)$ and the kernel is finite. Thus all stabilizers have dimension $r(V)-1$. All orbits have the same dimension, and the boundary of an algebraic group orbit has smaller dimension. Hence each orbit is relatively closed and therefore relatively open.

Compute closed rational boxes containing the actual arrays, of diameters tending to zero. Test by quantifier elimination over real closed fields whether every two valid arrays in the box differ by the indicated changes of bases, expressing complex entries by real and imaginary parts. The test eventually succeeds by relative openness. The box contains a valid array with algebraic entries, since the conditions and the box are defined over the real algebraic numbers. Find one by elimination. This yields the promised number field model. Testing for changes of basis and label permutations between the models, imposing equality of the twists if required, decides equivalence. For strongly rational VOAs preserving the twists gives ribbon equivalence. Comparing the central charges as well then decides equality of bulk genera.
\end{proof}

\subsection{Fields of definition for intertwining operators}

We record the uniform field statement for the formal coefficients separately. By \cref{thm:algcat} a further finite extension gives models of all the braided categories, possibly in other bases.

\begin{theorem}\label{thm:field}
Fix a real number $C$ and a positive integer $r$. There is a number field $K\subset\C$ with the following property. Every regular VOA $V$ of CFT type of rank at most $r$ satisfying either $c_{\rm eff}(V)\le C$, or $c(V)\le C$ and self-contragredience, admits a $K$-form. One can choose $K$-forms of all the simple modules and bases of all the spaces $\mathcal I_{ij}^p$ so that every coefficient of every basis intertwining operator maps the tensor product of the two input forms to the output form.
\end{theorem}

\begin{proof}
Use \compref{thm:regular}{45}{Theorem~I.6.1} and \compref{cor:bounded}{43}{Corollary~I.5.9} to bound $\dim R_V$ in the two cases. Now \cref{thm:arithmetic} gives one number field $K$ for the VOAs, their simple modules and the coefficients in question.

Here is a direct reason why the intertwining operators require no further field extension once the modules are defined over $K$. Choose homogeneous bases over $K$. In an intertwining space of dimension $d$, choose $d$ scalar entries in \compref{eq:weightout}{15}{(I.3.1)} giving coordinates. This is possible because all the entries together separate the operators. Normalize a basis by requiring its coordinate matrix to be the identity.

Extend $1$ to a $K$-basis of $\C$ and let $\pi:\C\to K$ take the coefficient of $1$. Apply it to every coefficient of each basis operator. The weights fix the powers of $z$, and the coefficient identities \eqref{eq:iojac} are finite linear equations over $K$. Thus we still have intertwining operators with the same coordinates. By uniqueness they are unchanged, so every coefficient lies in $K$.

The same argument gives the contragredient pairings over $K$. The equations for a map to the contragredient are linear over $K$ by the adjoint formula. For two simple modules paired this way, normalize one nonzero entry to one and use Schur's lemma. For the invariant form of a self-contragredient $V$ take the vacuum entry.
\end{proof}

\subsection{Finding a presentation from low products}
\begin{corollary}\label[corollary]{cor:inputsearch}
Let $C$ be rational and let $r$ be a positive integer. Suppose a table over a number field is known to be the data of \compref{thm:barerecover}{110}{Theorem~II.7.1} for a strongly rational VOA with $c\le C$ and rank at most $r$, or of \compref{thm:regshort}{168}{Theorem~III.2.5} for a regular VOA of CFT type with $c_{\rm eff}\le C$ and rank at most $r$. In either case use the general cutoff of the cited theorem. Only the indicated modes of degree $-1$ are needed.

In the first case the following smaller inputs also suffice, in the notation of \compref{eq:shortiter}{113}{(II.7.9)} and \compref{eq:barecut}{119}{(II.7.25)}.
\begin{enumerate}
\item Take $u=0$ and $L=L_5$ if no nonvacuum summand of any $(M^k)^\vee\boxtimes M^k$ has a nonzero vector of weight zero.
\item Take $u=0$ and $L=L_3$ if the VOA is positive.
\end{enumerate}
To use either reduction one must know the corresponding hypothesis in advance.

One can compute a presentation, the data of \cref{thm:arithmetic,thm:algcat} and the image of the automorphism group on $V_{\le K}$ or $V_{\le K_*}$, respectively, in the given coordinates. No bound on $\dim R_V$ need be supplied.
\end{corollary}

\begin{proof}
Run \cref{thm:arithmetic} with successive positive integer bounds on $\dim R_V$. For the input of \compref{thm:barerecover}{110}{Theorem~II.7.1} retain the strongly rational entries satisfying the charge and rank bounds. For the smaller input in \textup{(1)}, compute the fusion rules and test the weight-zero condition by \cref{prop:computeio} and the module algorithm. In \textup{(2)} simply check the lowest weights of the nonvacuum modules. For the input of \compref{thm:regshort}{168}{Theorem~III.2.5} retain the regular entries of CFT type satisfying the effective charge and rank bounds.

Test isomorphism of the input tables by polynomial equations, adjoining inverse matrices. A complex solution gives an algebraic one. The existence hypothesis ensures that a match occurs, and the respective reconstruction theorem shows that the first match suffices. Apply \cref{thm:algcat} to this entry. On the smaller truncation, the image of the automorphism group is the projection of the group preserving the input data, by the extension and uniqueness assertions. Elimination over the algebraic numbers computes this projection. The search makes no decision about realizability of arbitrary tables.
\end{proof}

\section{Families, embeddings and finite group actions}\label{sec:familieslist}

\subsection{Regular fibers in families}\label{sec:families}

A family of graded vertex algebras on a $\C$-scheme $S$ will mean a graded $\mathcal O_S$-module with $\mathcal O_S$-linear vacuum and translation and $\mathcal O_S$-bilinear mode maps in the prescribed degrees, satisfying the vertex algebra identities. We require lower truncation locally on sections. For families of VOAs of CFT type we require nonnegative grading induced by the conformal vector, with degree zero freely generated by the vacuum and with finite-dimensional homogeneous pieces on each geometric fiber.

\begin{lemma}\label[lemma]{lem:geometric}
For any algebraically closed extension $K/\C$, scalar extension induces a bijection on isomorphism classes of regular VOAs of CFT type.
\end{lemma}

\begin{proof}
Here an ordinary module has diagonalizable $L(0)$, finite-dimensional eigenspaces and weights bounded below in each coset of $\Z$ in the ground field. We use the following test. A VOA is regular precisely when every cyclic weak module is ordinary and each of its submodules is a direct summand. Indeed in the regular case a cyclic module is a finite sum of simple ordinary modules. Conversely the complement condition makes each cyclic module semisimple, and submodules of ordinary modules are ordinary. Every module is a sum of its cyclic submodules.

\emph{Transporting the test.}
Let the VOA be defined over a countable field $k$ embedded in two uncountable algebraically closed fields $F,G$ of characteristic zero. As in the proof of \compref{lem:commonfiber}{24}{Lemma~I.4.1}, every countable extension of $k$ embeds over $k$ into either field. This also applies after enlarging $k$ by countably many coefficients.

Assume regularity over $G$. Over $F$ choose a cyclic weak module $M$ and any submodule $U$. A basis adapted to $U$ is at most countable since mode words on one generator span $M$. Enlarge $k$ inside $F$ by the mode matrices, the generator and expressions for the basis vectors in terms of this generator. Embed the enlarged field in $G$. This gives a cyclic module there with the indicated submodule.

Over $G$ choose an $L(0)$-eigenbasis and a module retraction onto the submodule. Adjoin the change of basis and its inverse, the weights and the matrix of the retraction. This is still a countable extension, so it embeds back in $F$ extending the inverse of the preceding embedding. We obtain an eigenbasis of $M$ with the same multiplicities and integer weight differences, and a retraction onto $U$. This proves regularity over $F$.

\emph{Isomorphism classes.}
For a regular VOA over $K$, embed the field generated by its graded structure constants and $\overline{\Q}$ in $\C$ over $\overline{\Q}$. The resulting complex VOA is regular by the test above, hence isomorphic to one defined over $\overline{\Q}$ by \cref{thm:arithmetic}. Transport the matrices of this isomorphism and its inverse back to $K$ by the same countable extension argument. Conversely regularity persists on extension from $\C$ to $K$ by the test. Injectivity follows from the same isomorphism equations over $\C$ as in \compref{lem:commonfiber}{24}{Lemma~I.4.1}.
\end{proof}

\begin{theorem}\label{thm:family}
Let $V$ be a regular VOA of CFT type and let $\mathcal H$ be a family of $\Z$-graded vertex algebras over a $\C$-scheme $S$, with nonzero fibers and finite locally free homogeneous pieces. The functor of graded vertex algebra embeddings
\[
           V\otimes_\C\mathcal O_S\longrightarrow\mathcal H
\]
is represented by a smooth affine $S$-scheme of finite presentation. Its image in $S$ is open, and embeddings exist \'etale locally over this image.

If $\mathcal H$ is a family of VOAs of CFT type, the scheme of VOA isomorphisms from the constant family with fiber $V$ is also smooth affine of finite presentation over $S$. In fact it is the restriction of the embedding scheme to the open and closed locus where the graded ranks agree in the finite set of degrees
\begin{equation}\label{eq:isotest}
        \{2\}\ \cup\ \{h_M\in\Z_{>0}\mid M\text{ is a simple }V\text{-module}\}.
\end{equation}

More generally, in a family of VOAs of CFT type with quasi-coherent homogeneous pieces, fix an integer $D\ge1$ and assume that the pieces in degrees $0,\ldots,2B_D$ are locally of finite type. Both loci
\[
 \{s:\dim R_{\mathcal H(\bar s)}\le D\},\qquad
 \{s:\dim R_{\mathcal H(\bar s)}\le D,\ \mathcal H(\bar s)\text{ regular}\}
\]
are open. The second is a finite disjoint union of open subschemes on each of which the family is \'etale locally isomorphic to a single constant regular VOA. Here $\bar s$ denotes a geometric point over $s$.

If the pieces are locally of finite type in all weights, the $C_2$-cofinite and the regular loci are open without fixing $D$. On a nonempty connected base with all geometric fibers regular, there is a single complex VOA $V$ such that the family is \'etale locally isomorphic to $V\otimes_\C\mathcal O_S$ throughout $S$. For $S$ of finite type over $\C$ one need only test the complex fibers.
\end{theorem}

\begin{proof}
\emph{One scheme of homomorphisms.}
We first explain which pieces of the target need to be locally free. Use the finite homogeneous presentation of $V$ in \cref{prop:presentation}. We only require finite local freeness in the degrees of the generators and relations, and a vacuum line that stays free after base change. Other homogeneous pieces may be quasi-coherent. In the first assertion of the theorem these conditions hold because the vacuum is nonzero in every fiber, hence locally part of a basis in degree zero.

The relations give finitely many polynomial equations in the vector bundles of possible images of the generators. Indeed over a test ring $R$ one applies the presentation to the underlying complex vertex algebra and then extends the map $R$-linearly. This gives an affine scheme of finite presentation over $S$. All these maps are injective. The kernel in $V\otimes R$ is a $V$-submodule of a direct sum of copies of the simple adjoint module. A nonzero kernel would therefore meet $\vac\otimes R$, contrary to the vacuum condition.

For an affine test scheme $\operatorname{Spec} R\to S$ and $I\subset R$ with $I^2=0$, the sections of each pulled-back homogeneous piece surject onto its sections modulo $I$ by quasi-coherence. The kernel in the graded vertex algebra is square-zero by $R$-bilinearity. A graded homomorphism over $R/I$ restricts to a complex homomorphism on $V$. Lift it by \compref{thm:reglift}{379}{Theorem~I.B.8} and extend $R$-linearly. This proves smoothness by the infinitesimal criterion \cite[Tag 02H6]{Stacks}. Smooth morphisms are open and admit \'etale local sections over their image \cite[Tag 055U]{Stacks}.

\emph{When is an embedding an isomorphism?}
For targets of CFT type assume finite local freeness also in the degrees in \eqref{eq:isotest}. Matching the ranks of $V$ there is an open and closed condition. Over this locus the map is an isomorphism in those degrees by fiberwise injectivity. In particular the target conformal vector has a preimage in degree two, which explains the separate inclusion of $2$ in \eqref{eq:isotest}. The difference between this preimage and $\omega$ has modes $0,1$ zero on $V\otimes R$. Thus it is zero by applying \compref{lem:zeromode}{80}{Lemma~I.8.3}\textup{(1)} after every complex linear functional on $R$.

The cokernel is now a weak $V$-module with its conformal grading, concentrated in positive integral weights. If nonzero, it contains an irreducible ordinary summand by regularity, so is nonzero in a degree in \eqref{eq:isotest}. This proves surjectivity and the description of the isomorphism scheme over all test rings.

\emph{Finding neighborhoods with the required ranks.}
For the first bounded locus use \compref{eq:dimensiontest}{44}{(I.5.17)}, which holds over every algebraically closed extension of $\C$ by embedding the countable field of structure constants in $\C$. The direct sum of the cokernels defining the $C_2$-quotient in weights through $B_{D+1}\le2B_D$ is quasi-coherent of finite type. Its formation commutes with passage to a fiber. Upper semicontinuity of fiber dimension proves openness.

Let $s$ lie in the regular part of this locus. The geometric fiber is obtained from a regular complex VOA $V$ by \cref{lem:geometric}. The fiber over the residue field is simple, since an ideal extends to an ideal of the geometric fiber. In each degree $j$ through $2B_D$ choose a basis in the residue field fiber. The linear forms
\[
          a\longmapsto b_{d+j-1}a\in\mathcal H(s)_0,\qquad b\in\mathcal H(s)_d ,
\]
as $d,b$ vary, separate all vectors in the degree-$j$ fiber by simplicity and \compref{eq:singlemode}{36}{(I.5.2)}. Choose enough such rows to give an invertible square matrix on the basis. Lift the basis and the states $b$ to local sections. The matrix remains invertible near $s$ and the lifted basis generates there by finite generation and Nakayama's lemma. This proves local freeness near $s$ in all the specified degrees, including those of rank zero.

These degrees include \eqref{eq:isotest} by \compref{prop:hd}{42}{Proposition~I.5.7} and \compref{eq:BD}{43}{(I.5.13)}. For $D\ge2$ they include all degrees of the generators and relations in \cref{prop:presentation}, since no relation of negative degree was needed. For $D=1$ the fiber is the vacuum VOA and has no positive generators. Thus after shrinking about $s$ the same smooth scheme of homomorphisms already parametrizes isomorphisms.

The image contains $s$ and admits \'etale local sections. Taking the union of such neighborhoods for each isomorphism class, we obtain disjoint open sets by \cref{lem:geometric}. There are finitely many classes for fixed $D$ by \cref{thm:arithmetic}. For pieces locally of finite type in every weight take the union over $D$. On a connected nonempty base on which it is the whole base, only one such image occurs. If the base is of finite type over $\C$, it suffices to test regularity on complex fibers since any nonempty closed subset contains a complex point.
\end{proof}

On each open set for a fixed isomorphism class the isomorphism scheme is a torsor for $\Aut(V)$ in the \'etale topology. Thus the theorem allows nontrivial gluing by automorphisms even when all fibers are isomorphic.

\begin{corollary}\label[corollary]{cor:gradedlocal}
Let $(A,\mathfrak m)$ be any commutative local $\C$-algebra with residue field $\C$, and let $B$ be a $\Z$-graded vertex algebra over $A$ with each homogeneous piece finitely generated over $A$. Suppose a graded isomorphism $B/\mathfrak m B\simeq V$ is given for a regular VOA $V$ of CFT type. Put $A'=A/\operatorname{Ann}_A B$.
\begin{enumerate}
\item Each $B_n$ is free over $A'$ of rank $\dim V_n$. In particular, if the vacuum has zero annihilator then $B$ is free over $A$.
\item The given isomorphism lifts after an \'etale neighborhood of the closed point of $\operatorname{Spec} A'$. If $A$ is henselian, it lifts to a graded isomorphism $B\simeq V\otimes_\C A'$ over $A'$ itself. If a conformal vector induces the grading of $B$ and reduces to that of $V$, the isomorphisms preserve it.
\end{enumerate}
Neither a flatness assumption nor a nilpotence assumption is needed.
\end{corollary}

\begin{proof}
Part \textup{(1)} only uses simplicity and CFT type of the special fiber. By Nakayama's lemma the negative pieces vanish and $B_0=A'\vac$ since the annihilator of the vacuum is that of $B$. For each $n>0$ use the single modes into the vacuum line from the proof of \cref{thm:family}. It uses only the graded products and the equality $B_0=A'\vac$. The lifted basis generates over the local ring and is independent by its invertible evaluation matrix.

Apply \cref{thm:family} over $\operatorname{Spec} A'$ to the underlying graded family. By part \textup{(1)} the embedding scheme already parametrizes isomorphisms, degree by degree. A smooth morphism has an \'etale local section through the specified complex point by the construction in \cite[Tag 055U]{Stacks}. For henselian $A$, its quotient $A'$ is henselian by the simple-root criterion, and the pointed \'etale neighborhood admits a section \cite[Tag 04GG]{Stacks}. The conformal vector assertion follows as in \cref{thm:family}.
\end{proof}

\subsection{Finitely many orbits of embeddings}

We now fix the target. A tangent vector to the space of embeddings is a derivation into that target. By \compref{thm:reglift}{379}{Theorem~I.B.8} it is given by a single zeroth mode. We first give an orbit criterion that does not require the acting group to be algebraic.

\begin{lemma}\label[lemma]{lem:orbitrank}
Let a group act on the complex points of a scheme $Z$ of finite type over $\C$. Suppose that through each $z$ we have a holomorphic map $a\mapsto\phi_z(a)$ near zero in a fixed finite-dimensional complex vector space, with $\phi_z(0)=z$ and image in its orbit. Assume that the differential $D_z$ at zero depends algebraically on $z$ in local coordinates. The points where $\operatorname{im}D_z=T_zZ$ meet at most one orbit per irreducible component.
\end{lemma}

\begin{proof}
In a chart with $n$ coordinates let $J_z$ be the Jacobian of the defining equations. We have $J_zD_z=0$, so the condition is
\begin{equation}\label{eq:orbitrank}
                   \operatorname{rank}J_z+\operatorname{rank}D_z=n .
\end{equation}
Since the sum is at most $n$, this is the union over $r$ of the open conditions $\operatorname{rank}J_z\ge r$, $\operatorname{rank}D_z\ge n-r$.

Choose equations whose differentials give a basis of the row space of $J_z$. Near $z$ their common zeros form a complex manifold with tangent space $\ker J_z$. Under \eqref{eq:orbitrank} the map $\phi_z$ is a submersion onto this manifold near $z$. Thus the orbit contains an analytic neighborhood of $z$ in $Z$. This also proves smoothness at $z$. Indeed the remaining equations vanish on a neighborhood in that manifold, so the dimension at $z$ is $\dim\ker J_z$, equal to the tangent dimension.

On each irreducible component the open set in \eqref{eq:orbitrank}, if nonempty, is connected also in the analytic topology \cite[Proposition 2.4]{SGAone}. Its partition by orbits is a partition into open subsets and hence has only one part.
\end{proof}

\begin{theorem}\label{thm:embedding}
Let $U$ be regular of CFT type and $H$ a $\Z$-graded vertex algebra with finite-dimensional graded pieces. Assume $H\ne0$. The scheme of graded vertex algebra embeddings $U\to H$ is smooth and affine of finite type. There are only finitely many orbits under postcomposition by the group generated by $\exp(u_0)$, $u\in H_1$. If $H$ is a VOA of CFT type this group lies in $\Aut(H)$.
\end{theorem}

\begin{proof}
Apply \cref{thm:family} over $\operatorname{Spec}\C$ for representability and smoothness. It remains to show that the indicated group of exponentials has only finitely many orbits.

Each $u_0$ for $u\in H_1$ is a degree-zero derivation, so it exponentiates on the finite-dimensional graded pieces. In the VOA case $u_0\omega_H=0$ by skew symmetry since $L_H(1)u$ is a multiple of the vacuum. This proves the automorphism assertion.

At an embedding $\iota$ a tangent vector is a graded homomorphism $\iota+\e\delta$ over $\duals$. Comparing coefficients of $\e$ gives
\[
          \delta(a_jb)=(\iota a)_j\delta b+(\delta a)_j\iota b .
\]
Here $H$ is a weak $U$-module via $\iota$, with compatible translation $T_H$. By skew symmetry the second term is the right action for this translation. Thus \compref{eq:reginner}{379}{(I.B.26)} gives
\begin{equation}\label{eq:grasstangent}
                 \delta a=u_0\iota a
                      \qquad\text{for some }u\in H_1\text{ and all }a\in U.
\end{equation}
This is the differential of $u\mapsto\exp(u_0)\iota$ at zero, linear in the images of the generators. The criterion in \cref{lem:orbitrank} therefore holds at every embedding. In particular each orbit is open in the analytic topology, and there are at most as many orbits as irreducible components.
\end{proof}

\subsection{Effective lists of extensions and finite group actions}

\begin{theorem}\label{thm:extlist}
Given $D\ge1$, one can list, up to isomorphism, all conformal inclusions $U\subseteq W$ of VOAs of CFT type with $U$ regular, $\dim R_U\le D$ and $W$ simple. One can keep the source marked, that is, take only isomorphisms over a chosen representative $U$. For each inclusion one can compute all intermediate subalgebras with their inclusions and the group $\Aut_U(W)$ acting on them. All data can be taken over a computable number field.

In particular one can list all pairs $(W,G)$ with $W$ simple of CFT type, $G\subseteq\Aut(W)$ finite, $W^G$ regular and $\dim R_{W^G}\le D$, up to isomorphisms carrying one subgroup to the other. No bound on $|G|$ is needed as input.

Finiteness up to isomorphism still holds with upper bounds on $c_{\rm eff}(U)$ and $r(U)$ in place of $D$, with $U=W^G$ in the second assertion.
\end{theorem}

\begin{proof}
By \compref{lem:spread}{44}{Theorem~I.5.11}, \compref{lem:cn}{39}{Corollary~I.5.5}, and \compref{thm:index}{239}{Theorem~III.3.5},
\begin{equation}\label{eq:extbound}
       \dim R_W\le D + D^{B_D+1}\sum_{i\ne0}\lfloor f_i\rfloor .
\end{equation}
Indeed on each copy of $M^i$ the space spanned by $x_p v$ for $x$ in the chosen representatives of $U$, $p\le-2$, is contained in $C_2(W)$. On the vacuum copy we can divide out by $C_2(U)$. The right side is computable from $D$ and the fusion rules of $U$, since the $f_i$ are spectral radii of integral matrices.

Apply \cref{thm:arithmetic} first to $U$ and then, by \compref{prop:interregular}{238}{Proposition~III.3.4} and \eqref{eq:extbound}, to $W$. The condition on the image of the conformal vector is a closed condition on the solutions of the presentation equations in \cref{prop:presentation}. The solution set is invariant under $\Aut(W)$ and has finitely many orbits by \cref{thm:embedding}. We can compute representatives as in \cref{thm:arithmetic}, testing by quantifier elimination for a point outside all orbits already found. By \cref{cor:fulltrunc} both automorphism groups are given by polynomial conditions on finite graded changes of basis, and composition is computed on generators. Allow precomposition by $\Aut(U)$ to forget the marking. The pointwise fixer is finite by \compref{thm:index}{239}{Theorem~III.3.5} and its elements and multiplication table can be found by solving the stabilizer equations.

We describe the finite calculations for the intermediate algebras. Write $W=\bigoplus_i E_i\otimes M^i$, where the $M^i$ are the inequivalent simple $U$-modules. We first determine the multiplicity spaces $E_i$. Take finite homogeneous strong generators of $U$ of positive weight. For each lowest weight $h_i\in\Z_{\ge0}$ find the simultaneous kernel in $W_{h_i}$ of their modes of negative degree. Only the degrees $-h_i,\ldots,-1$ need testing. Other lowest weights give zero multiplicity.

The kernel is precisely the sum of the simple tops at $h_i$. Indeed project a vector in it to any simple summand. A nonzero projection generates the summand by modes of the chosen generators. In such strings we may move all modes of negative degree to the right by \compref{lem:negativewords}{43}{Lemma~I.5.10}\textup{(2)}. They kill the projection, so the generated weights are at least $h_i$. Conversely every top vector belongs to the kernel.

To obtain $E_i$, compute the maps from the top of $M^i$ into the kernel commuting with the zero modes of the generators. Their classes generate Zhu's algebra. Indeed modulo lower filtration a $(-1)$-product is the Zhu product and the $(-j)$-products with $j\ge2$ vanish, by the surjection $R_U\to\operatorname{gr}A(U)$. By semisimplicity and Zhu's correspondence the top maps extend uniquely to $U$-module maps. For each requested higher weight find a basis of words on the top by enumeration and apply the same words to its image.

With this decomposition, compute the restrictions of the product $E_i\otimes E_j\to\bigoplus_k E_k\otimes\mathcal I_{ij}^k$ in \compref{eq:twoinputs}{239}{(III.3.5)} using the bases of intertwining operators from \cref{thm:arithmetic}. Take finite matrix coefficients in order of increasing bound on the three levels until the evaluation matrix has full column rank. The common kernel is zero by linear independence, so this stops. Now solve the finite systems of \compref{thm:intermediates}{241}{Theorem~III.3.6} and test inclusions by linear algebra. Restricting the group elements to the multiplicity spaces gives their action. All steps use finitely many algebraic extensions of the chosen number field.

Finally \compref{thm:index}{239}{Theorem~III.3.5} recognizes exactly the fixed points and recovers the unique group. The last finiteness claim uses \compref{thm:regular}{45}{Theorem~I.6.1} to bound $\dim R_U$ and makes no claim to compute this bound from the two upper bounds.
\end{proof}

\begin{corollary}\label[corollary]{cor:actionlist}
Given integers $D,N\ge1$ one can list, up to isomorphism, all regular VOAs $W$ of CFT type with $\dim R_W\le D$ together with a subgroup of $\Aut(W)$ of order at most $N$. One can compute presentations of the fixed-point VOAs and the inclusions, and in particular the maximum dimension of their $C_2$-quotients. For strongly rational holomorphic $W$ one can replace $D$ by the central charge.
\end{corollary}

\begin{proof}
For each $W$ from \cref{thm:arithmetic} and each group $H$ of order at most $N$, given by a multiplication table, solve the equations for faithful actions in the algebraic group $\Aut(W)$. These are locally closed conditions. There are finitely many conjugacy classes. In fact a tangent vector at an action $\alpha$, translated to the identity in each factor, satisfies
\[
       v(gh)=v(g)+\operatorname{Ad}(\alpha(g))v(h).
\]
Averaging over $h$ gives $v(g)=u-\operatorname{Ad}(\alpha(g))u$ with $u$ the average of $v(h)$. This is the differential of conjugation by $\exp(u)$ at zero. The displayed formula depends algebraically on $\alpha$, so \cref{lem:orbitrank} applies. Compute representatives by quantifier elimination, also identifying actions under changes of the group labels.

The invariants $U=W^H$ are regular by \cite[Theorem 1.1]{SY}. Compute bases by averaging in each requested weight and restrict the products. Start at $d=1$ and replace $d$ by $\dim(R_U)_{\le B_{d+1}}$ until it no longer changes. By \compref{eq:dimensiontest}{44}{(I.5.17)} each step strictly increases $d$ if $d<\dim R_U$, and $d$ never exceeds this finite dimension. Thus the final value is exactly $\dim R_U$. Use \cref{prop:presentation} to finish. One can reduce the number of weights inspected by testing gaps as in \compref{lem:spread}{44}{Theorem~I.5.11}\textup{(2)}.
\end{proof}

\section{Effective classification for weakly group-theoretical module categories}\label{sec:wgt}

We can now give numerical inputs for \cref{thm:arithmetic} beyond the holomorphic case. A fusion category is \emph{weakly group-theoretical} if it is categorically Morita equivalent to a nilpotent fusion category, that is, one obtained from vector spaces by a sequence of finite group extensions \cite[Definition 1.1]{ENO}. Such a category is weakly integral (its Frobenius--Perron dimension is an integer), since each extension multiplies the Frobenius--Perron dimension by the group order and Morita equivalence preserves this dimension. We use no converse. Recall that a category is \emph{pointed} if all simple objects are invertible.

\begin{theorem}\label{thm:wgt}
Given a nonnegative rational number $C$ and an integer $b\ge1$, one can list up to isomorphism all regular VOAs of CFT type with weakly group-theoretical module category such that
\[
       c_{\rm eff}(V)\le C,\qquad
       \#\{h_i+\Z\mid M^i\text{ simple}\}\le b .
\]
The output includes all the data in \cref{thm:arithmetic}. In particular the maximum of $\dim R_V$ in this class is computable. The second bound can be replaced by a rank bound. For strongly rational VOAs in this class one can use the central charge in place of the effective central charge.

More generally, on the list of \cref{thm:arithmetic} one can decide which module categories are weakly group-theoretical.
\end{theorem}

The proof uses two finite group actions. We first construct a holomorphic extension of the eighth tensor power of a positive strongly rational VOA with pointed module category. We then realize the tensor square of the positive VOA associated to a member of the list as finite group fixed points in such a pointed example. The two steps do not require that a group acting at one step lift to the other.

\begin{lemma}\label[lemma]{lem:eight}
Let $P$ be a positive strongly rational VOA with pointed module category of rank $s$. Then $P^{\otimes8}=H^L$ for a strongly rational holomorphic VOA $H$ and a finite abelian group $L$ of order $s^4$. In particular $c(P)$ is a nonnegative integer.
\end{lemma}

\begin{proof}
Use the metric group $(A,q)$ of the simple modules of $P$, with $q(x)=h_x+\Z\in\Q/\Z$ by \cite[Theorems 3.4 and 3.6]{EMS}. We use the usual identification of the categories of tensor products with Deligne products \cite[Theorem 5.1]{McTensor}. These tensor products are regular by \compref{lem:tensorregular}{251}{Lemma~I.7.1} and self-contragredient by the tensor product of the invariant forms.

Let $N$ annihilate the values of $q$, and write $N-1=a^2+b^2+c^2+d^2$ by the four-square theorem. The integral matrix
\[
 D=\begin{pmatrix}
 a&-b&-c&-d\\
 b&a&-d&c\\
 c&d&a&-b\\
 d&-c&b&a
 \end{pmatrix}
       \qquad\text{satisfies}\qquad D^{\mathsf t}D=(N-1)I .
\]
For $q_4(x)=\sum_{j=1}^4q(x_j)$ on $A^4$, expansion by the associated bilinear form gives $q_4(Dx)=(N-1)q_4(x)$. The mixed terms vanish by orthogonality of the columns. Thus the graph $K=\{(x,Dx)\mid x\in A^4\}$ is isotropic in $A^8$. Its order $s^4$ gives $K=K^\perp$. By \cite[Theorem 4.2]{EMS} the sum of the modules in $K$ has a strongly rational holomorphic extension structure $H$. The character group $L$ of $K$ acts faithfully by the $K$-grading and fixes precisely $P^{\otimes8}$. Since $8c(P)=c(H)$ is a nonnegative multiple of eight, the last assertion follows.
\end{proof}

\begin{proposition}\label[proposition]{prop:wgtcover}
For a positive strongly rational VOA $A$ the following conditions are equivalent.
\begin{enumerate}
\item $\operatorname{Rep}(A)$ is weakly group-theoretical.
\item There are a positive strongly rational VOA $P$ with pointed module category and a finite subgroup $G\subseteq\Aut(P)$ such that $A^{\otimes2}\simeq P^G$.
\end{enumerate}
In this case $c(A)\in\tfrac12\Z_{\ge0}$ and $|G|^2 r(P)=F(A)^2$.
\end{proposition}

\begin{proof}
We recall how the categorical reduction is realized by VOAs. For a positive strongly rational VOA $B$ let $\mathcal E\simeq\operatorname{Rep}(G)$ be a Tannakian subcategory of $\mathcal C=\operatorname{Rep}(B)$, that is, a full symmetric tensor subcategory with the usual symmetry of representations. Its twist is trivial. Indeed categorical dimensions are positive, so the spherical structure restricts to the usual one by uniqueness of the positive dimension character and the scalar comparison of pivotal structures on simples. The braiding then determines the twist.

The algebra of functions on $G$ with left translation is connected \'etale in $\mathcal C$ by \cite[Example 3.3(i)]{DMNO}. By \cite[Theorem 3.2]{HKL} the corresponding conformal extension $P$ of $B$ is of CFT type. The algebra is simple since its ideals are the translation-invariant ideals of the function algebra, so $P$ is simple and strongly rational by \cite[Theorem 4.10]{CMSY}. It is positive because a simple $P$-module with weight zero would contain the vacuum $B$-module. By free-module adjunction it would then receive a nonzero map from the unit $P$ and be $P$ itself. Negative weights are excluded by restriction. Right translation acts by VOA automorphisms with $P^G=B$.

Conversely a finite group extension $B=P^G$ as above corresponds to such a function algebra. Indeed \cite[Corollary 4.8]{McOrb} and \cite[Theorem 1]{DMC} identify the subcategory of the summands of $P$ with $\operatorname{Rep}(G)$. The connected separable commutative algebra $P$ in it is the algebra of functions on a transitive $G$-set. Separability holds inside the subcategory by fullness. Its dimension $|G|$ makes this a free transitive set.

In either direction, the local module category $\operatorname{Rep}(P)$ is the neutral component of the de-equivariantization of $\mathcal C$ by $\mathcal E$, by \cite[Theorem 3.65]{CKM}, \cite[Example 3.14]{DMNO} and \cite[Proposition 4.56]{DGNO}. The de-equivariantization is faithfully $G$-graded with this neutral component, and its equivariantization is $\mathcal C$. Thus, if $\operatorname{Rep}(P)$ is pointed, $\mathcal C$ is weakly group-theoretical by \cite[Proposition 4.1]{ENO}. Taking $B=A^{\otimes2}$ and then its first tensor factor proves \textup{(2)} $\Rightarrow$ \textup{(1)}.

For the converse, take a maximal Tannakian subcategory of $\operatorname{Rep}(A^{\otimes2})$. The resulting neutral component is called its core. We show that it is pointed. By \cite[Theorem 1.1]{Nat}, the core of each of $\operatorname{Rep}(A)$ and $\operatorname{Rep}(A^{\otimes2})$ is pointed or a product of a pointed category and an Ising category. These cores are nondegenerate, and each has the same Witt class as the category from which it is obtained by \cite[Proposition 5.4]{DMNO}. In the Witt group the pointed subgroup has exponent eight. Every Ising class has order sixteen and its square is pointed, by \cite[Sections 5.3 and 6.4(3)]{DMNO}. It follows that $[\operatorname{Rep}(A)]^2$ belongs to the pointed subgroup and the core of $\operatorname{Rep}(A^{\otimes2})$ cannot have an Ising factor. The extension from this maximal Tannakian subcategory gives \textup{(2)}. The remaining assertions follow from \cref{lem:eight} and \compref{thm:index}{239}{Theorem~III.3.5} and $c(P)=2c(A)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:wgt}]
Test weak integrality first using the fusion rules. When it holds, \compref{prop:weakreg}{170}{Proposition~III.2.7} gives a positive strongly rational VOA $A=(V,\Omega)$ on the same vertex algebra with the same braided fusion category by \compref{cor:regcat}{165}{Corollary~III.2.2} and its proof. The twists may change. We have $c(A)=c_{\rm eff}(V)$ and $F(A)=F(V)$. Recall from \compref{lem:tensorCtwo}{53}{Lemma~II.2.5} that for any VOAs $X,Y$,
\begin{equation}\label{eq:rtensor}
              R_{X\otimes Y}\simeq R_X\otimes R_Y .
\end{equation}

It follows already that we can test membership given the output of \cref{thm:arithmetic}. Find a correction over the field of definition by linear algebra, compute $A^{\otimes2}$ and use \cref{thm:extlist} with its known $C_2$-dimension to list the simple conformal extensions over this source. Test for a pointed extension and the fixed-point equality of \compref{thm:index}{239}{Theorem~III.3.5}. Every such extension is positive strongly rational by the restriction argument above and \cite[Theorem 4.10]{CMSY}. This is exactly the test of \cref{prop:wgtcover}.

Now suppose only $C,b$ are given. Let $n$ be the least common denominator of the lowest weights. Recall the explicit integer
\[
 L(b)=\operatorname{lcm}\{p^a\le 8b\mid p\text{ prime},\ a\ge1,\
                |((\Z/p^a\Z)^\times)^2|\le b\}.
\] By \compref{cor:regspectrum}{176}{Corollary~III.4.2} we have $n\mid L(b)$, since $n$ is the projective order of $T$. Since $c_{\rm eff}(V)\le C$, comparison of the exponents in \compref{eq:weakindex}{183}{(III.4.14)} prime by prime gives
\[
          F(V)\ \mid\ M,\qquad
          M=\prod_{p^a\parallel L(b)}
                  p^{\lfloor C(a+1/(p-1))\rfloor}.
\]
In the cover of \cref{prop:wgtcover} we have $|G|^2 r(P)=F(V)^2$, so $|G|$ divides $M$ and $r(P)$ divides $M^2$. Also $c(P)=2c_{\rm eff}(V)\le2C$.

By \cref{lem:eight}, $P^{\otimes8}$ is the fixed algebra of a group of order $r(P)^4\le M^8$ on a holomorphic VOA of charge $8c(P)\le16C$. Apply \cref{cor:actionlist} to holomorphic VOAs of charges in $8\Z\cap[0,16C]$ with groups of order at most $M^8$. This bounds $\dim R_{P^{\otimes8}}$ effectively, hence $\dim R_P$ by \eqref{eq:rtensor}. Apply \cref{cor:actionlist} again with this last bound and group order at most $M$. Since $P^G\simeq A^{\otimes2}$, this bounds $\dim R_{A^{\otimes2}}=(\dim R_V)^2$ effectively. We may use all the outputs at both stages when taking maxima.

Finally run \cref{thm:arithmetic} with the resulting bound, using the membership test and the computed weights to select the required classes. A rank bound also bounds the number of residues, and the strongly rational members are positive by \compref{prop:weakint}{128}{Proposition~II.5.7}. This proves all assertions.
\end{proof}

\section{Fusion rules and the rank-two bound}\label{sec:fusionlow}

\subsection{Two pairs of dual labels}\label{sec:lowtrace}

We use the four-point channels described before \cref{lem:pointspan}. For a strongly rational VOA, $i^\vee$ denotes the dual label, and $O=M^o$ is the simple object whose column gives $S_{io}/S_{0o}=\operatorname{FPdim}M^i$. We denote by $\mathcal B_i$ a nonzero operator from a simple module and its dual to the vacuum module, with the ordered contragredient pairing $(\, ,\,)_i$ normalized by \compref{eq:pairingio}{15}{(I.3.3)}. Use $\proj_t$ for projection onto weight $t$ and $\mathcal Y_t(a,b)=\proj_t\mathcal Y(a,1)b$. On $V$ we normalize the invariant form by $(\vac,\vac)=1$.

The next estimate will give the second insertion for the two-point traces in ranks two and three. We will also use its equality case to recognize subalgebras from fusion rules.

Write $W^i$ for a simple module of a strongly rational VOA, with lowest weight $h_i$. In a fusion product $ij$ use $n_t(ij)=(N_{ij}^t)^2$ and put
\[
                  H(ij)=\sum_t\left(n_t(ij)h_t+\binom{n_t(ij)}2\right).
\]
All four-point functions below have the conventions of \compref{eq:modulefour}{16}{(I.3.8)}.

\begin{lemma}\label[lemma]{lem:pairchannels}
Take the labels $j^\vee,i,i^\vee,j$ at $1,z,0,\infty$. Suppose the only common summand of $ii^\vee,jj^\vee$ with trivial twist is the unit. Suppose also that at least one of $j^\vee i,ji$ is multiplicity free with distinct twists on its summands. Then the four-point monodromy is irreducible.

Let $m$ be the number of channels, $s$ the sum of the four input weights and $b$ the sum of lower bounds on the intermediate weights in all three channel bases, with each channel counted separately. For any nonzero vector of functions in the span at these weights,
\begin{equation}\label{eq:NStotal}
                          b-ms\le\binom m2 .
\end{equation}
At equality all the bounds are attained, and the Wronskian has no zeros away from $0,1,\infty$. In computing $b$ from the lowest module weights one can use $H(j^\vee i)$ and $H(ji)$ at one and infinity respectively, including when one of these products has multiplicities.
\end{lemma}

\begin{proof}
At zero the vacuum line is an isolated eigenspace of the loop. At one or infinity we have simple spectrum by hypothesis. Between these two bases the vacuum entry on every eigenline in the second basis is nonzero in both directions. Indeed, by the duality triangles the vacuum contraction and its dual correspond, up to nonzero scalars, to the identity on the relevant tensor product and the categorical trace on its endomorphisms. Each simple projection is nonzero and has nonzero trace. For the pairing at infinity one can exchange the two inputs paired at zero first. This preserves the vacuum line and its dual, with nonzero exchange factors. Any nonzero invariant subspace contains an eigenline in the second basis, hence the vacuum line by projection and then every eigenline in the second basis.

Irreducibility gives linear independence of all the components of a nonzero vector by continuing a putative relation. Use the three channel bases in \compref{eq:sphereorders}{17}{(I.3.9)} to obtain \eqref{eq:NStotal}. Equality leaves no room for a higher order in any entry or for a zero of the Wronskian away from the punctures. At one the channels through $t$ occur $n_t(j^\vee i)$ times, by rigidity. At infinity they occur $n_t(ji)$ times up to duality, which preserves weights. Within each such group take linear combinations with distinct leading powers. Their orders increase by at least $0,1,\ldots,n_t-1$ over the common lower bound, giving the stated contributions.
\end{proof}

\subsubsection{Detecting a tensor of fixed total weight}

We need just the product to the vacuum module, even when the two input weights vary. For the first terms of a two-point trace we need only inputs killed by $L(1)$. A change of coordinate then keeps the estimate in terms of their total weight.

\begin{lemma}\label[lemma]{lem:channelprobe}
Suppose $ii^\vee$ is multiplicity free with distinct twists on its $m$ summands. Let
\[
          0\ne B=\sum b\otimes c'\ \in
             \bigoplus_{s+t=d} (W^i_s\cap\ker L(1))
                      \otimes(W^{i^\vee}_t\cap\ker L(1)),
            \qquad b\in W^i_s,\quad c'\in W^{i^\vee}_t .
\]
For each summand $p$ in $ii^\vee$ use a basis operator $\mathcal I^p\in\mathcal I_{i\,i^\vee}^p$, with $\mathcal I^0=\mathcal B_i$. Let $l_p$ be the first weight $r$ at which
\[
                  B_r^p=\sum \mathcal I^p_r(b,c')
\]
is nonzero. All $l_p$ are finite and
\begin{equation}\label{eq:traceprobe}
                  \sum_{p\subset ii^\vee} l_p
                   \le 2md+\binom m2-H(ii^\vee)-H(ii).
\end{equation}
More generally take $j$ as in \cref{lem:pairchannels} with $jj^\vee$ multiplicity free, and let $r$ be the number of common summands of $ii^\vee,jj^\vee$. If $a\in W^{j^\vee}_A$, $v\in W^j_E$ satisfy
\begin{equation}\label{eq:leadingtranslate}
                    (v,\mathcal J^p(a,1)e^{-L(1)/2}B^p_{l_p})_j\ne0
\end{equation}
for some common summand $p$ and $\mathcal J^p\in\mathcal I_{j^\vee p}^{j^\vee}$, then
\begin{equation}\label{eq:outsideprobe}
            \sum_{p\subset ii^\vee\cap jj^\vee} l_p
                \le r(d+A+E)+\binom r2-H(j^\vee i)-H(ji).
\end{equation}
\end{lemma}

\begin{proof}
With the outside vectors $a,v$ take the sums of the channels in \compref{eq:modulefour}{16}{(I.3.8)} for the input pair $b,c'$, multiplying each summand by
\[
                              z^d(1-z)^s .
\]
Here we use basis operators $\mathcal J^p$ for all common summands. The extra powers have the same monodromy for every term. At one and infinity the intermediate labels are the summands of $j^\vee i$ and $(ji)^\vee$, respectively. For label $t$ in those bases the orders are at least $h_t-A$ and $h_t-d-E$, respectively, by the expansions after \compref{eq:modulefour}{16}{(I.3.8)}.

At zero the component through $p$ has order at least $l_p$, provisionally allowing $+\infty$. If $l_p$ is finite, its coefficient at this power is the left side of \eqref{eq:leadingtranslate}. In fact the $L(1)$ commutator gives
\[
         L(1)\mathcal I^p_u(b,c')
                   =(u-1+2s-d)\mathcal I^p_{u-1}(b,c').
\]
Iterating $\nu$ times shows that $L(1)^\nu B^p_{u+\nu}$ is the sum of $\mathcal I^p_u(b,c')$ with multiplier $\prod_{j=0}^{\nu-1}(u+j+2s-d)$, a polynomial in $s$ with leading coefficient $2^\nu$. Thus for the multiplier $(-1)^\nu\binom s\nu$ from $(1-z)^s$ the same sum is $(-1/2)^\nu L(1)^\nu B^p_{u+\nu}/\nu!$ plus terms involving only $L(1)^j B^p_{u+j}$ for $j<\nu$. All coefficients below $l_p$ vanish and the leading terms give the exponential in \eqref{eq:leadingtranslate}.

By \cref{lem:pairchannels} the components are independent whenever this vector of sums is nonzero. The multipliers modify the monodromy by a scalar character and so preserve irreducibility. The sum of orders at zero is at least the sum of the $l_p$ over the common summands. The independence also rules out any $l_p=+\infty$ for these summands. At the other two points the sum is at least $H(j^\vee i)+H(ji)-r(d+A+E)$. Thus \compref{eq:sphereorders}{17}{(I.3.9)} gives \eqref{eq:outsideprobe}. Condition \eqref{eq:leadingtranslate} ensures nonvanishing.

For $j=i$ the hypotheses hold by the condition on $ii^\vee$. Choose a nonzero component of $B$ with weights $s_*,t_*$ and take $A=s_*,E=t_*$. The vector of sums is nonzero for some such $a,v$. Indeed at one the coefficient at order $-A$ in the vacuum channel pairs $a$ with $b$ and $v$ with $c'$, up to a fixed nonzero factor. The latter pairing forces $t=t_*$ and hence $s=s_*$. The first is the ordinary pairing up to a nonzero scalar by \compref{eq:pairingio}{15}{(I.3.3)}. Moving $e^{L(-1)}$ to the second slot produces $e^{L(1)}b=b$, and only the component of weight $s_*$ of $e^{L(1)}a$ pairs with $b$. We obtain finiteness of all $l_p$ and \eqref{eq:traceprobe}.
\end{proof}

\begin{corollary}\label[corollary]{cor:vacuumcutoff}
Let $W^i$ be a simple module of a strongly rational VOA for which $ii^\vee$ is multiplicity free with distinct twists on its $m$ summands. Put
\[
             \delta_i=4mh_i+\binom m2-2H(ii^\vee)-H(ii).
\]
Then $\delta_i$ is a nonnegative integer, and the vacuum product gives an injection
\[
      W^i_{h_i}\otimes W^{i^\vee}_{h_i}\longrightarrow V_{\le\delta_i},
        \qquad b\otimes c'\longmapsto
                           \proj_{\le\delta_i}\mathcal B_i(b,1)c'.
\]
In particular $\delta_i=0$ forces the lowest space to be a line.
\end{corollary}

\begin{proof}
With all four inputs of lowest weight, the product of the three loop determinants gives integrality by the powers after \compref{eq:modulefour}{16}{(I.3.8)}. The binomial corrections in $H$ are integers. Apply \eqref{eq:traceprobe} with $d=2h_i$, using $l_p\ge h_p$ for $p\ne0$. For every nonzero tensor this gives $0\le l_0\le\delta_i$.
\end{proof}

\begin{corollary}\label[corollary]{cor:firsttrace}
Take $i$ as in \cref{lem:channelprobe}. Let $0\ne x\in V$ be homogeneous with $L(1)x=0$. Write $Y_i$ for the action on $W^i$ and let $d$ be the least $s+t$ with
\[
                  \proj_s Y_i(x,1)W^i_t\ne0 .
\]
There is an ordinary homogeneous $w$ of weight at most
\[
               2md+\binom m2-2H(ii^\vee)-H(ii)
\]
for which
\begin{equation}\label{eq:firsttrace}
             \sum_{s+t=d}
             \tr_{W^i_t}\big(\proj_t Y_i(w,1)\proj_s Y_i(x,1)\big)\ne0 .
\end{equation}
Any upper bound on $l_0$ valid for all the tensors in \cref{lem:channelprobe} at this $d$ will do.
\end{corollary}

\begin{proof}
The minimum exists because the annihilator of a nonzero module is an ideal. Regard the indicated components of $Y_i(x,1)$ as a tensor in the sum of $W^i_s\otimes W^{i^\vee}_t$ using the contragredient pairing. Both slots are killed by $L(1)$. Indeed the $L(1)$ commutator on the output uses components with smaller weight sum, as the term with $Tx$ is obtained by differentiation. On the input side the $T$ commutator shows that the map kills translates from weight $t-1$.

To see the precise rescaling, write the tensor as $\sum b\otimes c'$ with weights $s,t$ as in \cref{lem:channelprobe}. For $w$ of weight $P$, \cite[(4.54)]{LiReg} gives, up to a single nonzero scalar fixed by the choice of $\mathcal B_i$ and pairing,
\[
       (\mathcal B_i(b,1)c',w)
         =e^{\pi i s}\langle c',Y_i(w,-1)b\rangle
         =(-1)^P e^{\pi i t}\langle c',Y_i(w,1)b\rangle .
\]
The two exponentials of $L(1)$ act trivially, and the mode paired with $c'$ has power $t-s-P$. Apply \cref{lem:channelprobe} to $\sum e^{-\pi i t}b\otimes c'$. Pair its first nonzero vacuum output with some $w\in V_{l_0}$. The displayed formula gives \eqref{eq:firsttrace}. Finally use \eqref{eq:traceprobe} and $l_p\ge h_p$ for the stated bound.
\end{proof}

\begin{lemma}\label[lemma]{lem:fibspans}
Let $P$ be a simple module of a strongly rational VOA with $P\boxtimes P\simeq V\oplus P$ and $\theta_P\ne1$. Put $h=h_P$ and $K_P=(7h+1)/2$.
\begin{enumerate}
\item For a nonzero operator $\mathcal I$ of type $\mathcal I_{PP}^P$, every weight $u$ and $\lambda\in\C$, the space $P_u$ is spanned by the projections of $e^{\lambda T}\mathcal I(v,1)w$ with $\wt v+\wt w\le u+K_P$.
\item In \cref{lem:channelprobe} with $i=P$ one has
\[
             l_0\le \min\{4d+1-3h,\ 3d+(3h+3)/2\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose \textup{(1)} fails for $\lambda=0$, and let $u$ be the least weight where it fails. Choose $0\ne a\in P_u$ annihilating the proposed span under the contragredient pairing. Then $a$ annihilates the weight-$u$ parts of $TP$ and $z_nP$ for $z\in V_+$ and $n<0$. Indeed expand the lower input in the proposed span. Commuting $z_n$ through $\mathcal I(v,1)$ increases the sum of the weights by at most $\wt z-n-1$ since the new first inputs are $z_j v$ with $j\ge0$. Translating a product increases the sum by one. Thus $a$ is primary, by taking adjoints of $T$ and of the modes $L(-m)=\omega_{1-m}$ for $m\ge2$. Thus $e^{L(1)}e^{\pi iL(0)}a=e^{\pi i u}a$. By \compref{eq:skewio}{15}{Equation~(I.3.2)} and \compref{eq:fixedtranspose}{16}{Equation~(I.3.5)}, fields with input $a$ between $V$ and $P$ vanish on blocks of weight sum less than $u$. Between $P$ and $P$ they vanish through sum $u+K_P$.

Take four $P$-inputs with $a$ at the moving point, two top states at $0,1$ and a dual state of weight $u$ at infinity. Choose both pairings nonzero, so the vacuum channel as the moving point goes to infinity is nonzero. There are two channels by \cref{lem:pairchannels}. At zero and one the intermediate weights through $V,P$ are at least $u-h$ and strictly greater than $u+K_P-h$, respectively. At infinity their sum is at least $h$. Thus \eqref{eq:NStotal} gives
\[
                         4u+2K_P-3h<4u+4h+1 ,
\]
a contradiction. For any $\lambda$ the translated span contains $TP_{u-1}$ by induction, since translating a product amounts to translating its two inputs and adding. Modulo this subspace the span is unchanged.

For \textup{(2)}, \eqref{eq:traceprobe} gives $l_0+l_P\le4d+1-2h$, hence the first bound. We may also detect the first output through $P$ using outside weights summing to at most $l_P+K_P$. Indeed transpose \eqref{eq:leadingtranslate} by \cite[(7.13)]{HL2}. The change $e^{L(1)}e^{\pi iL(0)}$ on the outside input preserves each weight truncation, and the other exponential gives translation by $-1/2$ in \textup{(1)}. Now \eqref{eq:outsideprobe} gives $l_0-l_P\le2d+2K_P+1-2h$. Add the two inequalities.
\end{proof}

\subsection{An effective bound for two simple modules}\label{sec:ranktwo}

\begin{theorem}\label{thm:ranktwo}
Let $V$ be strongly rational with exactly two inequivalent simple modules. Then $\tilde c=c_{\rm eff}(V)\le c+24/5$. Put
\[
     b=\min\{\tilde c+1/5,\,3\tilde c/4+21/10\},\qquad
     B=\max\{2,\min\{(7\tilde c-23/5)/3,\,23\tilde c/12+13/10\}\}.
\]
Then
\begin{equation}\label{eq:tworanktop}
        (R_V/([\omega]))_n=0\quad(n>b),\qquad
                   (R_V)_n=0\quad(n>B).
\end{equation}
If the other module has negative lowest weight we may take $b=(\tilde c-2/5)/4$ and $B=b+2$. In all cases $V$ is strongly generated through weight $\max(2,b)$ and an upper bound on $c$ suffices for effective classification.
\end{theorem}

For $L(-22/5,0)$ we have $\tilde c=2/5$. The conformal vector survives in $R_V$ since $V_1=0$, so the cutoff two is attained.

We first give an order estimate at the horizontal half-period. It will let us bound a weight in $R_V$ directly. We pair a string under $L(2)$ with its image under the transpose of multiplication in $R_V$ to make a primary in the tensor square.
We recall the two identities that relate the quotient and the traces. First, identify $(R_V)^*$ degree by degree with $C_2(V)^\perp$ by the invariant form. By \compref{lem:ann}{51}{Lemma~II.2.3} this space is killed by $L(1)$ and all $L(m)$ with $m\ge3$, and $L(2)$ on it is dual to multiplication by $[\omega]$. Second, for a simple module $M$, $y=e^{2\pi iz}$ and $|q|<|y|<1$, use the two-point trace
\[
 \tr_M Y_M(w,1)Y_M(y^{L(0)}v,y)q^{L(0)-c/24}.
\]
In the block going from weight $t$ to $s$ and back, the power after removal of $q^{-c/24}$ is $q^t y^{s-t}$. At the vertical half-period $z=\tau/2$ it becomes $q^{(s+t)/2}$. At the horizontal half-period $z=1/2$ use analytic continuation as in \compref{lem:twopoint}{49}{Lemma~II.2.2}. Thus it is the sum of the two weights that matters for the vertical estimate.

\begin{lemma}\label[lemma]{lem:horizontalgap}
Let $V$ be strongly rational, $W^i$ any simple module and $0\ne x\in C_2(V)^\perp$ homogeneous. Let $d_i(x)$ be the least $s+t$ with $\proj_sY_i(x,1)W^i_t\ne0$. No condition on the fusion product $ii^\vee$ is needed. For $z\in V_P$, $u\in W^i$ and $v\in(W^i)'$ homogeneous,
\begin{equation}\label{eq:hgap}
  \big(v,Y_i(z,1)Y_i(x,y)u\big)=0\qquad
            (\wt u+\wt v<d_i(x)-P).
\end{equation}
The same holds in the reversed order. Hence every nonzero coefficient $z_m x$ in $C_2(V)^\perp$ has $d_i(z_m x)\ge d_i(x)-P$. In a horizontal two-point trace with ordinary first insertion $x$ and second insertion of weight $P$, the order with $c/24$ added back is at least $(d_i(x)-P)/2$.
\end{lemma}

\begin{proof}
Set $n=\wt x$ and $s=\wt u$, $t=\wt v$. At zero and infinity the intermediate weights are at least $d_i(x)-s$ and $d_i(x)-t$, respectively. At one the bound is $n-P$ by \compref{eq:triangular}{51}{(II.2.11)} and skew symmetry. The matrix coefficient is rational in $y$ with possible poles only at $0,1,\infty$. If nonzero, the sum of its orders at those three points is nonpositive. Thus
\[
                2d_i(x)-s-t+n-P\le n+P+s+t .
\]
This proves \eqref{eq:hgap}. The argument uses only rationality of matrix coefficients of two module actions, so works also for modules before any cofiniteness assertion. Exchange and expansion at one give the other matrix statements. For the trace take $s=t$. Ordinary components of the second insertion of lower weight satisfy the same bound.
\end{proof}

\begin{proof}[Proof of \cref{thm:ranktwo}]
Let $M$ be the nonvacuum simple module, $h=h_M$ and $\theta=e^{2\pi i h}$. We use the two fusion rules and the restriction on $\theta$ in \compref{eq:ranktwist}{112}{(II.7.4)}, with $d_M=S_{M0}/S_{00}$. Explicitly, $M^2=V+lM$ with $l=0,1$, $-\theta^2=1+ld_M\theta$ and $\theta$ of order four or five respectively.

For $0\ne x\in\ker L(1)$ homogeneous in $V$, write the minimum in \cref{cor:firsttrace} on $M$ as $d(x)=2h+j(x)$, with $j(x)\in\Z_{\ge0}$. That corollary supplies an ordinary second insertion of weight at most
\begin{equation}\label{eq:twolimit}
        P_j=
        \begin{cases}
            2j+4h & (M^2=V),\\
            \min\{4j+1+5h,\,3j+\lfloor(15h+3)/2\rfloor\} & (M^2=V+M),
        \end{cases}
                 \qquad j=j(x).
\end{equation}
These bounds use \cref{lem:fibspans}\textup{(2)} in the second case. Taking $x=\vac$ gives $P_0\ge0$. Thus $h\ge1/4$ in the first case. In the second, either $h=-1/5$ or $h\ge2/5$, since for $h>0$ we have $d_M>0$ by \compref{lem:positive}{13}{Lemma~I.2.4} and $d_M=-2\cos(2\pi h)$.

For $h=-1/5$ use \cref{thm:yanglee}\textup{(1)} below, whose proof is independent of the weight bounds here. It gives $V=L(-22/5,0)\otimes H$, with $H$ strongly rational holomorphic by the rank. The charge of $H$ is $\tilde c-2/5$. The weight-four vacuum relation in the first factor gives $[\omega_1]^2=0$ there \cite[Proposition 4.3.2]{GKvac}. By the tensor product identity in \compref{lem:tensorCtwo}{53}{Lemma~II.2.5} and \compref{prop:U}{51}{Proposition~II.2.4} the top weight of $R_V$ is at most $2+c(H)/4$. Modulo $[\omega]$ one can substitute $-[\omega_H]$ for $[\omega_1]$, leaving a quotient of $R_H$. This proves both stronger estimates and implies the displayed uniform bounds since $c(H)$ is a nonnegative multiple of eight.

Assume henceforth $h>0$.

\emph{Step 1. An order estimate.}
Use the two-point traces on $V,M$, or on their pairwise tensor products with the trace vector symmetric in the two labels. Write $\sh,\tht$ for the standard inversion and translation matrices and $|_k$ for the weight-$k$ slash action. For total bracket weight $k$ let $f$ be the vector at $1/2$ and $g$ the vector at $\tau/2$. We allow scalar coefficients modular on $\Gamma_0(2)$ holomorphic at both cusps, included in the weight and transformed by inversion in $g$. For $r=1,2$, respectively, we have
\[
         f|_k\sh=S^{\otimes r}g,\qquad
         f|_k\tht=T_V^{\otimes r} f
\]
by the proof of \compref{lem:twopoint}{49}{Lemma~II.2.2} with \compref{eq:hseries}{50}{(II.2.7)} and \compref{eq:ope}{50}{(II.2.8)}, taking products for the tensor square. Here $T_V$ denotes the translation matrix. The span of the entries of $f$ is stable under $\Gamma_0(2)$ in weight $k$. We call an order shifted if $rc/24$ has been added back.

Suppose the vector is nonzero. The vertical component on $V^{\otimes r}$ is nonzero. Indeed the corresponding row of $(S^{-1})^{\otimes r}$ has no zero entries in symmetric coordinates, and translation separates the horizontal entries by the distinct values $1,\theta$ and, for $r=2$, $\theta^2$. For $r=1$ the same argument gives nonvanishing of both vertical components. Their shifted exponents lie in $\tfrac12\Z$ and $h+\tfrac12\Z$, respectively, so $2h\notin\Z$ gives independence. The horizontal shifted orders are at least $0,h$. Thus, if the vertical shifted orders are at least $D/2,d/2$, \compref{eq:cusporders}{17}{(I.3.10)} for $\Gamma_0(2)$ gives
\begin{equation}\label{eq:onegaptwo}
                     D+d+h\le(k+1)/2+c/4.
\end{equation}
Indeed each vertical bound counts twice, at $\tau/2$ and $(\tau+1)/2$. With $k=0$ and both insertions the vacuum we obtain
\[
                  E=c/4+1/2-3h\ge0 .
\]
This is an integer since $\det S=-1$ and $\det(T_V)^3=-1$ by the modular relations.

\emph{Step 2. The first visible term.}
Take a nonzero vector in $C_2(V)^\perp$ of weight $n$. Let $s$ be the largest number of times we can apply $L(2)$ to it with nonzero result and denote the original vector by $x_s$. Set $x_a=L(2)^{s-a}x_s$, of weight $P+2a$, so $x_0$ is primary of weight $P=n-2s$.

There is an index $0\le\beta\le s$ with
\begin{equation}\label{eq:twolow}
                        2(s-\beta)+j(x_\beta)\le E .
\end{equation}
For clarity we spell out the indexing in \compref{eq:modify}{52}{(II.2.13)}. Write $E_2,E_4$ for the normalized Eisenstein series and use
\[
 A_2=2E_2(2\tau)-E_2(\tau),\qquad B_4=-(4A_2^2+E_4)/48.
\]
Take as first insertion
\[
 X(\tau)=\sum_{a=0}^s
 \frac{A_2^a(B_4-A_2/12)^{s-a}}{(s-a)!}\,x_a
\]
and as second insertion a state of bracket weight $P$ whose highest ordinary component pairs nontrivially with $x_0$. The total weight is $2n$ by the bracket expansion of $X$ in the proof of \compref{prop:U}{51}{Proposition~II.2.4}. Horizontally only the $x_0$ term contributes to the vacuum coefficient by \compref{eq:horiz}{49}{(II.2.6)}, and its scalar coefficient has constant $(-3/16)^s/s!$. Vertically, transform $A_2,B_4$ separately. As $B_4|_4\sh-(A_2|_2\sh)/12=O(q)$, the coefficient of $x_a$ has order at least $2(s-a)$ in $q^{1/2}$. Thus in \eqref{eq:onegaptwo} we may take $D=n$ and $d=\min_a(2(s-a)+d(x_a))$. This proves \eqref{eq:twolow}.

When $s=0$ this says $j=j(x_0)\le E$. Take the second insertion of \eqref{eq:twolimit}. Its coefficient \eqref{eq:firsttrace} makes the vertical trace nonzero. Some bracket component still gives a nonzero trace, with weight at most $P_j$. This time \eqref{eq:onegaptwo} gives
\begin{equation}\label{eq:twoquotient}
           n\le P_j+2(E-j)\le P_E.
\end{equation}
This bounds the support of $R_V/([\omega])$, whose dual is the kernel of $L(2)$ on $C_2(V)^\perp$ by \compref{lem:ann}{51}{Lemma~II.2.3}.

\emph{Step 3. A primary in the tensor square.}
To cancel $L(2)$ we need a second string starting at the vacuum. Choose $z\in V_P$ with $(z,x_0)=1$ and put $u_a=(z_{-1})^*x_a$ for the adjoint under the invariant form. Thus $u_0=\vac$. On $C_2(V)^\perp$ this is the transpose of multiplication by $[z]$ in $R_V$. It commutes with $L(2)$ there, since the latter is the transpose of multiplication by $[\omega]$. Hence $L(2)u_a=u_{a-1}$ for $a>0$, so every $u_a$ is nonzero. The adjoint formula and \compref{eq:ann}{51}{(II.2.10)} give
\[
          u_a=(-1)^P z_{2P-1}x_a,\qquad d(u_a)\ge d(x_a)-P
\]
by \cref{lem:horizontalgap}.

Take the least $\beta$ satisfying \eqref{eq:twolow}. Put $j=j(x_\beta)$, $d=2h+j$, $N=P+2\beta$ and
\[
               y=\sum_{a=0}^\beta(-1)^a u_a\otimes x_{\beta-a}.
\]
This is a primary of weight $N$ in $C_2(V^{\otimes2})^\perp$ by \compref{lem:ann}{51}{Lemma~II.2.3} and the tensor product identity in \compref{lem:tensorCtwo}{53}{Lemma~II.2.5}, since the terms under $L(2)$ cancel consecutively. On $V\otimes M$ and $M\otimes V$ the $a$-term requires sums of weights at least
\[
           2a+d(x_{\beta-a}),\qquad d(u_a)+P+2(\beta-a)
                                   \ge d(x_a)+2(\beta-a),
\]
respectively. Both bounds are at least $d$, strictly except at $a=0$ and $a=\beta$ respectively by the choice of $\beta$. Indeed, for $i<\beta$ we have $2(s-i)+j(x_i)>E\ge 2(s-\beta)+j(x_\beta)$, so $2(\beta-i)+d(x_i)>d$.

\emph{Step 4. A nonzero symmetric trace.}
Add each trace to the trace with the two module labels exchanged, keeping the insertions. We claim that with first insertion $y$ we can make the symmetric vertical trace on $V\otimes M$ nonzero using a second insertion of bracket weight
\begin{equation}\label{eq:twoprobe}
                   u\le Q_j=\max(P_j,2j+2).
\end{equation}
First work with ordinary inputs. At sum $d$ use $\vac\otimes w$ with $w$ supplied by \eqref{eq:twolimit} for $x_\beta$. The $V\otimes M$ contribution is nonzero, since only $\vac\otimes x_\beta$ contributes and both weights on $V$ are zero.

Suppose the other contribution cancels this one. It must come from $(-1)^{\beta}u_\beta\otimes x_0$ on $M\otimes V$, at weight sums $D=d-P$ and $P$ in the two factors. Since the second insertion in the first factor is the vacuum, the trace of $o(u_\beta)$ on $M_{D/2}$ is nonzero. In particular $j\ge P$.

Replace the second insertion by $\omega\otimes w'$. This kills the $V\otimes M$ contribution since $L(0)$ kills $V_0$. On $M$ at sum $D$ only the diagonal block of $Y_M(\omega,1)$ contributes. To check this, take two different weights with sum $D$, write $t$ for the smaller and $m>0$ for their difference. By cyclicity we may start the trace at $t$. Commute $L(m)$ or $L(-m)$ past $Y_M(u_\beta,1)$. The reversed product passes through weight $t-m$ and vanishes since $d(u_\beta)\ge D$. The commutator on the diagonal at $t$ uses only $Y_M(u_\beta,1)$, its derivative and, for $m\ge2$, $Y_M(L(2)u_\beta,1)$, by \compref{lem:ann}{51}{Lemma~II.2.3}. The first two give zero since $2t=D-m<D$. For the last, $L(2)u_0=0$ and, if $\beta>0$, minimality of $\beta$ gives
\[
           d(L(2)u_\beta)=d(u_{\beta-1})\ge d(x_{\beta-1})-P>D-2\ge2t
           \qquad(m\ge2).
\]
Thus the trace at sum $D$ is multiplied by $D/2\ne0$, since $D/2$ is a weight of $M$ and $h>0$.

Choose $w'$ to give a nonzero sum on $V$ with $x_0$ at weight sum $P$. This is possible with weight at most $2P$ by \cref{cor:firsttrace} on $V$, since $d_0(x_0)=P$ by \compref{eq:triangular}{51}{(II.2.11)} and creation. The replacement has total weight at most $2+2P\le2+2j$, giving \eqref{eq:twoprobe} also in the cancellation case. Taking a bracket component preserves nonvanishing for some $u$ as in \eqref{eq:twoprobe}.

\emph{Step 5. The two orders.}
The vertical shifted orders in the symmetric vector are at least
\[
                      N/2,\qquad d/2,\qquad 2h .
\]
The first two entries are nonzero and independent since $2h\notin\Z$. The last is nonzero by the same row argument as for the first. The horizontal entry on $V^{\otimes2}$ has shifted order at least $(N-u)/2$ by \cref{lem:horizontalgap}. If the entries span a three-dimensional space, the other horizontal orders are at least $h,2h$, giving
\[
 N+d+7h+(N-u)/2\le 3(N+u+2)/4+3c/4,
 \qquad 3N\le5u+12E-4j .
\]
If the span has dimension two, the three nonzero vertical entries cannot have disjoint exponent classes modulo $\tfrac12\Z$. Since $2h\notin\Z$, this forces $4h\in\Z$ and the fusion rule $M^2=V$. The horizontal entry on $V^{\otimes2}$ is nonzero. Otherwise the first row of $S^{\otimes2}$ would annihilate the vertical vector, impossible since the mixed entry has a different residue in $q^{1/2}$ from the other two. The other independent horizontal entry has shifted order at least $h$. Thus
\[
 N+d+h+(N-u)/2\le (N+u+1)/2+c/2,
 \qquad 2N\le 2u+4E-1+6h-2j .
\]
Since $n-N\le E-j$ by \eqref{eq:twolow}, we obtain respectively
\begin{equation}\label{eq:twopower}
        3n\le5Q_j+15E-7j,\qquad
        2n\le2Q_j+6E-1+6h-4j .
\end{equation}

\emph{Step 6. Evaluate the bounds.}
The primary bound $P_E$ in \eqref{eq:twoquotient} is $c/2+1-2h$ for $M^2=V$. For $M^2=V+M$ write $J_h=\lfloor(15h+3)/2\rfloor$. Then
\[
           P_E=\min\{c+3-7h,\,3E+J_h\}\le b .
\]
Indeed $J_h=4$ for $h=2/5$, and otherwise $h\ge3/5$. This proves the assertion modulo $[\omega]$ and gives strong generation by \cite[Theorem 4.11]{LiFil}.

For $M^2=V+M$ only the first inequality in \eqref{eq:twopower} occurs. We have $Q_j=P_j$ and the right side is increasing in $j$, so
\[
 \begin{aligned}
      3n&\le\min\{28E+5+25h,\,23E+5J_h\}\\
          &\le\min\{7c-23/5,\,23c/4+39/10\}.
 \end{aligned}
\]
For the second entry use $J_h=4$ at $h=2/5$, and $J_h\le(15h+3)/2$ for $h\ge3/5$.

In the pointed case write $q_0=\max(2,4h)$. The two bounds are $3n\le18E+5q_0$ and $2n\le6E+2q_0-1+6h$. With $c=4E-2+12h$ and $h\ge1/4$ they give both estimates on $3n$ above unless $E=0$, $h=1/4$. Here $j=0$ and $P\le1$. For $P=0$ we have $n$ even and $n\le2$. For $P=1$ cancellation was impossible since $j<P$, so $u\le P_0=1$, giving $n\le1$.

Finally $\tilde c\le c+24/5$, so \compref{eq:thermal}{13}{(I.2.7)} bounds the dimension of $R_V$ effectively. Apply \cref{thm:arithmetic} and select the strongly rational entries with the required rank and central charge bound.
\end{proof}

\subsection{Recognizing subalgebras from a fusion rule}\label{sec:yanglee}

We now consider a simple object whose square consists of the vacuum and one more simple object. The two exponents at each puncture sharpen the order bound of \compref{lem:wr4}{19}{Lemma~I.3.3}. At the largest possible value of the resulting integer we identify a Virasoro minimal model.

\begin{lemma}\label[lemma]{lem:squarebound}
Let $V$ be strongly rational and let $M,X$ be simple modules with
\[
            M\boxtimes M\simeq V\oplus X,\qquad X\not\simeq V .
\]
If $h_M\le0$ then $h_X\notin\Z$. Whenever $h_X\notin\Z$ the four-point monodromy with all four labels $M$ is irreducible and
\[
                       3h_X-8h_M\in\Z_{\le1}.
\]
\end{lemma}

\begin{proof}
Put $h=h_M$, $k=h_X$ and $d=S_{0M}/S_{00}$. If $k\in\Z$, the double braiding of $M$ with itself is scalar, by balancing. The same holds between any two tensor powers of $M$ by the hexagons, and hence between any two simple objects generated by $M$. The scalars are roots of unity. All the four-point monodromies for this subcategory are then unitary in any Hermitian metric, so $h>0$ by \compref{thm:unitary}{129}{Theorem~II.5.8}.

Suppose $k\notin\Z$. Consider the channels in \compref{eq:modulefour}{16}{(I.3.8)} through $V,X$ in that order. With four inputs of weight $h$ the lower bounds on the orders at $0,1,\infty$ are
\begin{equation}\label{eq:negorders}
              (-2h,k-2h),\qquad(-2h,k-2h),\qquad(0,k).
\end{equation}
Irreducibility follows from \cref{lem:pairchannels}. The claimed integer bound is $\delta_M=1+8h-3k\ge0$ in \cref{cor:vacuumcutoff}.

For use in the equality case we record the balancing identity
\begin{equation}\label{eq:negbalance}
           e^{-4\pi i h}+(d^2-1)e^{2\pi i(k-2h)}\in\mathbb R .
\end{equation}
Indeed the sum is $dS_{MM}/S_{0M}$ or its conjugate, and $S_{MM}/S_{0M}$ is an eigenvalue of the symmetric fusion matrix of the self-dual $M$. The categorical dimensions are real and nonzero, in particular $d^2-1=S_{0X}/S_{00}\ne0$.
\end{proof}

\emph{Testing for translates with three identical inputs.}
To recognize the Virasoro vectors, take a self-dual simple module $W=W^i$ as in \cref{cor:vacuumcutoff}, with $m$ summands in its square and a lowest line $W_h=\C x$. Normalize its vacuum product by
\begin{equation}\label{eq:ylb}
       b(z)=\mathcal B(x,z)x=z^{-2h}\sum_{j\ge0} b_j z^j,\qquad
       b_0=\vac,\qquad B=b_2 .
\end{equation}
The nondegenerate pairing on the line allows this normalization. Write $T=L(-1)$. Skew symmetry gives $b_1=0$ and $2b_3=TB$ by comparing the series after removal of $z^{-2h}$ with its value at $-z$ multiplied by $e^{zT}$. The Virasoro commutator gives $L(1)B=0$ and $L(2)B=h\vac$.

Put $x$ at $1,z,0$ and test against $u\in W'_{h+r}\cap\ker L(1)$ at infinity, for a positive integer $r$. For a nonzero column the sum of the increases over the lowest intermediate weights in all three expansions is at most $\delta_i+mr$, by \eqref{eq:NStotal}. In each expansion two copies of $x$ fuse. At infinity use the reversed product, in which the insertions at $1$ and $0$ fuse first. The vacuum channel gains at least two since $b_0$ gives only translates of $x$ and $b_1=0$. Thus, if the other channels together gain at least $a$ across the three expansions,
\begin{equation}\label{eq:translatetest}
     \delta_i+mr<6+a
      \quad\Longrightarrow\quad
        \text{the entire column vanishes for every such }u .
\end{equation}
Here the gain $a$ must hold for all these $u$. In this case every coefficient of weight $h+r$ of the threefold product in any channel lies in $T W_{h+r-1}$, the annihilator of the test space. In particular
\[
                    B_{1-r}x\in T W_{h+r-1}.
\]
Indeed the outer operator on the coefficient $B$ gives $e^T Y_W(B,-1)x$ up to a nonzero factor. Pairing against $u$ removes the exponential.

\subsubsection{A Virasoro minimal model in the equality case}

Write $L(c,b)$ for the simple Virasoro highest weight module. For relatively prime integers $p,q\ge2$ put
\[
 c_{p,q}=1-\frac{6(p-q)^2}{pq},\qquad
 b_{i,s}=\frac{(ip-sq)^2-(p-q)^2}{4pq},\qquad
 U_{i,s}=L(c_{p,q},b_{i,s}).
\]
We use the indexing $1\le i<q$, $1\le s<p$ with $(i,s)\sim(q-i,p-s)$.

\begin{theorem}\label{thm:virnegative}
Let $V$ be strongly rational. Suppose that $M,X$ are simple $V$-modules with
\[
    M\boxtimes M\simeq V\oplus X,\qquad X\not\simeq V,\qquad
              h_X\notin\Z,\qquad 3h_X>8h_M .
\]
Then $3h_X-8h_M=1$ and $\dim M_{h_M}=1$. In lowest terms
\begin{equation}\label{eq:negparams}
    \frac{4h_M+2}{3}=\frac pq,\qquad p\ge2,\quad q\ge4,\qquad
          h_M=b_{2,1},\qquad h_X=b_{3,1}.
\end{equation}
The module $M$ determines a graded vertex subalgebra $U\simeq U_{1,1}$ of $V$. The lowest line of $M$ generates a copy of $U_{2,1}$ under $U$, and every simple $U$-summand of $V$ is of the form $U_{1,s}$ with $s$ odd. Moreover
\[
                       \operatorname{FPdim}M=2\cos(\pi/q).
\]
The component of a lift of the unit in the bipartite double cover of the fusion graph of $M$ is a path on $q-1$ vertices.
For $p=2,3$, the commutant $A=\operatorname{Com}_V(U)=\{v\in V\mid u_jv=0\text{ for }u\in U,\ j\ge0\}$ is strongly rational and
\[
                  V\simeq U\otimes A,\qquad M\simeq U_{2,1}\otimes A .
\]
\end{theorem}

The proof has three parts. Equality in the four-point estimate determines a vector of weight two and a relation of degree two on $M$. This relation controls fusion with $M$. Finally we use the last vertex of a path in the fusion graph to prove that the Virasoro subalgebra is simple. The last step matters because the central charge alone does not identify the quotient of the universal vacuum module.

\begin{proof}
Put $h=h_M$, $k=h_X$ and $P=M_h$. Write $d_N=S_{0N}/S_{00}$ for the categorical dimensions, which are real and nonzero, and $d=d_M$. The module $M$ is self-dual, so $S_{MN}/S_{0N}$ is real for each simple $N$, being an eigenvalue of the symmetric fusion matrix of $M$.

\emph{Step 1. The four-point estimate is an equality.}
By \cref{lem:squarebound} we have $3k-8h=1$. Put
\begin{equation}\label{eq:yltable}
 t=\frac{4h+2}3,\quad h=\frac{3t-2}4,\quad k=2t-1,\quad
              \lambda=-2h=1-\tfrac32t .
\end{equation}
The imaginary part in \eqref{eq:negbalance} gives
\[
              d^2=1+\frac{\sin(3\pi t)}{\sin(\pi t)}
                  =4\cos^2(\pi t).
\]
Write $t=p/q$ in lowest terms with $q>0$. Since $k\notin\Z$ and $d^2\ne1$, we have $q\ge4$ and $2h\notin\Z$. We shall prove $p\ge2$ in Step~5.

Here $\delta_M=0$, so $\dim P=1$ by \cref{cor:vacuumcutoff}. Choose $0\ne x\in P$ and use the normalization of \eqref{eq:ylb}.

\emph{Step 2. Recover the action on the lowest line.}
For $r=1,2$ the allowance in \eqref{eq:translatetest} is $2r<6$. Hence
\[
                  B_0x\in T M_h,\qquad B_{-1}x\in T M_{h+1}.
\]
Write $B_1x=\alpha x$. Here $L(1)$ is injective on translates by \compref{eq:lastlowering}{52}{(II.2.14)}. Indeed $2(h+n)-j$ is nonzero for all integers $n,j$ since $2h\notin\Z$. Thus $[L(1),B_{1-r}]=(r+1)B_{2-r}$ gives
\[
     B_0x=(\alpha/h)Tx,\qquad
     B_{-1}x=\frac{3\alpha}{2h(2h+1)}T^2x .
\]
Applying $L(2)$ to the second identity gives the first equality below. Since $h(2h+1)\ne0$, this also shows that $5-8h\ne0$, and we can solve for $\alpha$.
\[
        4\alpha+h=\frac{9\alpha}{2h+1},\qquad
        \alpha=\frac{h(2h+1)}{5-8h}=\frac{th}{2(3-2t)} .
\]
Hence $e=(h/\alpha)B$ satisfies $e_1x=h x$ and
\begin{equation}\label{eq:ylthree}
                    e_0x=Tx,\qquad e_{-1}x=t^{-1}T^2x .
\end{equation}

Write $E(n)=e_{n+1}$. The commutator with $\mathcal B$ uses only $e_jx$ for $j\ge0$. The terms $j\ge2$ vanish by weight, so for every integer $n$,
\begin{equation}\label{eq:ylward}
 E(n)b(z)=\mathcal B(x,z)E(n)x+
                  \big(z^{n+1}\partial_z+(n+1)hz^n\big)b(z).
\end{equation}
For $n=-1$ the right-hand side is $Tb(z)$ by translation. Taking the coefficient of $z^{\lambda+2}$ for $n=-1,0,1,2$ gives respectively
\[
     e_0e=Te,\quad e_1e=2e,\quad e_2e=0,\quad e_3e=(h^2/\alpha)\vac .
\]
Thus the $E(n)$ satisfy the Virasoro relations of central charge $2h^2/\alpha=13-6t-6/t$. They commute with $L(m)-E(m)$ for all $m$, by the same identities for $L(m)e$ with $m\ge-1$. Let $U$ be the graded subalgebra generated by $e$. The normalization in \eqref{eq:ylb} makes $e$ independent of our choices.

\emph{Step 3. Bound the eigenvalues of fusion with $M$.}
Call a vector $E$-primary of weight $b$ if $E(0)y=by$ and $E(n)y=0$ for $n>0$. In a simple module $N$, take a nonzero such vector $y$ homogeneous for $L(0)$. For example take an $E(0)$-eigenvector of lowest ordinary weight. Let $\mathcal Y$ be a nonzero intertwining operator with input labels $M,N$ and simple output $N'$. Then
\[
                        g(z)=\mathcal Y(x,z)y\ne0 .
\]
Indeed if it vanished then locality with each field of $V$ would give the same vanishing on every mode applied to $y$, by cancelling the locality factor in the iterated Laurent series. Simplicity would give $\mathcal Y(x,z)=0$, and the Jacobi identity would then give vanishing on the submodule generated by $x$.

The iterate formula for $\mathcal Y(E(-2)x,z)$ and \eqref{eq:ylthree} give
\begin{equation}\label{eq:degiterate}
  t^{-1}\partial_z^2g
    =\sum_{i\ge0}z^i E(-2-i)g
       +z^{-1}\big(E(-1)-\partial_z\big)g+z^{-2}bg .
\end{equation}
In the second part of the iterate only $z^{-i-1}\mathcal Y(x,z)E(i-1)y$ for $i=0,1$ can contribute. We used $[E(-1),\mathcal Y(x,z)]=\partial_z\mathcal Y(x,z)$ for $i=0$. Thus the first exponent $a$ must satisfy
\begin{equation}\label{eq:indicial}
                    a(a-1)+t a-t b=0 .
\end{equation}
The leading coefficient is $E$-primary of weight $h+b+a$ by the commutators as in \eqref{eq:ylward}. All coefficients are killed by $T'=T-E(-1)$ if $T'y=0$.

Fix $y$ and let $N'$ vary. The two roots $a_\pm$ are rational since one occurs and their sum is $1-t$. Each directed edge $N\to N'$ of the fusion graph has phase
\[
          \zeta_{NN'}=e^{2\pi i(h_{N'}-h_N-h)}
                       \in\{e^{2\pi i a_+},e^{2\pi i a_-}\}.
\]
Indeed the leading exponent has this residue for every choice of $y$. Summing over the outgoing edges with multiplicities, balancing and multiplicativity give
\[
    R=\frac{S_{MN}}{S_{0N}}=\sum_{N\to N'}\frac{d_{N'}}{d_N}\zeta_{NN'},
                  \qquad d=\sum_{N\to N'}\frac{d_{N'}}{d_N}.
\]
Conjugating the first sum makes no difference since $R$ is real. The two root phases are distinct. Otherwise $R$ would be $d$ times their common value. That value would be real since $d\ne0$, forcing $1-t\in\Z$ by taking their product.

After multiplication by $e^{-\pi i(1-t)}$ both phases have the same real part, since $a_++a_-=1-t$. Taking real parts term by term and using $d^2=4\cos^2(\pi t)$ gives
\[
 R\cos\big(\pi(1-t)\big)=d\cos\big(\pi(a_+-a_-)\big),
 \qquad |R|=2|\cos\big(\pi(a_+-a_-)\big)|<2 .
\]

These $R$ are all the eigenvalues, so $\operatorname{FPdim}M<2$.

It remains to control the denominator of $a_+-a_-$. In each component choose $N$ of least Frobenius--Perron dimension. Then $M\boxtimes N$ is simple, since two summands would have total dimension at least $2\operatorname{FPdim}N$. Its single outgoing phase is real by $R=d\zeta_{NN'}$, so it is a $2q$th root of unity.

This property passes along every edge. Indeed
\[
   \zeta_{NN'}\zeta_{N'N}=e^{-4\pi i h},\qquad
          e^{2\pi i a_+}e^{2\pi i a_-}=e^{2\pi i(1-t)} .
\]
Both right sides are $2q$th roots of unity by \eqref{eq:yltable}. The first identity gives the phase on the reverse edge $N'\to N$, which is present by self-duality. The second gives the other root phase at $N'$, even if only one of the roots occurs there. Thus $q(a_+-a_-)=2qa_+-q(1-t)$ is integral at every vertex, while $a_+-a_-\notin\Z$. We conclude that
\[
                   \operatorname{FPdim}M\le2\cos(\pi/q).
\]

\emph{Step 4. Follow a path of primary vectors.}
Consider the component of the unit in the fusion graph of $M$. Its adjacency matrix is symmetric, with spectral radius $\operatorname{FPdim}M<2$, by the positive dimension vector. Thus there are no multiple edges. We count a loop as one diagonal entry. In Steps 4--6 we use $f_i$ for the weights along this walk. For integers $i$ put
\[
            f_i=\frac{i^2-1}4t-\frac{i-1}2,
           \qquad f_1=0,\quad f_2=h,\quad f_3=k .
\]
At $b=f_i$ the two roots in \eqref{eq:indicial} give
\begin{equation}\label{eq:negsteps}
    a_i^+=\frac{i-1}2t,\qquad a_i^-=1-\frac{i+1}2t,
             \qquad h+f_i+a_i^\pm=f_{i\pm1}.
\end{equation}
For $2\le i\le q-2$ both phases are nonreal. Both roots must occur among the outputs, since $R$ is real and $d\ne0$ in Step~3. Their phases are distinct since $q\nmid i$.

Start at $N_1=V,N_2=M$ with $\vac,x$. Successively take the plus root and the nonzero leading coefficient supplied by Step~3. This constructs a walk
\[
                      N_1,N_2,\ldots,N_{q-1}
\]
with $N_{i+1}\ne N_{i-1}$, since $f_{i+1}$ and $f_{i-1}$ differ modulo $\Z$. At each vertex we obtain a nonzero $E$-primary killed by $T'$, with ordinary and $E(0)$-weights both $f_i$. We need only the occurrence of this weight in $N_i$.

\emph{Step 5. The last vertex is invertible.}
Lift the walk to the bipartite double cover, where an edge joins opposite sheets and a loop lifts to a single edge. The positive dimension vector lifts too. Thus the component of the chosen lift of the unit has spectral radius at most $2\cos(\pi/q)<2$. It has no cycle, since a cycle has spectral radius two. Our walk never retraces an edge immediately, so it is a simple path on $q-1$ vertices.

This path already has spectral radius $2\cos(\pi/q)$, with positive eigenvector
\[
               \frac{\sin(i\pi/q)}{\sin(\pi/q)},\qquad 1\le i\le q-1 .
\]
Strict Perron--Frobenius monotonicity forces equality and makes the path the whole component. Normalization at the unit identifies the displayed vector with the Frobenius--Perron dimensions.

In particular $J=N_{q-1}$ has Frobenius--Perron dimension one, so it is invertible and $M\boxtimes J=N_{q-2}$. Its ordinary weights are nonnegative by \cite[Theorem 3]{DSW}. In particular
\begin{equation}\label{eq:negend}
                s_0=f_{q-1}=\frac{(p-2)(q-2)}4\ge0 .
\end{equation}
This proves $p\ge2$.

\emph{Step 6. Exclude the universal vacuum module.}
If $U$ were the universal vacuum module at $c_{p,q}$ it would have a nonzero singular vector of weight $(p-1)(q-1)$, by \cite[Theorem 4.2.1(iii)]{GKvac}. Starting with this vector, take successive leading coefficients of $\mathcal Y(x,z)$ along the walk. By Step~3 we obtain nonzero $E$-primaries in $N_i$ of ordinary and $E(0)$-weights
\[
                g_i=f_{2q-i}=f_i+(p-1)(q-i).
\]
Indeed $g_1=(p-1)(q-1)$. The two possible new weights at $g_i$ are $f_{2q-i\pm1}$ by \eqref{eq:negsteps}. The label $N_{i+1}$ requires the one congruent to $f_{i+1}$ modulo $\Z$, namely $g_{i+1}$, since $q\nmid i$.

We reach a nonzero $E$-primary $y\in J$ of weight $g_{q-1}=f_{q+1}$. In $\mathcal Y(x,z)y$ the output $N_{q-2}$ now forces the first exponent
\[
                    a_{q+1}^+=p/2 ,
\]
since $f_{q+2}\equiv f_{q-2}\pmod{\Z}$ and the other choice is incongruent. Choose a homogeneous functional $v$ on $J$ with $v(y)\ne0$. Use $x,x,y,v$ in \compref{eq:modulefour}{16}{(I.3.8)}. There is only one channel, since $J$ is invertible, and the vacuum term at $1$ makes it nonzero. At $0$ we first expand $\mathcal Y(x,z)y$. At $\infty$ we use the reversed product and first expand $\mathcal Y(x,1)y$ by weight. Thus both intermediate weights are at least $h+g_{q-1}+p/2$. The scalar estimate in the proof of \compref{lem:wr4}{19}{Lemma~I.3.3} gives
\[
              2(h+g_{q-1}+p/2)\le 2h+2g_{q-1},
\]
a contradiction.
Hence $U$ is a proper quotient of the universal vacuum module. The maximal proper submodule of the universal vacuum module is irreducible by \cite[Theorem 4.2.1(iii)]{GKvac}, so $U=L(c_{p,q},0)$.

\emph{Step 7. Determine the possible summands.}
The algebra $U$ is strongly rational with simple modules $U_{i,s}$ as above \cite[Section 4, example (e)]{DMRank}. In particular $x$ generates $U_{2,1}$ over $U$. For a highest weight vector $y$ of weight $b_{i,s}$ in $V$, homogeneous for $L(0)$, take the opposite action $\mathcal Y(x,z)y=e^{zT}Y_M(y,-z)x$. Its powers are integral. Thus at least one of the roots
\[
                \frac{1-s+(i-1)t}{2},\qquad
                \frac{1+s-(i+1)t}{2}
\]
of \eqref{eq:indicial} is integral. In the first case $i=1$ and $s$ is odd. In the second replace $(i,s)$ by $(q-i,p-s)$ to obtain the same conclusion.

For $p=2,3$ only the vacuum $U$-module occurs in $V$. By \compref{eq:vactrans}{55}{(I.7.1)} its multiplicity space is $\ker E(-1)=A$ via evaluation at the vacuum. Thus
\[
       U\otimes A\longrightarrow V,\qquad u\otimes a\longmapsto u_{-1}a
\]
is a linear isomorphism. It preserves the products since the fields of the two subalgebras commute. The conformal vector on $A$ is $\omega-e$, with modes $L(n)-E(n)$. The second factor is strongly rational by \compref{lem:tensorregular}{251}{Lemma~I.7.1}. As $T'x=0$, the simple multiplicity space in $M=U_{2,1}\otimes M_A$ receives a nonzero map from $A$ by \compref{eq:vactrans}{55}{(I.7.1)}. Thus $M_A\simeq A$.
\end{proof}

\subsubsection{Two splittings with a Fibonacci fusion rule}

Davydov and Booker \cite[Proposition 15, Theorem 16 and Corollary 17]{DB} show that a simple object $X$ with $X\boxtimes X\simeq V\oplus X$ generates a nondegenerate rank-two subcategory and describe the corresponding factors of the module category. In two cases we obtain tensor factors of the VOA itself.

\begin{theorem}\label{thm:yanglee}
Let $V$ be strongly rational and $X$ a simple module satisfying $X\boxtimes X\simeq V\oplus X$.
\begin{enumerate}
\item If $h_X<0$, then $h_X=-1/5$. There is a strongly rational VOA $A$ with
\[
          V\simeq L(-22/5,0)\otimes A,\qquad
          X\simeq L(-22/5,-1/5)\otimes A .
\]
\item Let $J$ be a simple current of order two. If $M=J\boxtimes X$ has $h_M<0$, then
\[
     h_M=-1/20,\qquad h_X=1/5,\qquad h_J=3/4 .
\]
There is a strongly rational VOA $A$ with
\[
       V\simeq L(-3/5,0)\otimes A,\qquad
       N\simeq L(-3/5,h_N)\otimes A\quad(N=M,X,J).
\]
\end{enumerate}
In each case the negative lowest weight space in question is a line. Its simple module determines the Virasoro vector of the displayed factor.
\end{theorem}

\begin{proof}
In \textup{(1)} use \cref{lem:squarebound,thm:virnegative} with $M=X$. Then $-5h_X=1$ and $(p,q)=(2,5)$.

In \textup{(2)}, if $h_X<0$ apply \textup{(1)}. Every simple current of $V$ comes from the second factor. A simple current of order two has positive lowest weight by \cite[Theorem 3]{DSW} and twist of order dividing four, hence lowest weight at least $1/4$. This contradicts $h_M<0$.

Thus $h_X\ge0$. As $h_M<0$, the nonintegrality condition follows from \cref{lem:squarebound}. We have $M\boxtimes M\simeq V\oplus X$ and $\operatorname{FPdim}M=(1+\sqrt5)/2=2\cos(\pi/5)$. By \cref{thm:virnegative} we get $q=5$ and $p=2$ or $3$. The former would give $h_X=-1/5$. Hence $(p,q)=(3,5)$ and we obtain the asserted decompositions for $V,M$. They follow for $X,J$ by decomposing $M\boxtimes M$ and $M\boxtimes X\simeq M\oplus J$ with the fusion rules of the minimal model \cite[Section 5.2]{DB}.
\end{proof}

\begin{corollary}\label[corollary]{cor:yltwo}
Every strongly rational VOA with two simple modules is either positive or a tensor product of the Yang--Lee model with a strongly rational holomorphic VOA. In the latter case its central charge is $8k-22/5$ with $k\in\Z_{\ge0}$, and every such tensor product occurs.
\end{corollary}

\begin{proof}
Use the two fusion rules and twists of \cref{sec:ranktwo}. A nontrivial simple current has positive lowest weight by \cite[Theorem 3]{DSW}. In the other case apply \cref{thm:yanglee}\textup{(1)}. The converse follows from the two simple modules of the Yang--Lee model.
\end{proof}

\subsubsection{The three fusion rules at level five}\label{sec:3fusion}

We will use the next calculation both for a VOA with three simple modules and for one in which the same fusion rules occur among many others. Write $O$ for the module indexed by the column of positive ratios in \compref{lem:minprimary}{22}{Lemma~I.3.6}.

\begin{lemma}\label[lemma]{lem:orderloops}
Let $V$ be strongly rational and let $M,X$ be distinct nonvacuum simple modules satisfying
\begin{equation}\label{eq:seventhfusion}
               M^2=1+X,\qquad MX=M+X,\qquad X^2=1+M+X
\end{equation}
in the fusion ring. For $h=h_M$ and $k=h_X$ one has $2h+k,h-3k\in\Z$, hence $7h\in\Z$ and $k\equiv-2h\bmod\Z$.

For Ising fusion with $M$ the nontrivial invertible label and $X^2=1+M$ one instead has $3h-8k\in\Z$.
\end{lemma}

\begin{proof}
The determinants of the three loops on the channels with labels $M,M,X,X$ and $M,X,X,X$ give respectively
\[
                         2h+k\in\Z,\qquad h-3k\in\Z .
\]
For the first quadruple the sum of all intermediate lowest weights in the three bases is $k+2(h+k)$, and for the second it is $3(h+k)$. Subtract twice the sum of the external weights in each case, as in \eqref{eq:negorders}. This proves the congruences.

For Ising fusion use four copies of $X$. The two intermediate labels in each of the three bases are $1,M$. The same subtraction gives $3h-2(4k)\in\Z$.
\end{proof}

\begin{lemma}\label[lemma]{lem:threeorders}
Let $V$ be strongly rational. Assume the fusion rules \eqref{eq:seventhfusion} of \cref{lem:orderloops}, with $h=h_M$ and $k=h_X$. If $O=JX$ for an invertible $J$ with $J^2=1$, there are just two possibilities, with $r=h_{\min}(V)$.
\begin{enumerate}
\item $(h,k,r)=(-2/7,-3/7,-3/7)$. Then $J=1$ and $V=L(-68/7,0)\otimes A$ for some strongly rational $A$.
\item $(h,k,r)=(2/7,3/7,-1/14)$. Then $J$ centralizes $M,X$, has twist $-1$ and has categorical dimension one.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:orderloops} we have $7h\in\Z$ and $k\equiv-2h\bmod\Z$.

Now suppose $O=JX$. Double braiding with $J$ gives scalars multiplicative on all fusion channels. They are one on $M,X$ by \eqref{eq:seventhfusion}. If $k\in\Z$, the two twists would be trivial, so that the subcategory generated by $M,X,J$ would have scalar double braidings on pairs of simple objects. This contradicts \compref{thm:unitary}{129}{Theorem~II.5.8}, since $h_O\le0$. As $\theta_J^4=1$ we have $r=h_O<0$.

We determine $h$ modulo $\Z$ using balancing. Write $d,e$ for the categorical dimensions of $M,X$. Then
\[
    \operatorname{FPdim} M=\frac{S_{MO}}{S_{0O}}=\frac{S_{MX}}{S_{0X}}
               =(d/e)e^{-2\pi i k}+e^{-2\pi i h}
\]
or its conjugate. The imaginary and real parts, respectively, give
\[
            e/d=u=2\cos(2\pi h),\qquad
            \operatorname{FPdim} M=u-1/u .
\]
The first identity uses only reality of the ratio for the self-dual $M$, the congruences and $k\notin\Z$. For $7h\equiv\pm1\bmod7$ we have $1<u<\sqrt2$, and for $7h\equiv\pm3\bmod7$ we have $u<-1$. Both contradict $\operatorname{FPdim}M>1$. Thus $7h\equiv\pm2\bmod7$.

The four-point functions with four identical external labels $M,X,O$, respectively, give
\begin{equation}\label{eq:threeorders}
                  3k-8h\le1,\qquad h-3k\le1,\qquad h+k-4r\le1 .
\end{equation}
The first is \cref{lem:squarebound}. For $i=X,O$ the square has three summands of distinct twists $1,\theta_M,\theta_X$. Thus $\delta_i\ge0$ in \cref{cor:vacuumcutoff} gives $3(h+k)-12h_i\le3$.

As $h,k\ge r$, we obtain $r\ge-1/2$ and $h,k\le1+3r<1$. For $7h\equiv-2\bmod7$ the choices are $h=-2/7,5/7$ and $k=-3/7,4/7$. The first two inequalities exclude the mixed signs and $h+k<1$ excludes two positive signs. This leaves $h=-2/7$ and $k=-3/7$. Since $-1/2\le r\le k$ and $4(r-k)\in\Z$, we have $r=k$. By \cref{thm:virnegative} we obtain the tensor factor at $(p,q)=(2,7)$, with $M$ and by fusion also $X$ from that factor. Its only invertible simple is the vacuum. Thus $J$ is from $A$, and $h_{JX}=h_X$ forces $J=1$ by \cite[Theorem 3]{DSW}.

For $7h\equiv2\bmod7$ we get $h=2/7$, $k=3/7$. Hence $-1/14\le r<0$ and $4(r-k)\in\Z$, so $r=-1/14$ and $\theta_J=-1$. Finally $S_{JO}/S_{0O}=1$ is the categorical dimension of $J$ times $\theta_J^{-2}$, proving the claim.
\end{proof}

\begin{theorem}\label{thm:threevir}
A strongly rational VOA with exactly three inequivalent simple modules is either positive or of the form
\[
                        L(-68/7,0)\otimes A
\]
with $A$ strongly rational and holomorphic. In the latter case the two nonvacuum lowest weights are $-2/7,-3/7$ and both lowest spaces are lines. Every such tensor product occurs.
\end{theorem}

\begin{proof}
By \compref{prop:weakint}{128}{Proposition~II.5.7} and \cite[Sections 3.1 and 3.4, final proposition]{Ostr3}, only \eqref{eq:seventhfusion} remains, since the other three rings have Frobenius--Perron dimensions $3,4,6$. By \cref{lem:orderloops}, if either nonvacuum twist were trivial then both would be. Balancing would then make every double braiding trivial, contradicting nondegeneracy. If $V$ is not positive, $O$ is therefore $M$ or $X$. In the former case $h<0$ and $k\ge h$, so $3k-8h=1$ by \cref{lem:squarebound}. Thus $h\ge-1/5$, forcing $h=-1/7$ and $k=-1/21$, contrary to $7k\in\Z$. Hence $O=X$. Apply \cref{lem:threeorders} with $J=1$. The minimal model already has three simple modules, with the asserted lowest spaces by \cite[Section 4, example (e)]{DMRank}. This gives holomorphicity of $A$ and the converse.
\end{proof}

\section{Effective bounds for three simple modules}\label{sec:threebounds}

\begin{theorem}\label{thm:rankthree}
Given a rational upper bound $C$ on the central charge, one can compute the list of strongly rational VOAs with at most three inequivalent simple modules, up to isomorphism, with all the data in \cref{thm:arithmetic}. For regular VOAs of CFT type with at most three such modules, one can do the same given a rational upper bound on the effective central charge.
\end{theorem}

We may increase $C$ to be nonnegative. For at most two modules use \cref{thm:arithmetic,thm:ranktwo}. For three modules the pointed and Ising fusion rules give nilpotent categories, so \cref{thm:wgt} applies. The ring of $\operatorname{Rep}(S_3)$ cannot be modular by \cite[Section 4.4]{Ostr3}. In the nonpositive case of \cref{thm:threevir} take tensor products with the holomorphic list up to charge $C+68/7$. Thus by \cite[Sections 3.4 and 4.3]{Ostr3} it remains to consider the following case.

Throughout this section $V$ is positive strongly rational, $c\le C$, and its simple modules $V,M,X$ satisfy \eqref{eq:seventhfusion}. We use the labels $0,M,X$, in that order. All are self-dual. The lowest weights $h=h_M$ and $k=h_X$ satisfy $7h\in\Z$ and $k\equiv-2h\bmod\Z$ by the determinant calculation in \cref{lem:orderloops}. We have $h\notin\Z$, since otherwise the twist would be trivial on the entire category. Write $\bar h,\bar k$ for the fractional parts. Then
\begin{equation}\label{eq:positiveresidues}
                 (\bar h,\bar k)=(1/7,5/7)\quad\text{or}\quad (6/7,2/7).
\end{equation}
Indeed $S_{MX}/S_{0X}$ is real since the fusion matrix of $M$ is symmetric. Taking the imaginary part of the balancing formula as in \cref{lem:threeorders} gives $2\cos(2\pi h)=\dim_{\rm cat}X/\dim_{\rm cat}M>0$ by \compref{lem:positive}{13}{Lemma~I.2.4}.

We bound the two parts of $R_V$ separately. First we show
\begin{equation}\label{eq:threeprimary}
          (R_V/([\omega]))_n=0\qquad(n>(31C-7)/5).
\end{equation}
Here $([\omega])$ denotes the ideal generated by the conformal vector class. We span each weight space of $X$ using an intertwining operator of type $\binom X{M\,M}$, and each weight space of $M$ using one of type $\binom M{X\,X}$. These two choices let us bound the first weights in both nonvacuum channels of a four-point function. A two-point calculation then bounds the primary vectors in $C_2(V)^\perp$.

The remaining problem is to bound the nilpotence index of $[\omega]$. For this we use only one-point functions. Long strings under $L(2)$ give linear conditions on modular forms of increasing weights. In \cref{sec:seventhforms} we reduce these conditions at a prime $p$ and compare two weights differing by $2p$. This gives a cutoff using the first primes in the two classes $2,-2$ modulo seven above a specified threshold (\cref{cor:threecutoff}).

\subsection{Spanning by one prescribed pair of modules}

We give a criterion that works in both directions between $M$ and $X$. We also use it below with four simple modules. In its statement $\{i,j\}$ is an unordered pair, allowing repetition.

\begin{lemma}\label[lemma]{lem:MMspan}
Let $V$ be positive strongly rational with all simple modules self-dual, and let $U$ be a nonunit simple module. Suppose all $N_{ij}^U$ are at most one. Put
\[
  \mathcal P=\{\{i,j\}:N_{ij}^U=1\},\qquad m=|\mathcal P|.
\]
Assume $m\le4$, that some pair has equal entries and that the sums $h_i+h_j$ on $\mathcal P$ are distinct modulo $\Z$. Choose $P=\{a,b\}\in\mathcal P$ other than $\{0,U\}$. Let $H_m$ be the sum of the $m$ smallest distinct numbers in $\bigcup_i(h_i+\Z_{\ge0})$, and put
\begin{equation}\label{eq:assignedpair}
 K_P=\frac{m(m-1)}4+\frac{mc}8-H_m
      -\sum_{\substack{Q=\{i,j\}\in\mathcal P\\Q\ne P,\{0,U\}}}(h_i+h_j)
      -\frac{4-m}2 h_U .
\end{equation}
For any nonzero $\mathcal I\in\mathcal I_{ab}^U$, every weight $u$ and every $\lambda\in\C$, the space $U_u$ is spanned by
\[
               \proj_u e^{\lambda T}\mathcal I(v,1)w,\qquad
                   v\in M^a_s,\quad w\in M^b_t,\quad s+t\le u+K_P .
\]
\end{lemma}

\begin{proof}
First set $\lambda=0$. If the assertion fails, let $u$ be the least weight where it fails. Choose $0\ne x\in U_u$ annihilating the proposed span under the contragredient pairing.

\emph{The two missing ranges of powers.}
The vector $x$ annihilates $z_n U_{u-l+n+1}$ for $z\in V_l$, $n<0$, $l>0$. Indeed express the lower input using the assertion and commute $z_n$ through the product using
\[
 [z_n,\mathcal I(v,1)]=\sum_{j\ge0}\binom nj\mathcal I(z_jv,1).
\]
The two input weights increase in sum by at most $l-n-1$. The same argument for $T$ increases the sum by one. This covers every $L(-i)$ with $i>0$, so $x$ is primary. As in the proof of \compref{prop:modulespan}{26}{Proposition~I.4.3}, transposition and skew symmetry show that fields with input $x$ between $V$ and $U$ vanish in both directions on blocks of weight sum less than $u$. Indeed in testing the pairing with $x$, the other two weights can only decrease. At output weight $u$ one then has a negative mode of a positive-weight state or a translate from lower weight. Likewise for the pair $P$ the blocks vanish through sum $u+K_P$ by the choice of $x$.

\emph{All the symmetric sums are nonzero.}
Choose $y\in U_u$ with $(y,x)_U\ne0$. For the ordered pair $(i,j)$ let $\mathcal Z_{ij}\in\mathcal I_{U i}^j$ be the chosen basis operator. With $w=q^{1/2}$ define
\[
 G_{ij}(x,y)=\tr_{M^i}\!
   \left(\mathcal Z_{ji}(\mathcal U(1)y,1)
         \mathcal Z_{ij}(\mathcal U(w)x,w)\,q^{L(0)-c/24}\right).
\]
As in \compref{eq:torusio}{27}{(I.4.2)}, the change of coordinates is
\[
 \mathcal U(w)=w^{L(0)}(2\pi i)^{L(0)}
                    \exp\left(-\sum_{j\ge1}A_jL(j)\right),
 \qquad
 \exp\left(\sum_{j\ge1}A_j t^{j+1}\partial_t\right)t
                   =\frac{\log(1+2\pi i t)}{2\pi i}.
\]
Use $\log w=\pi i\tau$. Take the same basis operator at each occurrence of any given type. By \compref{eq:qst}{27}{(I.4.3)} and cyclicity, $G_{ij}(x,y)=G_{ji}(y,x)$. Thus $G_{ij}(x,y)+G_{ij}(y,x)$ depends only on the unordered pair.

We claim that in the weight-$2u$ transform of $G_{ij}(x,y)$ under inversion the coefficient of $q^{-c/24}$ is a nonzero constant times $(y,x)_U$. Use \compref{eq:fusetorus}{28}{(I.4.4)} with both input weights $u$. The change of channels is the same in the two orders, so \compref{lem:toruschannels}{27}{Lemma~I.4.4} applies also to the symmetric sums.

Only the unit intermediate label can contribute to the horizontal vacuum term, since $\mathcal I_{k0}^0=0$ for $k\ne0$. Its fusing coefficient is nonzero. Closing the two $U$ legs by coevaluation and taking the trace on $i$ gives the categorical trace of a nonzero multiple of the projection of $U\boxtimes M^i$ onto $M^j$ by the duality triangles and multiplicity one. The trace is nonzero and inversion contributes $S_{i0}\ne0$. Continue from the collision to $-1/2$ along the negative real interval, using continuation of Fourier coefficients as in \compref{prop:modulespan}{26}{Proposition~I.4.3}. The sphere vacuum coefficient there is
\[
        (2\pi i)^{2u}e^{\pi i u} z^u(1-z)^{-2u}(y,x)_U,\qquad z=e^{-\pi i},
\]
with the continued powers. The calculation in that proof works in either order since one input is primary. With the primary on the outside, all lower components on the inside pair to zero by \compref{eq:pairingio}{15}{(I.3.3)}. The equal-entry pair therefore gives $(x,y)_U=(y,x)_U$ by cyclicity. This proves the required nonvanishing.

\emph{The order estimate.}
Apply \compref{lem:toruschannels}{27}{Lemma~I.4.4} to the ordered list with inputs $(x,y)$ plus the ordered list with inputs $(y,x)$. The matrices act on the channel indices independently of the states. Thus they act on the sum by the very same rule. At $\tau/2$ cyclicity identifies the two orders of each pair of labels. After removing the charge shift, their powers of $q^{1/2}$ lie in the distinct classes $h_i+h_j\bmod\Z$. Hence the $m$ nonzero sums form a basis there. Its transforms give bases at the other two half-periods. In particular we can use translation of this basis at $(\tau+1)/2$, which preserves each leading order.

At either vertical half-period the shifted orders in $q$ are at least $u/2$ for $\{0,U\}$, strictly greater than $(u+K_P)/2$ for $P$, and at least $(h_i+h_j)/2$ for each remaining pair. This uses the two vanishings above in either order of the inputs. At the horizontal half-period one can take a basis with distinct leading powers. Their shifted sum is at least $H_m$. Hence the Wronskian calculation of \compref{prop:modulespan}{26}{Proposition~I.4.3} gives
\[
 2u+K_P+\sum_{\substack{Q=\{i,j\}\in\mathcal P\\Q\ne P,\{0,U\}}}(h_i+h_j)
       +H_m <\frac{mu}2+\frac{m(m-1)}4+\frac{mc}8 ,
\]
contrary to \eqref{eq:assignedpair} since $m\le4$ and $u\ge h_U$.

For any $\lambda$ the translated span contains $TU_{u-1}$ by induction on $u$, since $T$ on the product is the sum of translations of the inputs. Modulo this subspace the span is unchanged.
\end{proof}

For \eqref{eq:seventhfusion} use the two rows below. The last column gives convenient upper bounds for $K_P$.
\begin{equation}\label{eq:fourvertical}
\begin{array}{c|c|c|c}
 U & P &\mathcal P\ \text{in pair notation}& \text{bound}\\ \hline
 X & MM &0X,\ MM,\ MX,\ XX & K=C/2+2-2\bar h-4\bar k\\
 M & XX &0M,\ MX,\ XX & K'=3C/8+3/2-5\bar h/2-2\bar k
\end{array}
\end{equation}
Indeed the sums in each row are distinct modulo $\Z$ by \eqref{eq:positiveresidues}. The horizontal bounds are $H_4\ge1+\bar h+\bar k$ and $H_3\ge\bar h+\bar k$.

\subsection{Detecting the two nonvacuum labels}

Set
\[
     A=K+1-2k,\qquad B_*=K+K'/2+2-2(h+k).
\]
\begin{lemma}\label[lemma]{lem:threedetect}
In the notation of \cref{lem:channelprobe}, take $W^0=V,W^M=M,W^X=X$ with \eqref{eq:seventhfusion}. For $i=M,X$ and the tensor there, the first nonzero weight $l_0$ of $\sum\mathcal B_i(b,1)c'$ satisfies
\begin{equation}\label{eq:twoprobes}
                l_0\le
                \begin{cases}
                      3d+A & (i=M),\\
                      7d/2+B_* & (i=X).
                \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The channel hypotheses in \cref{lem:channelprobe} hold for both choices of outside label $j=M,X$ by \eqref{eq:seventhfusion} and \eqref{eq:positiveresidues}. First \eqref{eq:traceprobe} gives
\begin{equation}\label{eq:sameprobe}
         \begin{aligned}
          l_0+l_X &\le4d+1-2k &&(i=M),\\
          l_0+l_M+l_X &\le6d+3-2(h+k) &&(i=X).
         \end{aligned}
\end{equation}

For outside label $M$ we can make \eqref{eq:leadingtranslate} nonzero through $X$ with outside weights summing to at most $l_X+K$. Indeed the contragredient of $\mathcal J^X$ in \cite[(7.13)]{HL2} has type $\mathcal I_{MM}^X$. At one the invertible map $e^{L(1)}e^{\pi i L(0)}$ preserves the filtration by weight, and transposing the exponential in \eqref{eq:leadingtranslate} gives translation by $-1/2$ on the product. Apply \cref{lem:MMspan} and the first row of \eqref{eq:fourvertical}. Thus \eqref{eq:outsideprobe} gives
\[
                   l_0-l_X\le 2d+2K+1-2\sum_{t\subset iM}h_t .
\]
Adding this to the first line of \eqref{eq:sameprobe} settles $i=M$.

For $i=X$ take also the outside label $X$ and use the second row of \eqref{eq:fourvertical} to detect $M$ with outside weights summing to at most $l_M+K'$. Now
\[
                 l_0-2l_M+l_X\le 3d+3K'+3-2(h+k).
\]
Add three times the preceding bound on $l_0-l_X$ and twice the second line of \eqref{eq:sameprobe}. Both intermediate weights cancel, giving the bound on $6l_0$.
\end{proof}

\begin{proposition}\label[proposition]{prop:threeprimary}
Let $V$ be positive strongly rational of central charge at most $C\ge0$, with the three simple modules and fusion rules \eqref{eq:seventhfusion}. Every nonzero primary in $C_2(V)^\perp$ has weight at most $(31C-7)/5$. In particular \eqref{eq:threeprimary} holds and $V$ is strongly generated through this bound.
\end{proposition}

\begin{proof}
Let $x\in C_2(V)^\perp$ be a nonzero primary of weight $n$. For $i=M,X$ let $d_i$ be the least $s+t$ with a nonzero component of $Y_i(x,1)$ from weight $t$ to weight $s$. These numbers are finite since the annihilator of a nonzero module is an ideal. The analogous minimum on the vacuum module is $n$ by \compref{eq:triangular}{51}{(II.2.11)} and creation.

For each $i$ take a second insertion of bracket weight $l$ giving a nonzero two-point function at the vertical half-period, with $l$ bounded by the corresponding line of \eqref{eq:twoprobes} at $d=d_i$. Indeed use \cref{cor:firsttrace,lem:threedetect} and take a bracket component still giving a nonzero vertical coefficient.

We may also use a second insertion of bracket weight $n$ with nonzero horizontal vacuum term by pairing with $x$. For each of the three choices, all three vertical traces are nonzero. Otherwise a row of $S^{-1}$ annihilates the horizontal vector. The entries in this row are all nonzero, as follows by diagonalizing the fusion matrix of $M$ in \eqref{eq:seventhfusion}. Indeed an eigenvector $(a,b,c)^{\mathsf t}$ of that matrix with eigenvalue $t$ satisfies $b=ta$, $a+c=tb$ and $b+c=tc$. No coordinate of a nonzero solution can vanish. Translation separates the horizontal terms since $0,h,k$ are distinct modulo $\Z$. This would give the zero vector. The vertical traces are independent by the distinct residues of $0,2h,2k$.

Put $D=d_M+d_X$. The three horizontal traces have shifted orders at least $0,h,k$. At each vertical half-period the bounds are $n/2,d_M/2,d_X/2$. Thus the same Wronskian calculation as in \eqref{eq:onegaptwo} gives
\[
                 n+D+h+k\le\frac{3(n+l+2)}4+\frac{3C}8 .
\]
Write $Q=3/2+3C/8-h-k$. Taking $l=n$ gives $D\le n/2+Q$. The smaller of the other two bounds on $l$ is at most their weighted average with coefficients $7/13,6/13$, giving
\[
          l\le (21D+7A+6B_*)/13,\qquad
          13n\le 11D+21A+18B_*+52Q .
\]
Eliminate $D$ and substitute \eqref{eq:fourvertical}. Since $h\ge\bar h$ and $k\ge\bar k$,
\[
       5n\le 42Q+14A+12B_*
          \le 31C+162-133\bar h-210\bar k\le 31C-7
\]
by \eqref{eq:positiveresidues}.

The dual of $R_V/([\omega])$ is the kernel of $L(2)$ in $C_2(V)^\perp$, so \compref{lem:ann}{51}{Lemma~II.2.3} proves \eqref{eq:threeprimary}. The cutoff includes the generator $[\omega]$ itself. Indeed the three characters are independent by their distinct residues, so \compref{eq:cusporders}{17}{(I.3.10)} gives $h+k-c/8\le1/2$. By \eqref{eq:positiveresidues} this implies $C\ge c\ge20/7$. Inducting on the weight now gives generation of $R_V$ through the stated cutoff, hence strong generation by \cite[Theorem 4.11]{LiFil}.
\end{proof}

\subsection{Nilpotence from one-point functions}\label{sec:seventhforms}

Write $\zeta=e^{2\pi i/7}$, $a=7h\bmod7$ in $(\Z/7\Z)^\times$, and let $\rho$ be the representation on the three traces with $S=\rho(\sh)$ and $T_\rho=\rho(\tht)$. We first separate off a scalar character. Up to common scalars on each matrix,
\begin{equation}\label{eq:sevenmat}
  T_\rho\sim\operatorname{diag}(1,\zeta^a,\zeta^{-2a}),\qquad
  S\sim\begin{pmatrix}1&d&e\\ d&-e&1\\ e&1&-d\end{pmatrix},
  \quad u=\zeta^a+\zeta^{-a},\qquad d=\frac{u}{1+u-u^2},\quad e=ud .
\end{equation}
Indeed $d,e$ are the categorical dimensions of $M,X$. Balancing gives $e/d=u$ as in \cref{lem:threeorders}. Using $d^2=1+e$ and $de=d+e$ gives the displayed values. The other entries follow by balancing, or by using the eigenvectors of the fusion matrix of $M$ and symmetry. The contragredient representation has the same description with $a$ replaced by $-a$.

We have $\rho=\chi R_a$ for a character $\chi$ of order dividing six and a representation $R_a$ of $\operatorname{PSL}_2(\mathbb F_7)$. Indeed $\rho(-\id)=\id$ and $(\det T_\rho)^6=1$ by the presentation of the modular group. Thus $T_\rho^{126}=\id$ and $\rho$ factors through the congruence quotient at $126$ by \compref{thm:regverlinde}{162}{Theorem~III.2.1}. In its product decomposition at $7$ and $18$, the factor at $18$ acts by scalars. In fact $\tht^7$ acts by a scalar, and its powers and conjugates generate this factor by elementary row operations over the local factors. The representation of $\mathrm{SL}_2(\mathbb F_7)$ is irreducible by the distinct eigenvalues of $T_\rho$ and nonzero entries of $S$. This group is perfect, since elementary unipotents are commutators with diagonal matrices. Its central involution therefore acts by a scalar of determinant one, necessarily the identity in dimension three. This proves the decomposition, including the assertion on $\chi$ by the abelianization of $\operatorname{PSL}_2(\Z)$.

For $a=1,-1$ take $v=5,2$, respectively, so $v\equiv5a\bmod7$. Use $\bar h,\bar k$ from \eqref{eq:positiveresidues} and put
\[
                 \sigma=2(\bar h+\bar k)-1=
                 \begin{cases}5/7 & (a=1),\\9/7 & (a=-1).\end{cases}
\]
Thus $R_a(\tht)$ has exponents $v/7,v/7+\bar h,v/7+\bar k$ modulo integers, by determinant one and $R_a(\tht)^7=\id$.

The matrices of $R_a$ may be taken over a number field, with integral invertible reductions at the primes in use. In fact \eqref{eq:sevenmat} determines them up to scalars, and determinant one makes the normalizing scalars units away from seven. For the matrix of $\sh$ this follows also by taking the scalar multiple with entries
\[
         \zeta^{-4aij}-\zeta^{4aij},\qquad i,j\in(1,5,3)
\]
in the indicated order. Its square is $-7\id$. Its entries are nonzero also after reduction. Hence $R_a$ stays irreducible at every prime in the following argument.

\subsubsection{From powers to pairs of modular forms}

We state the estimate for both levels used here and in \cref{sec:doublefib}. For this section take $n=7$, $R=R_a$ and $(\alpha,\beta)=(\bar h,\bar k)$. The coordinate indexed by $0$ is the vacuum coordinate.

\begin{proposition}\label[proposition]{prop:seventhjet}
Choose a row of the following table, a prime $p$ as indicated and an integer $b$ with $B=b-6v/n\ge0$.
\[
\begin{array}{c|c|cc|c|c}
 n&v&n\alpha&n\beta&p\bmod n&\text{lower bound}\\ \hline
 7&5&1&5&5&p>\max(18,7B)\\
 7&2&6&2&2&p>\max(18,7B)\\
 5&3&2&4&2&p>\max(30,10B+1)\\
 5&2&3&1&3&p>\max(30,10B+1)
\end{array}
\]
Let $R$ be a determinant-one representation of $\operatorname{PSL}_2(\mathbb F_n)$ over a number field with translation exponents
\[
               v/n,\qquad v/n+\alpha,\qquad v/n+\beta\pmod\Z .
\]
Use a translation eigenbasis in this order in which all matrices are integral at a place above $p$. Assume $R$ is absolutely irreducible both before and after reduction there.

Suppose $g_0,\ldots,g_s$ are holomorphic modular forms for $R$ of weights $2(b+j)$, not all zero. Write $(g_j)_0$ for the first coordinate, of translation exponent $v/n$. Assume $g_j=O(q^{v/n})$ in every coordinate at infinity and
\begin{equation}\label{eq:binomialjet}
       \sum_{i=0}^j(-1)^{j-i}\binom ji(g_i)_0=O(q^{j+v/n})
                                             \qquad(1\le j\le s).
\end{equation}
The difference in \eqref{eq:binomialjet} is taken in the Fourier expansions at infinity, since the summands have different weights.
Then $J=B-\sigma$ with $\sigma=2(\alpha+\beta)-1$ is a nonnegative integer and $s<p+J$.
\end{proposition}

To see the application, suppose that $[\omega]^s\ne0$ in $R_V$. Choose $x_s\in C_2(V)^\perp$ of weight $2s$ with $(x_s,L(-2)^s\vac)=1$. Set
\[
                 x_j=L(2)^{s-j}x_s,\qquad 0\le j\le s .
\]
Then $x_0=\vac$ and $x_j\in C_2(V)^\perp$ by \compref{lem:ann}{51}{Lemma~II.2.3}. With $Z$ the column of one-point functions put
\begin{equation}\label{eq:longchain}
 \begin{aligned}
   f_j&=(-12)^j j!\,Z(x_j),\\
   G_j&=(-12)^j j!\,Z(e^{-L(2)/12}x_j)
                 =\sum_{i=0}^j\binom ji f_i .
 \end{aligned}
\end{equation}
As in \compref{prop:U}{51}{Proposition~II.2.4} the state in the second line has bracket weight $2j$, so $G_j$ is modular of that weight. The vacuum entry of $f_j$ has order at least $j-c/24$ by \compref{eq:triangular}{51}{(II.2.11)} on equal weights. All entries have order at least $-c/24$. Set $b=c/4+6v/7$. This is an integer since $e^{2\pi i b/6}=\chi(\tht)^{-1}$ by the vacuum component. The forms
\[
                              g_j=\eta^{4b}G_j
\]
are holomorphic for $R_a$. They have the common vanishing required in \cref{prop:seventhjet}, and satisfy \eqref{eq:binomialjet} by binomial inversion. As $g_0\ne0$ we get $c/4\ge\sigma$ and $[\omega]^{p+c/4-\sigma}=0$ for any prime as there with $B=c/4$.

The reason to work modulo $p$ is the following identity. Write $a_i$ for the binomial differences of the columns $g_i$, with $a_0=g_0$. In characteristic $p$,
\begin{equation}\label{eq:jetcollision}
        (g_{p+j}-g_j)_0
            =\sum_{i=0}^j\binom ji(a_{p+i})_0=O(q^{p+v/n}).
\end{equation}
Indeed, invert the binomial transform and use $(1+z)^{p+j}=(1+z^p)(1+z)^j$ in characteristic $p$. We will prove that if the tuple were too long, two such columns would differ in weight by $2p$ and be related by a matrix of $p$th powers. Its first row is then prescribed to high order by \eqref{eq:jetcollision}. A test column and its first two covariant derivatives will rule out this matrix.

\subsubsection{Degrees of derivative minors}

Let $Y=X(n)$ be the compact modular curve of full level $n$ with fixed Weil pairing, $D$ the reduced divisor of cusps and $\mathcal L=\Omega^1_Y(D)$. Put $\gamma=g(Y)-1$, $L=\deg\mathcal L$, $A=\deg D$. We will use the identities $L=A+2\gamma$ and $nA=6L$.
\begin{equation}\label{eq:sevencurve}
\begin{array}{c|r|r|r|r}
 n & |\operatorname{PSL}_2(\mathbb F_n)|& A&\gamma& L\\ \hline
 7&168&24&2&28\\
 5&60&12&-1&10
\end{array}
\end{equation}
These numbers follow from the index, cusp width $n$ and absence of elliptic stabilizers. We use \cite[Sections 1.4--1.6]{KatzP} for the smooth proper model over $\Z[1/n,\zeta_n]$ with geometrically connected fibers, disjoint cusps and the identification of forms of weight $2l$ with sections of $\mathcal L^l$. The degrees are unchanged in reduction. At the primes in the table the quotient by $\operatorname{PSL}_2(\mathbb F_n)$ is the $j$-line, and the cover is tame since $p$ does not divide the group order. The stabilizer orders above $1728,0,\infty$ are $2,3,n$, respectively, from the automorphisms of elliptic curves modulo $\{\pm1\}$ and the cusp width. All other stabilizers are trivial. At infinity use $t=q^{1/n}$ and the frame $(dq/q)^l$. Transport these to each other cusp, transporting the column coordinates by $R$. Translation changes each coordinate by a scalar, so its order is well defined.

For a column of sections of a line bundle of degree $e$ on $Y$, form the matrix of successive derivatives in a local frame and parameter, starting with the column itself. Let $r$ be the rank over the function field of the matrix of all derivatives, including order zero. Its first $r$ columns are independent. Indeed the first dependence gives a span stable under differentiation. Changes of frame and parameter are triangular, so the maximal minors of these $r$ columns are sections of the $r$th power of the bundle times $(\Omega^1_Y)^{r(r-1)/2}$. Their degree is
\begin{equation}\label{eq:sevenderivative}
                              E=re+\gamma r(r-1).
\end{equation}
For a triple of rank three this gives the usual Wronskian. If the sum of the three orders at each cusp is at least $S$, then
\begin{equation}\label{eq:sevensum}
                  3e+6\gamma\ge A(S-3),\qquad e\ge AS/3-L .
\end{equation}
In characteristic zero irreducibility suffices for full rank, since the entries of a nonzero equivariant triple are linearly independent.

In characteristic $p$ the ratios of nonzero maximal minors are $p$th powers. Indeed the derivative of the wedge is proportional to the wedge, and the kernel of differentiation in a function field of one variable over an algebraically closed field is the field of $p$th powers, as one sees with a separating parameter. Take any three minors, not all zero, of the same bundle, transforming projectively by an irreducible representation. Remove their common zero divisor $Z$. Taking roots of their ratios gives a map $Y\to\mathbb P^2$, since a rational map from a smooth curve to projective space extends everywhere. Its three coordinate sections have no common zero. Their bundle has degree $d$ with
\begin{equation}\label{eq:rootdegree}
                           pd+\deg Z=E .
\end{equation}
Raising these sections to the $p$th power recovers the original map, multiplying all orders by $p$ after removal of $Z$. The new image spans the plane by irreducibility of the representation with entrywise $p$th roots. Thus $d\ge2$, and for $n=7$ even $d\ge4$. Indeed in genus three a bundle of degree three has at most two sections by Riemann--Roch and the bound of one section in degree one. Lower degrees follow by adding points.

\emph{A common Wronskian test.}
Measure degrees in units of $n-3=L/n$. Thus $\bar e=e/(n-3)$, one order at all cusps costs six units and the preceding lower bound on a root degree reads $\bar d\ge1$. Let $w$ be a lower bound on the sum of the two smallest orders at each cusp. For a nonzero projectively equivariant triple with irreducible action we have
\begin{equation}\label{eq:sevenwrtest}
          \bar e<\min\{p,6+3w\}
         \quad\Longrightarrow\quad\text{the Wronskian is nonzero}.
\end{equation}
Indeed rank one gives $\bar e\ge p$ by \eqref{eq:rootdegree}. In rank two the three minors transform by the exterior square, again irreducible by duality, and vanish to order at least $\max(0,w-1)$ at every cusp. Since $2\gamma/(n-3)=n-6$, \eqref{eq:sevenderivative} and \eqref{eq:rootdegree} give
\[
        2\bar e+n-6\ge p+6\max(0,w-1).
\]
This gives $\bar e\ge(p-n)/2+3w\ge6+3w$ for the primes in the table.

\subsubsection{Comparing the two columns}

\begin{proof}[Proof of \cref{prop:seventhjet}]
We have $J\in\Z$ by the table. At the first nonzero column $g_j$ remove the common order $v$ at all cusps. The resulting degree and lower bounds for the orders are
\begin{equation}\label{eq:firstjetdegree}
           e=L(B+j),\qquad (nj,n\alpha,n\beta).
\end{equation}
The bound on the first coordinate follows from \eqref{eq:binomialjet} and the other two from translation. Whenever the Wronskian is nonzero, \eqref{eq:sevensum} gives
\[
                   B+j\ge2(j+\alpha+\beta)-1,\qquad j\le J .
\]
In characteristic zero this proves $J\ge0$. If the asserted bound on $s$ fails, we can truncate to $s=p+J$ and still have a nonzero tuple.

The transformation laws and the finitely many coefficient vanishings are homogeneous linear conditions on spaces of sections defined over a number field. A nonzero complex solution therefore gives a nonzero solution over a number field. At a prime over $p$ scale it by one factor so that the sections extend over the local model and at least one has nonzero reduction. Indeed clear denominators on a finite affine cover and divide by a uniformizer as long as all reductions vanish. This terminates by following a nonzero Fourier coefficient. Work on the geometric special fiber. The cusp parameters and frames are defined over the local ring, so reduction preserves all the required coefficient vanishings.

Let $j$ now be the least index with nonzero reduction, and write $F=g_j$ on the special fiber. At this point we know only $j\le p+J$. We must recover $j\le J$ in characteristic $p$ before using $g_{p+j}$. We prove
\begin{enumerate}
\item[(i)] the derivative rank of $F$ is three, so $j\le J$ and $G=g_{p+j}$ exists,
\item[(ii)] stacking $G$ above $F$ leaves that rank unchanged.
\end{enumerate}
In both assertions remove order $v$ as in \eqref{eq:firstjetdegree}. In (ii) use the same local frames for the two blocks, with an extra factor $\mathcal L^p$ for $G$. The extra transition functions have derivative zero. Thus each $G$ row in a minor adds $Lp$ to \eqref{eq:sevenderivative}, and the wedge argument still gives $p$th powers for ratios of maximal minors in local frames.

\emph{The two possible failures.}
If (i) fails, put $u=r$, where $r\in\{1,2\}$ is the derivative rank of $F$. If (i) holds but (ii) fails, the stacked column has derivative rank $r=3+u$ with $1\le u\le3$. In this second case take all three $F$ rows and $u$ rows of $G$. Some such minor is nonzero because the $F$ rows are independent. In either case the varying $u$ rows give the action of $\bigwedge^u R$ on the minors, up to common scalars.

If $u=1,2$, take the three root sections of \eqref{eq:rootdegree} and let $m$ be the least order of a root coordinate whose varying rows include row $0$. This minimum is the same at every cusp, since the deck group acts transitively on the cusps and we transport the coordinates by its action. For $u=3$ use $m=d=0$, counting all zeros of the unique determinant in $Z$. Write $x_+=\max(x,0)$.

\emph{Count all the rows of a minor.}
The derivative orders in every term of an $r$-row determinant are $0,1,\ldots,r-1$. Thus we can add lower bounds on the row orders and subtract $\binom r2$ just once. In \textup{(i)} a minor using row $0$ has order at least $nj$. For two rows the other order is at least one, paying for the derivative.

In \textup{(ii)} all three rows of $F$ occur. Their orders sum to at least $nj+n(\alpha+\beta)\ge nj+n-1$. When $u=3$ the last two rows of $G$ contribute another $n-1$. Put
\[
                  a_1=a_2=n-1,\qquad a_3=2(n-1).
\]
Every minor thus has order at least $nj+a_u-\binom r2$. A minor using $G_0$ gains a further $np$ by subtracting $F_0$ in the cusp frame, by \eqref{eq:jetcollision}. The subtraction works for the derivatives as well.

To bound the common order, use a minor involving row $0$ whose root coordinate has order $m$ and subtract $pm$. Take the better of this and the bound valid for every minor. By \eqref{eq:rootdegree}, in the units $\bar d=nd/L$ of \eqref{eq:sevenwrtest} we get
\begin{equation}\label{eq:jetminorcost}
\begin{aligned}
 \text{(i)}\quad &p\bar d+6(nj-pm)_+
       \le un(B+j)+(n-6)\binom u2,\\
 \text{(ii)}\quad &p\big(\bar d+6(n-m)_+\big)+6(nj+a_u)\\
       &\hspace{28mm}\le rn(B+j)+n\binom r2+nup .
\end{aligned}
\end{equation}
Here $nA/L=6$ and $2n\gamma/L=n-6$. In the second line the derivative loss adds $6\binom r2$ on the right.

\emph{Upper bounds for the root degrees.}
Write $\rho=(n-3)/4$ and $T_u=nu+u+3$. We claim
\begin{equation}\label{eq:scaledroots}
\begin{aligned}
 \text{(i)}\quad &\bar d < u\min\{n+2\rho,m+\rho\},\\
 \text{(ii)}\quad &\bar d+6(n-m)_+ < T_u .
\end{aligned}
\end{equation}
In both cases $nB\le p\rho-\epsilon$, where $\epsilon=7$ for $n=7$ and $\epsilon=1$ for $n=5$. Indeed $7B\equiv p\bmod 7$ at level seven, while $5B$ is integral and $10B<p-1$ at level five.

In \textup{(i)} use $j\le p+B$ for the first bound and $unj-6(nj-pm)_+\le upm$ for the second. The term $(n-6)\binom u2$ is smaller than $u\epsilon$.

In \textup{(ii)} the net coefficient of $j$ is nonpositive since $r=3+u\le6$. Hence
\[
 p\big(\bar d+6(n-m)_+-nu-r\rho\big)
       \le n\binom r2-6a_u-r\epsilon
       \le\begin{cases}
             -1 & (n=7),\\
             21 & (n=5).
           \end{cases}
\]
Indeed the three values are $-22,-1,-9$ and $2,21,21$, respectively. This gives the claim since $p>30$ at level five. In particular \textup{(ii)} excludes $m=0$ since $T_u<6n$, ruling out $u=3$.

Both bounds give $\bar d<T_u\le p$ for $u=1,2$.

\emph{The three cusp orders.}
Let $R'$ denote the entrywise $p$th root of $R$ on the special fiber. For each of the four rows, multiply the translation exponents of $R$ in units of $1/n$ by $p^{-1}\bmod n$. The resulting exponents of $R^{\prime}$ are $(1,4,2)$ at level seven and $(-1,0,1)$ at level five. Put $\lambda=(n-1)/2$. Relative to coordinate $0$ the two other exponents are $1,\lambda$ in some order, at either level. Thus up to a common shift the root orders have residues
\begin{equation}\label{eq:rootcost}
            (0,1,\lambda)\quad(u=1),\qquad
            (1,\lambda,1+\lambda)\quad(u=2)
                    \pmod n .
\end{equation}
In each list the first $u$ positions involve row $0$, so their least order is $m$. Exactly one order is zero, since the sections have no common zero and the residues are distinct. Write $S$ for the sum of the orders and $w$ for the smaller positive order. The two Wronskian estimates give one lower bound for all three possible ranks,
\[
               \bar d\ge\min\{p,\ 6+3w,\ 2S-n\}.
\]
Indeed if $\bar d$ is below the first two entries, \eqref{eq:sevenwrtest} gives full rank and \eqref{eq:sevensum} gives the third bound.

If $m=0$, only \textup{(i)} is possible. Subtracting the residue of the zero entry in \eqref{eq:rootcost} gives $S\ge\lambda+1$ for $u=1$ and $S\ge n-2$ for $u=2$. Thus $\bar d\ge u\rho$, contradicting \eqref{eq:scaledroots}.

For $m>0$ write the two positive orders as $m,z$. Then $m\ne n$ by \eqref{eq:rootcost}, so
\[
      T_u-6(n-m)_+\le 2m+T_u-2n-2 .
\]
For $u=1$ the residues of $(m,z)$ are $(n-1,\lambda-1)$ or $(\lambda+1,\lambda+2)$. Hence $w\ge\lambda-1$ and $m+2z\ge n+1$. Since $6+3w\ge n+4=T_1$ and $\bar d<T_1\le p$, we must have
\[
                \bar d\ge 2S-n\ge\max\{m+1,2m+2-n\}.
\]
But \eqref{eq:scaledroots}\textup{(i)} gives $\bar d<m+1$ and \textup{(ii)} gives $\bar d<2m+2-n$.

For $u=2$ the residues are $\lambda+1,n-1$ in some order. Now $w=m$ and $z\ge n-1$, so both $6+3w$ and $2S-n$ are at least $2m+3$. Yet either line of \eqref{eq:scaledroots} gives $\bar d<2m+3$, and we already have $\bar d<p$. This proves both rank assertions.

\emph{The matrix of weight two.}
The common rank three says that the generic span of the derivative columns of the stack is the graph of a matrix $P$ from the $F$ coordinates to the $G$ coordinates. In fact, if $D_F,D_G$ are the two three-row blocks of the first three derivative columns (starting at order zero), then $P=D_GD_F^{-1}$. Its entries are ratios of maximal minors, hence $p$th powers in the local frames. They transform as sections of $\mathcal L^p$ with the conjugation action of $R$. Their denominator is the Wronskian of $F$. Its invariant divisor has degree $3L(B+j)+6\gamma$, and every orbit has at least $A$ points by the ramification indices $2,3,n$. Thus its order anywhere is at most
\[
     \frac{3L(B+j)+6\gamma}{A}
      \le nB-\frac{n\sigma}{2}+\frac{6\gamma}{A}
      \le\begin{cases}7B-2 & (n=7),\\ 5B-1/2 & (n=5).\end{cases}
\]
In either case this is less than $p-2$. Hence $P$ has no poles, since a pole would have order at least $p$. In the first row of $P-\id$ the numerator has order at least $np-2$ at infinity by \eqref{eq:jetcollision}, again by row subtraction. Thus each entry in that row after division vanishes to order strictly greater than $p(n-1)$. The entries of $P$ are $p$th powers and $1$ is a $p$th power in the cusp frame. Taking roots entrywise therefore gives a matrix $\Phi$ of global sections of $\mathcal L$ satisfying
\begin{equation}\label{eq:jetmatrix}
     \Phi|_2 g=R'(g)\Phi R'(g)^{-1},\qquad
                   \Phi_{0*}=(1,0,0)+O(t^n).
\end{equation}

\emph{A frame from one column.}
We will compute $\tr\Phi$ at infinity. It must vanish identically. Indeed an invariant section of $\mathcal L$ descends to a differential on the projective $j$-line with at most a simple pole at infinity, since the cover is tame.

Take a column $f$ for $R'$ of weight $2l$ with cusp orders at least $\nu$, as follows. The three orders are congruent to the translation exponents in units of $1/n$ and lie in an interval of length less than $n$. Coordinate zero has the largest order. Write $m_0=\min_i\nu_i$ and $e_0=Ll-Am_0$.
\[
\begin{array}{c|c|c|c}
 n&l&(\nu_0,\nu_1,\nu_2)&e_0\\ \hline
 7&3&(8,4,2)&36\\
 5&1&(4,0,1)&10
\end{array}
\]
Such a nonzero $f$ exists by Riemann--Roch on the quotient line. Push the three copies of $\mathcal L^l$ to the quotient, impose the cusp orders and take equivariant sections. This gives a rank-three bundle. Locally at a branch point of index $e$, take a parameter $u$ on which the stabilizer acts by a primitive $e$th root, possible by averaging. In an eigenframe each coordinate is $u^a$ times a series in $u^e$, where $a$ is the least allowed order in its residue class. Its degree is
\[
        \frac{3Ll}{6L}-\frac12-1-\frac{\sum_i\nu_i}{n}=-2 .
\]
Thus its Euler characteristic is one. Indeed on pullback the inclusion in the three copies of $\mathcal L^l$ has local colength $\sum a$. Dividing by the degree $6L$ of the cover gives the correction $(\sum a)/e$ at each branch value. At the cusp the exponents are $\nu_i$. At indices two and three the sums are one and three, since $l$ is odd and the stabilizer generators on $R'$ have eigenvalues $1,-1,-1$ and the three cube roots, respectively, by determinant one and nonscalarity. A scalar generator would contradict irreducibility.

On sections of $\mathcal L^j$ use $\nabla f=df-(j/6)f\,d\log\Delta$ in a local frame, where $\Delta=\eta^{24}$ is a section of $\mathcal L^6$ and $d\log\Delta$ denotes the logarithmic derivative of its coefficient in the corresponding frame. The frame changes cancel and the operator preserves the cusp bounds. Form the three columns
\[
                        f,\quad \nabla f,\quad\nabla^2 f .
\]
Their determinant is nonzero. Away from the cusps it is the ordinary Wronskian in local frames, up to a unit. After removing $m_0$ at all cusps use \eqref{eq:sevenwrtest} with $(\bar e_0,w)=(9,2)$ at level seven and $(5,1)$ at level five. The determinant has degree $3(l+1)L=A\sum_i\nu_i$. Thus its cusp orders are exactly $\sum_i\nu_i$, all the orders of $f$ are exact and there are no other zeros.

Express $\Phi f$ and $\Phi\nabla f$ in this frame. Both columns still satisfy the bounds $\nu$. All entries have order at least $m_0$, and the residue modulo $n$ in each coordinate forces the bound there because $\nu_i<m_0+n$. Cramer's rule gives regular invariant coefficients, since every numerator retains the cusp orders. Coefficients in negative degree vanish by degree, and invariant sections of $\mathcal L$ vanish by descent to the $j$-line. Hence for constants $c_1,c_2$ and a section $H$ of $\mathcal L^2$,
\[
            \Phi f=c_1\nabla f,\qquad \Phi\nabla f=H f+c_2\nabla^2 f .
\]

\emph{The trace at the cusp.}
Divide coordinate $i$ by its leading term $a_i t^{\nu_i}$ in $f$. Order the coordinates by increasing $\nu_i$, putting row zero last. The matrix of $\Phi$ in these coordinates is regular, since the original entry $ij$ has order congruent to $\nu_i-\nu_j$ modulo $n$ and $|\nu_i-\nu_j|<n$. Its constant matrix $U$ is lower triangular with trace zero. Its last row is $(0,0,1)$ by \eqref{eq:jetmatrix}.

Write $x,y,z$ for the three values of $\nu_i/n-l/6$ in this order. The leading entries of $f,\nabla f,\nabla^2 f$ are $1,r,r(r-1/6)$ for $r=x,y,z$. Thus the two identities for $\Phi$ give
\begin{equation}\label{eq:jetframe}
 U\begin{pmatrix}1&x\\1&y\\1&z\end{pmatrix}
   =\begin{pmatrix} c_1x&P(x)\\ c_1y&P(y)\\ c_1z&P(z)\end{pmatrix},
   \qquad P(r)=H(0)+c_2 r(r-1/6).
\end{equation}
The last row gives $c_1 z=1$ and $P(z)=z$. Set $a=U_{11}=x/z$. Then $P(x)=ax$ and $U_{22}=-1-a$ by the trace. Subtract $x$ times the first column of \eqref{eq:jetframe} from the second. Its middle entry gives
\[
 P(y)-P(x)=(y-x)(U_{22}+x/z)=-(y-x).
\]

Taking the two divided differences of $P$ based at $x$ gives
\[
 c_2(x+y-1/6)=-1,\qquad c_2(x+z-1/6)=1+x/z .
\]
The three orders are distinct modulo $p$. Since $x+y+z=1/2$, the first equality says $c_2(z-1/3)=1$. Eliminating $c_2$ now gives $2x+z=0$. But the table gives $2x+z=1/2-(y-x)=3/(2n)$, nonzero in the stated characteristics.
\end{proof}

\subsection{The resulting cutoff}

\begin{corollary}\label[corollary]{cor:threecutoff}
Let $V$ be positive strongly rational of charge at most $C\ge0$ with the three simple modules and fusion rules \eqref{eq:seventhfusion}. Take $a=7h\bmod7=\pm1$ in the notation of \eqref{eq:positiveresidues} and let $p$ be the least prime with
\[
                         3p\equiv a\bmod7,\qquad
                         p>\max(18,7c/4).
\]
Then $J=c/4-\sigma$ is a nonnegative integer and for $N=p+J$ we have
\[
          [\omega]^N=0\quad\text{in }R_V,\qquad
          (R_V)_n=0\qquad(n>(31C-7)/5+2(N-1)).
\]
One may use the maximum of $p_a+\lfloor C/4-\sigma\rfloor$ over the two choices of $a$, with $p_a$ chosen by the same rule using $C$ in place of $c$.
\end{corollary}

\begin{proof}
Dirichlet's theorem gives the required primes. The nilpotence bound follows from \cref{prop:seventhjet} applied to \eqref{eq:longchain}. Above weight $(31C-7)/5$ multiplication by $[\omega]$ from two weights lower is surjective by \eqref{eq:threeprimary}. Iteration proves the second assertion.
\end{proof}

\begin{proof}[\hypertarget{proof-rankthree}{Proof} of \cref{thm:rankthree}]
For \eqref{eq:seventhfusion} use \compref{eq:thermal}{13}{(I.2.7)} to bound the sum of the graded dimensions through the cutoff of \cref{cor:threecutoff} and apply \cref{thm:arithmetic}. Filter by the indicated bounds and include the other cases at the start of the section. In the nonpositive case the $C_2$-dimension of $L(-68/7,0)$ is at most three by the degree-six vacuum relation \cite[Proposition 4.3.2]{GKvac}. Thus \compref{lem:tensorCtwo}{53}{Lemma~II.2.5} and \compref{thm:c2}{7}{Theorem~II.1.1} give the $C_2$-bound needed for the tensor products. This completes the algorithm for strongly rational VOAs.

Given instead an effective charge bound, we can use it as a central charge bound in this list and filter by the actual effective charge. By \compref{prop:weakreg}{170}{Proposition~III.2.7} every regular VOA of CFT type in the stated rank range that is not strongly rational has cyclic fusion group of order three. Pointed categories are nilpotent, so \cref{thm:wgt} with rank bound three supplies all remaining entries.
\end{proof}

\section{Charge gaps and small ranks}\label{sec:smallgap}

\subsection{The sharp gap between the two central charges}\label{sec:reggap}

We return to $\Omega=\omega+Ta$ and $U=V^\sigma$ as in \cref{sec:twogradings}. We use the identities of \compref{prop:regreduction}{46}{Proposition~I.6.2} and \compref{thm:regverlinde}{162}{Theorem~III.2.1} in their two gradings.
For a simple $U$-module $X$, let $X^{(a)}$ denote Li's shift with fields $Y_X(\Delta(a,z)v,z)$, where
\[
 \Delta(a,z)=z^{a_0}\exp\left(\sum_{j\ge1}\frac{(-1)^{j-1}}{j}a_jz^{-j}\right).
\]
Thus $K=U^{(a)}$ is a simple current and $X^{(a)}\simeq K\boxtimes X$ as in the proof of \compref{thm:regverlinde}{162}{Theorem~III.2.1}. Writing $a_1a=\kappa\vac$, the shift replaces $H$ by $H+a_0+\kappa/2$ and $a_0$ by $a_0+\kappa$. In particular the lowest space of $K$ is the original vacuum line, since $H+a_0=L(0)$ on $U$.

We determine how close $c$ can be to $c_{\rm eff}$ when self-contragredience fails. The integral grading in \compref{eq:correction}{46}{(I.6.1)} leads directly to a simple current estimate. For the half-integral grading we need to account for the contribution of the minimum weight of $U$ as well.

\begin{proposition}\label[proposition]{prop:reggap}
Let $V$ be a regular VOA of CFT type, $r=r(V)$ and $a_1a=\kappa\vac$ in \compref{eq:correction}{46}{(I.6.1)}. Then $\kappa\ge0$ and its denominator divides $2r$ and is at most $r$. If $V$ is not self-contragredient, then
\begin{equation}\label{eq:reggap}
     c_{\rm eff}(V)-c(V)\ \ge\ \frac{12p}{r},
         \qquad p=\begin{cases}1&r\text{ even},\\2&r\text{ odd}.\end{cases}
\end{equation}
Equality holds precisely when $\sigma=1$ and $\kappa=p/r$. In this case $U$ is positive with cyclic fusion group of order $r$ generated by $K=U^{(a)}$. Equality occurs for every $r\ge3$.
\end{proposition}

\begin{proof}
The lowest weight of $K$ is $\kappa/2$. By \cite[Theorem 3 and Corollary 5.4]{DSW}, it is nonnegative, and zero only for $K=U$, which requires $a=0$. Indeed for $x\in U_1^\Omega$ the shifted zero mode acts on the lowest line by $a_1x$ in vacuum coordinates, whereas on the vacuum it acts by zero. The pairing on $U_1^\Omega$ is nondegenerate. Thus $\kappa>0$ in the non-self-contragredient case. Write $l$ for the denominator of $\kappa$ and $n$ for the order of $K$. Every $K$-orbit of simple $U$-modules has length divisible by $l$, since a shift by $a$ adds $\kappa$ to the $a_0$-spectrum, which is in a single coset modulo $\Z$. This is also the orbit estimate of \cite[Corollary 5.4]{DSW}. We have
\begin{equation}\label{eq:gapidentity}
       c_{\rm eff}(V)-c(V)=12\kappa-24h_{\min}(U).
\end{equation}

\emph{The integral case.}
If $\sigma=1$ then $l\mid r$. For odd $r$ the only possible positive $\kappa<2/r$ is $1/r$. This would give $n=r$ since $l\mid n\le r$, contradicting $n h_K\in\Z$ for odd $n$ by the same corollary. Thus $\kappa\ge p/r$. For $\kappa=p/r$ we have $l=n=r$, so the fusion group is cyclic and $U$ is positive by \cite[Theorem 3]{DSW}. This proves the characterization in this case.

\emph{The half-integral case.}
Suppose $\sigma\ne1$. For invertible $B$ write $M_{B,X}$ for the double braiding scalar with a simple $X$, and $d_B$ for the categorical dimension. As in \compref{thm:regverlinde}{162}{Theorem~III.2.1} and \compref{prop:weakreg}{170}{Proposition~III.2.7},
\[
             M_{J,K}=-1,\qquad M_{J,J}=1,\qquad d_J=-1 .
\]
In particular $n$ is even, and $\operatorname{Rep}(U)$ is not weakly integral by \compref{prop:weakint}{128}{Proposition~II.5.7}. The current $J$ pairs the $K$-orbits without fixed orbits. Indeed $JX=K^iX$ forces $i$ even by taking double braiding with $J$, and then $d_J=d_K^i=1$ by cancellation of the nonzero dimension of $X$. Hence $2l\mid4r$ and the group $G=\langle K,J\rangle$ has order $2n<4r$, as $U$ is not pointed. This proves $l\mid2r$ and $l\le r$.

It suffices to prove strict inequality in \eqref{eq:reggap} when $0<\kappa\le p/r$. For even $r$ this forces $l=r$. For odd $r$ we have $l\ge r/2$, with $l=r$ impossible since $n$ is an even multiple of the odd number $r$ in that case. Hence for odd $r$ the integer $2r/l$ lies in $(2,4]$ and cannot be four. In both cases $(p/r)l<2$, so the numerator of $\kappa$ is one. We obtain
\[
             m=2r/l=\begin{cases}2&r\text{ even},\\3&r\text{ odd}.\end{cases}
\]
We claim $n=l$ and $l=2s$ with $s$ odd. Since $l\mid n$ and $n<2r=ml$, the only possibility with $n\ne l$ is $m=3$ and $n=2l$. In this case $l=2(r/3)$ is even. There are $2l$ labels outside $G$, so they form one $G$-orbit, since each such orbit has size divisible by $2l$. Moreover the nonidentity element $Y=K^l$ centralizes $G$ since $l$ is even and $M_{K,K}=\theta_K^2=e^{2\pi i/l}$ by balancing and duality. If $n=l$ and $4\mid l$, then $m=2$ and again there are $2l$ labels outside $G$, forming one orbit. Now the nonidentity element $Y=JK^{l/2}$ centralizes $G$ since $M_{Y,J}=(-1)^{l/2}=1$ and $M_{Y,K}=-e^{\pi i}=1$.

In either case all labels outside $G$ are noninvertible, as otherwise all labels would be invertible. Since $Y$ centralizes $G$, the double braiding scalar $M_{Y,X}$ is constant on the remaining orbit. It cannot be one, since then $Y$ would centralize the entire category, contrary to nondegeneracy. For a member $X$ of the orbit, $X\boxtimes X^\vee$ centralizes $Y$ and so contains only invertibles. By rigidity it consists of the elements of the stabilizer of $X$, each once. Thus the squared Frobenius--Perron dimension of every such $X$ is an integer, a contradiction. This proves the claim.

The pointed subcategory $\mathcal G$ on $G$ is now nondegenerate. Indeed $K^jJ^b$ centralizes $G$ only if $j$ is even and $e^{2\pi i j/l}=(-1)^b$, forcing the unit since $s$ is odd. By \cite[Theorem 3.13]{DGNO},
\[
               \operatorname{Rep}(U)\simeq\mathcal G\boxtimes\mathcal D
\]
with $\mathcal D$ modular of rank $m$ and not weakly integral. The twists multiply since the factors centralize each other. The label of the positive column of ratios in \compref{lem:minprimary}{22}{Lemma~I.3.6} is the product of the corresponding labels in the two factors. In $\mathcal G$ this label $g=K^jJ^b$ satisfies $M_{J,g}=-1$ and $M_{K,g}=\pm1$, since the positive character is one on each invertible. Thus $j$ is odd and $j=s\bmod l$. As $\theta_J=-1$,
\[
                \theta_g=\theta_{K^s}=e^{\pi i s/2}=\pm i .
\]

Since $\mathcal D$ is modular of rank two or three and is not weakly integral, its fusion rules are Fibonacci or \eqref{eq:seventhfusion}, respectively, by the fusion lists in \cref{sec:ranktwo,sec:threebounds}. Its simple twists have orders dividing five or seven, respectively. In rank two this is the balancing calculation in \cref{sec:ranktwo}. In rank three apply \cref{lem:orderloops} to the labels of $\mathcal D$ inside $\operatorname{Rep}(U)$.

The twist of the positive column of $U$ is therefore nontrivial of order at most $28$. By \compref{lem:minprimary}{22}{Lemma~I.3.6} this gives $h_{\min}(U)\le-1/28$. For even $r$ this proves strict inequality in \eqref{eq:reggap}. For odd $r$, $3\mid r$ and $r\ge9$ by \compref{prop:weakreg}{170}{Proposition~III.2.7}, so $12/l+24/28=18/r+24/28>24/r$ as required.

\emph{Examples attaining the bound.}
For even $r\ge4$ take the lattice $\Z\alpha$ with $\alpha^2=r$ as in \cite[Corollary 5.4]{DSW}. For odd $r\ge3$ start with $\alpha^2=2r$ and an even positive-definite lattice $C$ of determinant two. If $r\equiv1\bmod4$, take $C=E_7$, whose nontrivial dual coset has minimum squared norm $3/2$. This follows also by projecting roots of $E_8$ onto the complement of a root. If $r\equiv3\bmod4$, extend $A_{17}$ by classes $0,6,12$ in its discriminant group of order $18$. This extension $C$ is even and the remaining dual coset has minimum squared norm $5/2$, since it consists of classes $3,9,15$ and the minima are $j(18-j)/18$.

In the odd case adjoin $\alpha/2+\nu$ to $\Z\alpha\perp C$, with $\nu$ in the nontrivial dual coset of $C$. The resulting lattice $L$ is even of determinant $r$. In both cases, with $L=\Z\alpha$ for even $r$, the vector $\xi=\alpha/r$ belongs to $L^*$ and is uniquely shortest in its class. For odd $r$ and $t\alpha+x\in L$ this follows from
\[
       (t\alpha+x)^2/2-(\xi,t\alpha+x)=rt^2-2t+x^2/2 .
\]
For nonzero integral $t$ this is at least $r-2$, and for strictly half-integral $t$ it is at least $r/4-1+3/4>0$. For $t=0$ use positive definiteness of $C$. For even $r$ the difference is $rt^2/2-t>0$ for all nonzero integers $t$. Shift the lattice conformal vector by $-T\xi$. The new momentum weight of $x\in L$ is $x^2/2+(\xi,x)$, positive for $x\ne0$ by the minimum in $\xi+L$. Regularity and rank $r$ follow from \cite[Theorems 3.1 and 4.1]{DMShift}. Completing the square over $L^*$ gives minimum $-\xi^2/2$ at $-\xi$. Thus $c_{\rm eff}-c=12\xi^2=12p/r$ and $L(1)\xi=2\xi^2\vac\ne0$.
\end{proof}

\begin{theorem}\label{thm:gapequality}
For each $r\ge3$, the regular VOAs of CFT type of rank $r$ which are not self-contragredient and attain \eqref{eq:reggap} are obtained as follows. Put $L=\Z\alpha$ and write $\Omega$ for the tensor product conformal vector in the construction.
\begin{enumerate}
\item If $r$ is even, take $\alpha^2=r$ and $U=V_L\otimes C$ for any strongly rational holomorphic VOA $C$.
\item If $r$ is odd, take $\alpha^2=2r$ and a strongly rational VOA $C$ with fusion group of order two. Its nontrivial module $N$ must satisfy
\[
                         r/4+h_N\in\Z_{\ge2}.
\]
Take the unique simple extension
\[
          U=(V_L\otimes C)\oplus(V_{L+\alpha/2}\otimes N).
\]
\end{enumerate}
In both cases use $\omega=\Omega-T(\alpha/r)$ on $U$. For fixed $r$ two outputs are isomorphic if and only if the corresponding VOAs $C$ are isomorphic.
\end{theorem}

\begin{proof}
In the equality case of \cref{prop:reggap} put $\alpha=ra$ and $d=\alpha^2=pr$, using the form $x_1y$ in vacuum coordinates. On $U$ the spectrum of $\alpha_0$ is in $r\Z$. We first recover $V_L$ intrinsically. We give the rank-one argument for the lattice construction of \cite[Theorem 1 and (38)--(41)]{MasLat} since we also need invariance under isomorphisms.

For each $m\in\Z$ the shift $U^{(-m\alpha)}$ is isomorphic to $U$, since shifts compose and $K$ has order $r$. Take $e_m$ to be the image of the vacuum under such an isomorphism $U\to U^{(-m\alpha)}$, with $e_0=\vac$. In the underlying space $U$,
\[
 \alpha_0 e_m=md\,e_m,\qquad H e_m=\tfrac12m^2d\,e_m,\qquad
 \alpha_j e_m=0\ (j>0),\qquad T e_m=m\alpha_{-1}e_m .
\]
The first two equations alone determine the line $\C e_m$, since they put it in weight zero for the shifted grading $H-m\alpha_0+m^2d/2$.

The commutator with $\alpha_j$ is $[\alpha_j,Y(e_m,z)]=md\,z^jY(e_m,z)$ for all $j\in\Z$. The last equation for $e_m$ gives $\partial_zY(e_m,z)=m{:}\alpha(z)Y(e_m,z){:}$, where $\alpha(z)=Y(\alpha,z)$. Apply this to $e_n$. The zero mode contributes $mnd/z$ and the negative modes give
\[
       Y(e_m,z)e_n=c_{m,n} z^{mnd}
              \exp\left(\sum_{j\ge1}\frac{m\alpha_{-j}}{j}z^j\right)e_{m+n}.
\]
Indeed the coefficient at $z^{mnd}$ has charge $(m+n)d$ and weight $(m+n)^2d/2$, and the product is nonzero by \cite[Lemma 3.1]{DMG}.

For clarity, project $Y(e_m,z)Y(e_n,w)e_l$ to the line of charge $(m+n+l)d$ and weight $(m+n+l)^2d/2$. Commuting the negative modes past the first field gives the coefficient
\[
 c_{n,l}c_{m,n+l}\,w^{nld}z^{m(n+l)d}(1-w/z)^{mnd}.
\]
Comparing the leading coefficient at $z=w$ with the iterate gives
$c_{n,l}c_{m,n+l}=c_{m,n}c_{m+n,l}$. Rescale the $e_n$ recursively in both directions so that $c_{1,n}=1$. Since $c_{m,0}=c_{0,m}=1$, the identity then gives $c_{m,n}=1$ for all $m,n$. These are the rank-one lattice fields of \cite[Section 3]{Dong}, with trivial cocycle since $d$ is even. The Heisenberg modules generated by the $e_m$ are Fock modules of distinct charges, and the commutator above determines the fields on all their descendants. Thus their sum is $V_L$ with conformal vector $\omega_L=\alpha_{-1}^2\vac/(2d)$. It depends only on $\Omega$ and $\alpha$.

Write $C=\operatorname{Com}_U(V_L)$ with conformal vector $\Omega-\omega_L$. Decompose $U$ as a $V_L$-module. The charges again give $pt\in\Z$ for each momentum $t\alpha$, so only the vacuum label and, for $p=2$, the label $\alpha/2$ can occur. The vacuum isotypic component is $V_L\otimes C$, by evaluating module maps on the vacuum. It is the fixed-point algebra of $\exp(\pi i a_0)$ when $p=2$, and all of $U$ when $p=1$. Thus it is strongly rational by \cite[Corollary 5.25]{CM} and \cite[Theorem 4.5]{ABD}. This descends to $C$ by \compref{lem:tensorregular}{251}{Lemma~I.7.1}. In the even case the rank formula for the tensor product forces $C$ to be holomorphic.

In the odd case the second label must occur since otherwise the rank is at least $2r$. Its summand is simple over $V_L\otimes C$ by \cite[Theorem 4.4]{DMG}. The index formula \compref{eq:groupindex}{239}{(III.3.4)} applied to the involution gives
\[
                  2r\,\operatorname{FPdim}(\operatorname{Rep}(C))=4r .
\]
Thus $C$ has fusion group of order two. By integrality of weights the second summand is $V_{L+\alpha/2}\otimes N$ with $N$ nontrivial. The lowest original weight on this summand is $r/4+h_N-1$ by taking momentum $-\alpha/2$. This proves the stated condition.

Conversely in the odd case the second summand is an order-two simple current of twist and categorical dimension one, the latter by \compref{prop:weakint}{128}{Proposition~II.5.7} and \compref{lem:positive}{13}{Lemma~I.2.4}. By \cite[Corollary 2.8 and Theorem 3.9]{CKL} there is a simple VOA extension. It is unique up to rescaling the second summand since the only undetermined product is in a one-dimensional intertwining space. The extension is regular by \compref{prop:interregular}{238}{Proposition~III.3.4}, and self-contragredient since the weight-one space belongs to the tensor product. Its category has Frobenius--Perron dimension $r$ by \compref{eq:groupindex}{239}{(III.3.4)}. The same conclusions in the even case follow from the tensor product.

In each case the shift gives CFT type. The contributions from momentum $t\alpha$ including the shift are $pr t^2/2+pt$, strictly positive for nonzero integral $t$. For half-integral nonintegral $t$ use the displayed condition on $h_N$. The shifted VOA is regular by \cite[Proposition 2.14(2)]{SY}, and $a=\alpha/r$ is a nonzero solution of the weight-one equation. The simple current $U^{(a)}$ has order at least $r$ by the denominator of $\kappa=p/r$. The Frobenius--Perron dimension just computed forces exactly $r$ labels, all invertible. This proves equality. Finally an isomorphism of the shifted VOAs can be adjusted to preserve $a$ and $\Omega$ by \compref{thm:conformal}{166}{Theorem~III.2.3}. It then preserves the lines $\C e_m$, hence $V_L$ and its commutant. The converse follows from the construction and uniqueness of the extension.
\end{proof}

\subsection{Possible central charges in ranks three and four}\label{sec:lowcharges}

\begin{theorem}\label{thm:onepair}
Let $V$ be a regular VOA of CFT type which is not self-contragredient. Suppose $r(V)\le4$. The possibilities for $c=c(V)$ are exactly
\[
 \begin{array}{c|l}
 r(V)&\text{central charges}\\ \hline
 3 & 6,10,14,18,\ldots\\
 4 & -2,\ 6,10,14,18,\ldots .
 \end{array}
\]
At $c=-2$ there is just one such VOA, the shift of the rank-one lattice VOA with generator $\alpha$ of squared length four by $-T(\alpha/4)$.

More precisely, put $b=r(V)(c_{\rm eff}(V)-c)/12$. In rank three $b$ is positive even, $3\nmid b$, and $c\equiv2$ or $6\bmod8$ according as $b\equiv 2$ or $4\bmod6$. In rank four all the pairs $(c,b)$ occur subject only to the displayed list and
\begin{equation}\label{eq:fourcharges}
            b>0\ \text{odd},\qquad c\equiv-2b\bmod 8,\qquad
            b=1\quad\text{if }c=-2 .
\end{equation}
\end{theorem}

\begin{proof}
\emph{The charges.}
By \compref{prop:weakreg}{170}{Proposition~III.2.7}, $r=r(V)$ is three or four, $\sigma=1$ and $U$ is positive with fusion group generated by $K$. Write $N=c_{\rm eff}(V)=c(U)$ and $a_1a=\kappa\vac$. Then $\kappa=b/r>0$ by \eqref{eq:gapidentity} and the simple current bound in \cref{prop:reggap}. The twists are $e^{\pi i j^2\kappa}$ on $K^j$ since $h_K=\kappa/2$. Nondegeneracy gives $\gcd(b,r)=1$ and $rb$ is even. The modular relations give
\[
        e^{2\pi i N/8}=r^{-1/2}\sum_{j=0}^{r-1}e^{\pi i j^2 b/r}.
\]
Indeed take the vacuum entry of $S_U T_U S_U=T_U^{-1}S_U T_U^{-1}$, using the positive vacuum row $1/\sqrt r$. For $r=3$ the right-hand side is $i$ or $-i$ for $b\equiv2$ or $4\bmod6$. For $r=4$ it is $e^{2\pi i b/8}$. As $c=N-12b/r$, these give the claimed congruences. In particular $c\equiv2\bmod4$.

For a state $v\in U$ of odd bracket weight $k$, the column of traces is supported on $K,K^{-1}$ with opposite entries. Hence
\[
                        \eta^c Z^U_K(v,\tau)
\]
is a scalar modular form for $\SL$ of weight $k+c/2$, holomorphic also at infinity. Indeed the odd line is stable under $S_U,T_U$, and the multiplier after multiplication by $\eta^c$ is trivial on translation, hence trivial on the full modular group. The initial exponent is zero or larger by $h_K-N/24=-c/24$. The lowest space of $K$ is one dimensional with $a_0$ acting by $\kappa$. Taking $v=a$ gives constant term $\kappa\ne0$, so $1+c/2$ is nonnegative and cannot be two.

At $c=-2$, take $v=a[-1]^3\vac$ in the bracket VOA for $\Omega$. Its trace now gives a modular form of weight two, hence zero. On the Heisenberg states generated by $a$,
\[
 a[-1]^3\vac=a_{-1}^3\vac-\tfrac{\kappa}{4}a .
\]
In fact $a[-1]$ starts with $a_{-1}+\tfrac12 a_0-\tfrac1{12}a_1$, and the higher modes kill products of $a_{-1}$ on the vacuum. The zero mode of the normally ordered cube acts on the lowest space by $a_0^3$. The constant term is thus $\kappa^2(\kappa-1/4)$. It follows that $r=4$, $b=1$, $N=1$. By \cref{thm:gapequality} the complementary holomorphic factor has charge zero, hence is trivial.

\emph{Realization.}
In rank three \compref{ex:three}{170}{Example~III.2.8} gives six. For ten use the odd case $r=3$ of \cref{prop:reggap}, with the rank-$17$ extension of $A_{17}$ there. This gives $N=18$ and $\kappa=2/3$. Tensoring either example with copies of $V_{E_8}$ adds arbitrary multiples of eight. In rank four all pairs in \eqref{eq:fourcharges} are realized in \compref{prop:shiftfamily}{195}{Proposition~III.4.21}.
\end{proof}

\subsection{Vanishing on smooth elliptic curves}

We apply the restrictions on twists to the residue presentation of \compref{sec:nodevanishing}{358}{Appendix~I.C}. Recall its form with fixed input $V$. Place the fixed point at zero and take symbols $(a,f,b)$ linear in $a,b\in V$ and in the elliptic function $f$ with poles only at zero. The map to $V$ is
\[
                 d_1(a,f,b)=\Res_x f(x)Y[a,x]b .
\]
Its kernel is taken modulo the translation relations $((T+L(0))a,f,b)+(a,f',b)$ and the three-residue relations
\[
 \begin{aligned}
    &\Res_y(a,F(x,y),Y[u,y]b)-\Res_x(u,F(x,y),Y[a,x]b)\\
    &\hspace{30mm}{}-\Res_z(Y[a,z]u,F(y+z,y),b),
 \end{aligned}
\]
as in \compref{eq:d2}{82}{(I.8.11)}. Here $u\in V$ and $F$ is elliptic in both variables with poles allowed only at $x=0$, $y=0$ and $x=y$. Each residue is taken at zero in the indicated variable with the other variable fixed. The resulting quotient of the kernel is the first homology.

\begin{corollary}\label[corollary]{cor:smallvanish}
Let $V$ be strongly rational and suppose one of the following holds.
\begin{enumerate}
\item There are at most two simple modules.
\item There are three simple modules and the fusion rules are nonpointed.
\item There are five simple modules, numbered so that the lowest weights satisfy
\[
          h_j\equiv\frac{t\,j(j+1)}{11}\pmod{\Z}
           \qquad(0\le j\le4)
\]
for an integer $t$ prime to $11$.
\end{enumerate}
On every smooth elliptic curve the first homology of the residue presentation with fixed input $V$ vanishes. The dimension of the cokernel of $d_1$ is the number of simple modules.
\end{corollary}

\begin{proof}
The cokernel assertion follows in every rank from \compref{lem:splitimage}{359}{Lemma~I.C.1} and \compref{prop:smoothfree}{361}{Proposition~I.C.5}. We use \compref{thm:smoothspec}{367}{Theorem~I.C.10}, in its four-value form for case \textup{(3)}. Its set of candidates omits at least the vacuum (the zero shift). With fixed input $V$ and at most five labels, nonvanishing would therefore require a nonempty subset of
\[
                     \{12h_i-c/2\mid i\ne0\}
\]
with integral mean. This settles rank one. In all the other cases the labels are self-dual, in case \textup{(3)} because the twists are distinct. Thus $S^2=1$ and $(ST)^3=1$ for the matrices on one-point functions, giving $(\det T)^6=1$. In particular
\[
                     \sum_i(12h_i-c/2)\in 2\Z .
\]

With two labels write $h$ for the nonvacuum lowest weight. Then $12h-c/2\equiv6h\bmod\Z$, which is nonintegral since the twist has order four or five by \cref{sec:ranktwo}.

For three nonpointed labels the possibilities are Ising and \eqref{eq:seventhfusion}, by the list used in \cref{sec:threebounds}. In the latter case $h$ has order seven modulo $\Z$ and $k\equiv-2h\bmod\Z$ by \cref{lem:orderloops} and nondegeneracy. In the Ising case let $h$ belong to the nontrivial invertible object and $k$ to the remaining one. Double braiding of the two is $e^{-2\pi i h}$, of square one and nontrivial by nondegeneracy, so $h\equiv1/2\bmod\Z$. The determinant of the three loops with all four external labels the noninvertible one gives $3h-8k\in\Z$, by \cref{lem:orderloops}. Thus $16k$ is odd.

Put $\alpha=12h-c/2$, $\beta=12k-c/2$. The determinant condition gives
\[
 3\alpha\equiv24h-12k,\qquad
 3\beta\equiv24k-12h,\qquad
 3(\alpha+\beta)\equiv12(h+k)\pmod{\Z}.
\]
In both cases all three right sides are nonintegral, excluding both an integral entry and an integral mean of the two.

\emph{Five labels.}
Put $\alpha_j=12h_j-c/2$. Since $\sum_{j=0}^4j(j+1)=40$, the determinant condition gives $55c/2\equiv480t\bmod 11$. Thus the four integers $55\alpha_j$ with $1\le j\le4$ have residues
\[
          (5j(j+1)-7)t\equiv 3t,\ t,\ 9t,\ 5t\pmod{11},
\]
respectively. No nonempty subset of $\{1,3,5,9\}$ sums to zero modulo $11$. Indeed the total is $18$, and neither a singleton nor a pair sums to $11$ or to $7$. Hence no nonempty subset of the four $\alpha_j$ can even have integral sum.
\end{proof}

For instance the Virasoro minimal model $L(c_{2,11},0)$ satisfies \textup{(3)} with $t=2$. In the notation of \cref{thm:virnegative}, the five labels $U_{2j+1,1}$ have lowest weights $b_{2j+1,1}=(2j^2-9j)/11$ by \cite[Section 4, example (e)]{DMRank}. The criterion only uses their residues and applies to any strongly rational realization of the indicated twists.

The argument makes no assertion about homology at the node. Torsion supported there is invisible on the smooth fibers.

\section{Two Fibonacci factors with the same twist}\label{sec:doublefib}

The bound for three modules used different translation eigenvalues to separate the nonvacuum traces. In rank four even the lowest weights of two modules may agree. We work with the sum of their traces and keep a third nonvacuum trace separate. To control cancellation in the sum, we estimate the cost of detecting one coefficient on both kinds of modules at once. The same third module supplies a second estimate, this time by projection onto a symmetric square. The two estimates have the same leading coefficient.

Throughout this section $V$ is a positive strongly rational VOA whose ribbon category is the product of two copies of the same Fibonacci category with positive dimensions. Write $0,X,Y,Z$ for the simple labels, using the letters also for the modules, with
\[
             X^2=0+X,\qquad Y^2=0+Y,\qquad XY=Z
\]
in the notation where $0$ denotes the tensor unit. The twists of $X,Y$ are $\theta=e^{2\pi i b/5}$, $b=2$ or $3$, and that of $Z$ is $\theta^2$. Write
\[
              m_*=\min(h_X,h_Y),\qquad M_*=\max(h_X,h_Y),
                    \qquad G=\tfrac12+c/8 .
\]

\begin{theorem}\label{thm:doublefib}
Let $V$ be a positive strongly rational VOA whose ribbon category is the product of two copies of one Fibonacci category with positive dimensions. The quotient $R_V/([\omega])$ vanishes in weights above $15c+122$. There is a computable bound on the highest weight of $R_V$ linear in $1+c$. Given a rational upper bound on $c$ one can list these VOAs up to isomorphism with the data of \cref{thm:arithmetic}.
\end{theorem}

\subsection{A symmetric column of three traces}

For a nonzero state $v\in V$, possibly inhomogeneous, let $D_i(v)$ be the least sum of weights of the input and output of a nonzero block of $Y_i(v,1)$ on label $i$. Put $D_i(v)=+\infty$ if all these blocks vanish. Write $D(v)=\min(D_X(v),D_Y(v))$. Take the two-point traces for bracket homogeneous $v,w$, using the multiplicative field convention of \compref{lem:twopoint}{49}{Lemma~II.2.2}. Use the column with components on $0$, the sum on $X,Y$, and the component on $Z$.

Let $k$ be the sum of the bracket weights. If the column at the vertical half-period is nonzero and the horizontal vacuum entry has order at least $a-c/24$, then
\begin{equation}\label{eq:doubleval}
 D_0(v)+D(v)+D_Z(v)+a\le 3k/4+3G-m_*-h_Z .
\end{equation}
Indeed the two columns are exchanged under inversion by the symmetric square of the rank-two matrix, up to a scalar and the choice of coordinates for the sum. This follows from \compref{eq:hseries}{50}{(II.2.7)} and \compref{eq:ope}{50}{(II.2.8)} by the one-point laws. The vacuum row and column have no zero entries. On the horizontal column translation acts by a common scalar times $\operatorname{diag}(1,\theta,\theta^2)$. On the vertical column translation by two acts by a common scalar times $\operatorname{diag}(1,\theta^2,\theta^4)$. Both spectra are simple. Thus the span of the values of the horizontal column is the full space. In fact it is invariant under the diagonal matrix and under the conjugate of its square by inversion. An invariant coordinate subspace containing any coordinate line contains the vacuum line in the other basis, hence every coordinate line. In particular all three entries on each side are independent. At a vertical half-period the powers after adding $c/24$ are bounded below by $D_0(v)/2,D(v)/2,D_Z(v)/2$. For inhomogeneous $v$ this uses
\[
          Y_i(y^{L(0)}v,y)=y^{L(0)}Y_i(v,1)y^{-L(0)}.
\]
On the horizontal side the other two shifted orders are at least $m_*,h_Z$. The horizontal column is modular on $\Gamma_0(2)$, generated modulo signs by translation and the conjugate of translation by two under inversion. Its Wronskian has weight $3k+6$. The cusp widths are one and two, so the valence bound as in \compref{prop:modulespan}{26}{Proposition~I.4.3} gives
\[
   (a+m_*+h_Z-c/8)+(D_0(v)+D(v)+D_Z(v)-c/4)
                   \le (3k+6)/4 .
\]
This is \eqref{eq:doubleval}.

We record the numerical consequences
\begin{equation}\label{eq:doublecharges}
     4/5\le m_*+h_Z\le G,\qquad M_*\le3m_*/2+h_Z+1/2 .
\end{equation}
The first lower bound follows from the residues. For the upper bound take both inputs equal to the vacuum in \eqref{eq:doubleval}, so that $(D_0,D,D_Z,a)=(0,2m_*,2h_Z,0)$. For the other bound apply \cref{lem:pairchannels} to $i$ of weight $m_*$ and $j=Z$, using top inputs with both pairings nonzero. The intermediate labels at zero are $0,i$ and at both other points have lowest weights $M_*,h_Z$. Thus $m_*+2(M_*+h_Z)\le4(m_*+h_Z)+1$.

There is a further restriction if $m_*<M_*$. The difference of the characters of $X$ and $Y$ transforms by scalars under both generators of the modular group, since the two factors have the same modular matrices. Its order at infinity is exactly $m_*-c/24$ since the two leading powers differ. This nonzero weight-zero function therefore gives
\[
                 m_*<M_*\quad\Longrightarrow\quad m_*\le c/24
\]
by \compref{eq:cusporders}{17}{(I.3.10)} for the full group.

For $0\ne B\in V_t$ killed by $L(p)$ for $p\ge2$ put $v=e^{L(1)/2}B$. This has bracket weight $t$ by \compref{eq:bracketweight}{48}{(II.2.1)}. Choose $w$ of bracket weight $t$ whose top ordinary component $w_t$ pairs nontrivially with $B$. As $Jv=2^{-t}B$ for the operator $J$ of \compref{eq:horiz}{49}{(II.2.6)}, the horizontal vacuum coefficient is $4^{-t}(B,w_t)\ne0$. Consequently

\begin{equation}\label{eq:doubleD}
           D_0(v)+D(v)+D_Z(v)\le 3t/2+3G-m_*-h_Z .
\end{equation}

We use \cref{lem:fibspans} for $P=X,Y$, with $K_P=(7h_P+1)/2$. The spanning assertion there uses only four-point functions. In particular it does not require distinct twists on $X,Y$.

\subsection{Four positions and two equal twists}

\begin{lemma}\label[lemma]{lem:fibdirection}
Let $0\ne B\in V_t$ be killed by $L(p)$ for $p\ge2$. For $v=e^{L(1)/2}B$ one has
\[
                   3D(v)+D_Z(v)\le 5t/2+3G+3m_*-h_Z .
\]
\end{lemma}

\begin{proof}
Omit the argument $v=e^{L(1)/2}B$ from the $D_i$. By \eqref{eq:doubleD} we know that $D_0,D,D_Z$ are finite. We use the following description of $D_i$. It is the least input sum for which
\begin{equation}\label{eq:centered}
              \big(B,e^{-T/2}\mathcal B_i(a,1)b'\big)\ne0 .
\end{equation}
Indeed move the translation to $B$. By the contragredient formula of \cite[(4.54)]{LiReg}, this tests $Y_i(e^{-L(1)/2}B,-1)$ between the two inputs up to a fixed nonzero factor and invertible triangular transformations on the inputs. More explicitly the vector paired with $b'$ is
$e^T Y_i(e^{-L(1)/2}B,-1)e^{L(1)}e^{\pi i L(0)}a$.
Transpose $e^T$ to the other input and change the coordinate $-1$ to $1$ by conjugation with $e^{\pi i L(0)}$. This replaces the state by $(-1)^t v$, proving the claim. Formula \eqref{eq:centered} places the two inputs at $1/2,-1/2$ with $B$ at infinity.

We show for each $P=X,Y$ that
\begin{equation}\label{eq:fibdirone}
                          2D_P\le t+D_0+4h_P.
\end{equation}
Fix $a,b'$ in $V$ of weights $A,E$ realizing $D_0=A+E$ in \eqref{eq:centered}. Put $h=h_P$ and take dual top states $u,u'$ of weight $h$ for $P$ and its contragredient. Consider the polynomial
\begin{equation}\label{eq:fibclear}
\begin{aligned}
 F(x,y,z)={}&(x-y)^{D_0}(x^2-z^2)^A(y^2-z^2)^E(2z)^{2h}\\
            &{}\cdot\big(B,Y(a,x)Y(b',y)e^{-zT}\mathcal B_P(u,2z)u'\big).
\end{aligned}
\end{equation}
Here the top states are inserted at $z,-z$. The Jacobi identity with vacuum-label fields suffices for polynomiality. Indeed first give the two top states independent positions. The pair of fields creating them from the vacuum consists of the opposite module operator and $\mathcal B_P$. Locality allows $Y(a,x)$ to pass both and $Y(b',y)$ after multiplication by the displayed difference factors. The powers $A,A$ suffice since $a_j$ kills top states for $j\ge A$, and $D_0$ suffices for $a,b'$. Moving to the vacuum gives only nonnegative powers of $x$, and the same holds for $y$. In the original order, the top pair after multiplication by its difference to power $2h$ has only nonnegative powers of both positions, by translation and \compref{eq:weightout}{15}{(I.3.1)}. The resulting series is homogeneous of degree $t+2D_0$, hence a polynomial. Set the positions to $z,-z$. At $z=0$ only the vacuum term remains. Setting $x=1/2$ and $y=-1/2$ then gives a nonzero multiple of \eqref{eq:centered} for $a,b'$, by the continuation of the translation identity
$Y(a,x)Y(b',y)\vac=e^{yT}Y(a,x-y)b'$ after pairing with $B$. Thus $F\ne0$.

Consider the four points $x,y=\pm1/2$, $z=1/2$ with independent signs. Expand the vacuum-label fields about the indicated top states by associativity. For displacements scaled by one parameter, the contribution with final weights $s,s'$ has degree $s+s'-D_0-2h$ before multiplication. Its pairing is \eqref{eq:centered}, so a nonzero term requires $s+s'\ge D_P$. In particular $D_P$ is finite, since otherwise the polynomial would vanish to all orders at the collision. This calculation also works when both fields approach the same state, by taking successively ordered displacements. Generic displacement ratios compute the order in the affine plane $z=1/2$. The difference factors contribute $D_0$ for opposite signs and $2D_0$ for equal signs. Thus the orders are at least $D_P-2h$ at two points and $D_P+D_0-2h$ at the other two.

The sum of the four orders is at most twice the degree. Indeed $F(x,y,1/2)$ is nonzero by homogeneity. Factor out all powers of $x-1/2$ and $x+1/2$. Each linear factor contributes two to the sum. Restrict the remaining polynomial to each of the lines $x=\pm1/2$. Both restrictions are nonzero, and the sum of the two orders on each line is at most the remaining degree, since restriction cannot lower the order at a point. Hence
\[
                 4D_P+2D_0-8h\le 2(t+2D_0),
\]
proving \eqref{eq:fibdirone}. Taking $h_P=m_*$ gives $2D\le t+D_0+4m_*$, whether or not $D_P=D$. Adding \eqref{eq:doubleD} eliminates $D_0$ and gives the assertion.
\end{proof}

\subsection{Detecting the sum of the two traces}

Let $x$ be a nonzero primary in $C_2(V)^\perp$ of weight $n$. Put
\[
                      d=D(x),\qquad e=D_Z(x).
\]
We have $D_0(x)=n$ by \compref{eq:triangular}{51}{(II.2.11)} and creation. Thus $d+e\le n/2+3G-m_*-h_Z$ by \eqref{eq:doubleD}. We seek a second insertion of small weight giving a nonzero trace column.

For $i=X,Y,Z$ put $d_X=d_Y=d$ and $d_Z=e$. View the block
$\proj_sY_i(x,1)|_{W^i_t}$ as a tensor $C_{i;s,t}\in W^i_s\otimes (W^i_t)^*$. Take $\lambda_i\ne0$ to be the scalar multiplying the right-hand side of the pairing formula in the proof of \cref{cor:firsttrace}. For each label form
\[
 C_i=\lambda_i^{-1}\!\sum_{s+t=d_i} e^{-\pi i t}C_{i;s,t}
        =\sum b\otimes c',\qquad
 B^p_{i,r}=\sum\mathcal I^p_r(b,c').
\]
Here $\mathcal I^p$ denotes the chosen operator from $i,i^\vee$ to $p$, with $\mathcal I^0=\mathcal B_i$. One of $C_X,C_Y$ may vanish. For homogeneous $w$ the coefficient in \eqref{eq:firsttrace} at sum $d_i$ is $(-1)^{\wt w}(B^0_{i,\wt w},w)$. Thus the normalization matters when we add the two components for $X,Y$.

We can take both slots of every summand to be primary. For a positive integer $m$ the same argument as for $L(1)$ in \cref{cor:firsttrace} uses the commutator of $L(m)$ on the output and $L(-m)$ on the input. In both cases the commutator of the primary field is a linear combination of the field and its derivative at one, evaluated between spaces of smaller weight sum. Thus each $C_i$ is killed by the positive Virasoro modes on either slot.

We need one consequence even for sums of tensors. Suppose the common weight sum is $d$, and put $B_r=\sum\mathcal I^p_r(b,c')$ in a fixed output label, summing also over the tensors in use. If $t$ is its first nonzero weight, then
\begin{equation}\label{eq:fibprimary}
                         L(m)B_t=0\qquad(m\ge2).
\end{equation}
Indeed, writing $s=\wt b$, the commutator gives
\[
 L(m)B_t=(t-m-d)B_{t-m}+(m+1)\sum s\,\mathcal I^p_{t-m}(b,c').
\]
Twice the last sum without $m+1$ is $L(1)B_{t-m+1}-(t-m-d)B_{t-m}$. Both terms vanish.

We shall apply \eqref{eq:outsideprobe} with $Z$ and one of $P=X,Y$ as inner and outside labels in either order. The full product $Z^2$ has repeated twists, so \eqref{eq:traceprobe} is unavailable for $Z$. But the two common summands of $P^2$ and $Z^2$ are $0,P$, and $PZ$ is multiplicity free with distinct twists. Thus \cref{lem:pairchannels} gives the irreducibility needed in the proof of \eqref{eq:outsideprobe}. For these two common channels the same proof gives finite orders as soon as the vector of sums is nonzero.

\begin{lemma}\label[lemma]{lem:fibsum}
The first nonzero weight $L$ of $B_{X,r}^0+B_{Y,r}^0$ exists and satisfies
\[
               L\le 15d/4+R,\qquad R=31/8+19M_*/8+m_*+3G/2-h_Z .
\]
\end{lemma}

\begin{proof}
Let $t$ be the first weight of either vacuum product separately. This is finite by \cref{lem:channelprobe}. If there is cancellation at $t$, write $B=B_{X,t}^0=-B_{Y,t}^0$ and $v=e^{L(1)/2}B$. We may name the labels so that $D_X(v)=D(v)$, since swapping them just negates $B$. By \eqref{eq:fibprimary} we can use \cref{lem:fibdirection} for $B$. Otherwise take $X$ with $B_{X,t}^0\ne0$. Let $l$ be the first output weight of $B_{X,r}^X$.

Use two tests with outside label $X$, making the vector of sums of \cref{lem:channelprobe} for the $X$ tensor nonzero. Write $q_*=A+E$ for the sum of the outside weights.
\begin{enumerate}
\item We may take $q_*=d$, using the vacuum coefficient at one as in that lemma.
\item We may take $q_*\le l+K_X$ by \cref{lem:fibspans}, testing \eqref{eq:leadingtranslate} through $X$. Indeed transposition of $\mathcal J^X$ applies $e^{L(1)}e^{\pi i L(0)}$ to the outside input and transfers $e^{-L(1)/2}$ to the product as $e^{-T/2}$, as in \cref{lem:threedetect}.
\end{enumerate}
Put $A_*=3-2h_X$ and $K=K_X$. For two channels we may replace the constant $1-2h_X$ in \eqref{eq:outsideprobe} by $A_*$, which also works with three channels below. If $L=t$, the two tests give $L+l\le4d+A_*$ and $L-l\le2d+2K+A_*$ by \eqref{eq:outsideprobe}. Thus $L\le3d+K+A_*$ and we are done since $K+A_*=7/2+3h_X/2\le R$ by \eqref{eq:doublecharges}.

Suppose now there is cancellation. Include for the same outside vectors the single channel of the $Y$ tensor, through the unit. In both vectors take $\mathcal J^0$ to be the opposite module operator. In the sums with multipliers $z^d(1-z)^s$, the sum of the two unit components has order at least $L$ at zero, provisionally allowing $L=\infty$. Indeed the $L(1)$ calculation preceding \eqref{eq:outsideprobe} is linear and has exactly the same coefficients for the two tensors. If the extra scalar function is nonzero, it spans an invariant line. This line has zero intersection with the irreducible two-dimensional span of the $X$ components. In that case it cannot cancel the entire $X$ unit component. If the extra function vanishes, the $X$ unit component alone is nonzero. In either case $L$ is finite. In the three-dimensional case the same change of basis is valid because both tensors have total weight $d$, and their first slots have weights congruent modulo $\Z$. Use the sum in place of one unit component, retaining the other of order at least $t$. In each of the other two bases the sum of the intermediate weights is at least $h_X$. The Wronskian gives the bounds
\begin{equation}\label{eq:fibtests}
 \begin{aligned}
 L+t+l&\le3(d+q_*)+A_* &&\text{if the extra function is nonzero},\\
 L+l&\le2(d+q_*)+A_* &&\text{otherwise}.
 \end{aligned}
\end{equation}

Our first two tests can have different channel counts. In either test we have
\[
             L+l+\min(t,d+q_*)\le3(d+q_*)+A_* .
\]
Equivalently the upper bound for $L+l$ is the larger of the two bounds in \eqref{eq:fibtests}, hence increases with $q_*$. Put
\[
         L'=L-K-A_*,\qquad r=l+K,\qquad t_0=\min(t,2d,d+r).
\]
Using $q_*=d$ and the upper bound $q_*\le r$ in the two tests gives
\[
          L'+r+t_0\le6d,\qquad L'-2r+t_0\le3d.
\]
Twice the first inequality plus the second gives $L'+t_0\le5d$.

We only need to consider $L'>3d$, since $K+A_*\le R$. Then $t_0<2d$. If $t_0=d+r$ we have $r<d$ and the second inequality gives $L'\le2d+r<3d$. Thus $t_0=t$.

Now test the coefficient $B$ itself. With outside label $X$ and $p=0$ the vector inside the pairing in \eqref{eq:leadingtranslate} is
\[
                   e^T Y_X(e^{-L(1)/2}B,-1)a .
\]
As in \eqref{eq:centered}, transposition and rotation by $\pi$ show that the least $q_*$ detecting it is $D_X(v)=D(v)$. The other contribution has the opposite nonzero coefficient. This gives the first line below by \eqref{eq:fibtests}. For the second line test the $X$ tensor alone with outside label $Z$. The same calculation gives $q_*=D_Z(v)$. Here one must use the $X$ tensor alone, since the unit terms would cancel at weight $t$ in the sum. Apply \eqref{eq:outsideprobe}, using $XZ=Y+Z$.
\begin{equation}\label{eq:fibthird}
 \begin{aligned}
   L+l+t&\le3d+3D(v)+A_*,\\
     l+t&\le2d+2D_Z(v)+1-2(h_Y+h_Z).
 \end{aligned}
\end{equation}

Add half the second inequality in \eqref{eq:fibthird} to the first. By \cref{lem:fibdirection} this gives
\[
  L'+3r/2-t\le4d+C,\qquad
  C=3G+3m_*-2h_Z+1/2-h_Y+K/2 .
\]
Combine the two inequalities for $t_0=t$ with this one using weights $1,5,6$, respectively. Both $r$ and $t$ cancel, leaving $12L'\le45d+6C$. Finally $K+A_*+C/2\le R$ since $h_X\le M_*$ and $h_Y\ge m_*$.
\end{proof}

\begin{lemma}\label[lemma]{lem:fibZ}
The first nonzero weight $L_Z$ of $B_{Z,r}^0$ exists and satisfies
\[
               L_Z\le15e/4+R_Z,\qquad R_Z=23/8+7M_*/2-19m_*/8-7h_Z/8 .
\]
\end{lemma}

\begin{proof}
For four labels $Z$ the changes of channel bases are tensor squares of the changes for a single Fibonacci factor, in matching product bases. Continuation respects the projection onto the symmetric square, also after multiplication by a common scalar character. Indeed the projection is $(1+\tau)/2$ on the channel coordinates, where $\tau$ exchanges the two factors, and commutes with each change $F\otimes F$. In the order $0,X,Y,Z$ we can use the three coordinates
\[
             f_0,\quad (f_X+f_Y)/2,\quad f_Z
\]
in every channel basis. This does not require an automorphism of the VOA interchanging $X$ and $Y$. The order of the middle coordinate is \emph{at least} the lesser of the two orders, even when the first terms cancel. The symmetric square is irreducible. Indeed the loops at zero and one each have three distinct eigenvalues, and the vacuum row and column of the change of basis and its inverse have no zero entries, by the duality triangles in each factor. Now use the eigenline argument of \cref{lem:pairchannels}.

\emph{Spanning through $Z$.}
Let $\mathcal I$ be a nonzero operator of type $\mathcal I_{ZZ}^Z$. We claim that $Z_u$ is spanned by the projections of $e^{\lambda T}\mathcal I(v,1)w$ for
\[
         \wt v+\wt w\le2u+K_Z,\qquad K_Z=(9h_Z-3m_*+3)/2
\]
at any fixed $\lambda\in\C$. As in \cref{lem:fibspans}, start with $\lambda=0$. At the first failure take a nonzero annihilator $a$ of weight $u$ in the dual. The same commutations apply since increasing the output weight by $j>0$ increases the allowed sum by $2j$, while the commutations cost at most $j$. Thus $a$ is primary. Fields with input $a$ vanish between $V$ and $Z$ for weight sums below $u$, and between $Z$ and $Z$ through sum $2u+K_Z$.

Take $a$ at the moving point, two top states at $0,1$ and a dual state of weight $u$ at infinity, making both pairings nonzero. The vacuum channel at infinity survives the projection. At zero and one the intermediate weights through $0,Z$ are at least $u-h_Z$ and strictly greater than $2u+K_Z-h_Z$, respectively. The mixed weight is at least $m_*$. At infinity the three bounds sum to at least $m_*+h_Z$. Thus \compref{eq:sphereorders}{17}{(I.3.9)} gives
\[
            6u+2K_Z-3h_Z+3m_*<6u+6h_Z+3 ,
\]
contrary to the choice of $K_Z$. Translation follows by the induction modulo $TZ_{u-1}$ in \cref{lem:fibspans}.

\emph{Three tests.}
For the $Z$ tensor write $l_P$ for the first weight through $P=X,Y$, let $l=\min(l_X,l_Y)$, and write $\nu$ for the first weight through $Z$. Allow infinite orders initially. With outside label $Z$ and $A+E=e$ the vacuum coefficient at one can be made nonzero as in \cref{lem:channelprobe}. The projection therefore gives a nonzero vector of functions, since it keeps the vacuum component at one. Its three components at zero are linearly independent by irreducibility, with orders bounded below by $L_Z,l,\nu$. These three lower bounds are consequently finite. Only one of $l_X,l_Y$ needs to be finite. The lower bounds on the intermediate weights at one and infinity are $0,m_*,h_Z$ in each basis. Hence
\[
                         L_Z+l+\nu\le6e+3-2(m_*+h_Z) .
\]
Now take the outside label $P$ realizing $l$. As in the second test for \cref{lem:fibsum}, make \eqref{eq:leadingtranslate} nonzero through $P$ with $A+E\le l+K_P$. The two channels give
\[
             L_Z-l\le 2e+2K_P+1-2(m_*+h_Z)
\]
by \eqref{eq:outsideprobe}. Finally return to outside label $Z$. By the spanning just proved with $\lambda=-1/2$ and the same transposition, we can take $A+E\le2\nu+K_Z$ to detect the leading coefficient through $Z$. It survives the projection, so
\[
             L_Z+l-5\nu\le3e+3K_Z+3-2(m_*+h_Z).
\]
With weights $5,6,1$ the three inequalities eliminate $l,\nu$ and give
\[
          L_Z\le15e/4+2+K_P+K_Z/4-2(m_*+h_Z)\le15e/4+R_Z .
\]
\end{proof}

\begin{proof}[Proof of the quotient bound in \cref{thm:doublefib}]
Recall that $x\in C_2(V)^\perp$ is primary of weight $n$, with $d=D(x)$ and $e=D_Z(x)$. By the normalization of the action tensors, \cref{lem:fibsum,lem:fibZ} supply ordinary second inputs detecting the coefficients at shifted vertical order $d/2$ in the sum and $e/2$ on $Z$, respectively. Take the input of smaller weight and pass to a bracket component still giving a nonzero coefficient. Its weight $P$ satisfies
\[
             P\le\min(15d/4+R,15e/4+R_Z)\le15(d+e)/8+(R+R_Z)/2 .
\]
By \cref{lem:horizontalgap} the horizontal vacuum order after shifting is at least $(n-P)/2$. Write $Q=3G-m_*-h_Z$. Thus \eqref{eq:doubleval} and \eqref{eq:doubleD} give
\[
      \frac34 n+d+e\le\frac54 P+Q,\qquad d+e\le n/2+Q.
\]
Eliminating $P$ first gives $24n\le43(d+e)+20(R+R_Z)+32Q$. Thus the coefficient left on the $n$ side after using $d+e\le n/2+Q$ is $24-43/2=5/2>0$. We obtain
\[
 \begin{aligned}
  n&\le30Q+8(R+R_Z)\\
   &=102G+54+47M_*-41m_*-45h_Z .
 \end{aligned}
\]
If $m_*=M_*$, use $m_*+h_Z\le G$ to get $n\le108G+54-51h_Z\le15c+122$. Otherwise \eqref{eq:doublecharges} gives
\[
     n\le102G+155/2+59m_*/2+2h_Z\le104G+155/2+55m_*/2.
\]
Since $2/5\le m_*\le c/24$, we have $c\ge48/5$ and $n\le679c/48+259/2\le15c+122$. As in \cref{prop:threeprimary}, this proves the bound on $R_V/([\omega])$.
\end{proof}

\subsection{The power of the conformal vector at level five}

Write
\[
      \alpha=b/5,\quad \beta=2\alpha-\lfloor 2\alpha\rfloor,\quad
      v=5-b,\quad \sigma=2(\alpha+\beta)-1,\quad B=c/4.
\]
We check the level-five hypotheses of \cref{prop:seventhjet} in the three trace coordinates used above.

\begin{proposition}\label[proposition]{prop:fifthjet}
We have $J=B-\sigma\in\Z_{\ge0}$. For any prime $p\equiv b\bmod5$ with $p>\max(30,10B+1)$ we have $[\omega]^{p+J}=0$.
\end{proposition}

\begin{proof}
Use the same three coordinates for one-point functions as for the two-point traces. The representation is $\chi R$, where $\chi$ is a character of order dividing six and $R$ factors through $\operatorname{PSL}_2(\mathbb F_5)$. In fact we can take
\[
 R(\tht)=\operatorname{diag}(\theta^{-1},1,\theta),\qquad
 R(\sh)=-\operatorname{Sym}^2
             \left(\frac{1}{\sqrt{1+\delta^2}}
                       \begin{pmatrix}1&\delta\\ \delta&-1\end{pmatrix}\right),
                \qquad \delta=(1+\sqrt5)/2
\]
in the coordinates for the sum. They have determinant one. For the rank-two matrix inside the symmetric square, its product with $\operatorname{diag}(1,\theta)$ has scalar cube whose square is $-\theta^3$, by the modular relations and the determinant. Thus the displayed matrices satisfy the relations of the triangle group of orders $2,3,5$, which is $\operatorname{PSL}_2(\mathbb F_5)$. The given one-point matrices differ by scalars and factor through $\operatorname{PSL}_2(\Z)$, proving the assertion. From $\chi(\tht)$ we obtain $a=B+6v/5\in\Z$ (this $a$ plays the role of the integer called $b$ in \cref{prop:seventhjet}), and $6v/5+\sigma$ is $5$ or $3$, respectively.

In characteristic zero and after reduction at any prime as in the statement, $R$ is irreducible. Indeed the translation spectrum is simple, and the vacuum row and column of inversion have no zeros by $\delta^2=\delta+1$ and $(1+\delta^2)(1+(1-\delta)^2)=5$. The exponents are $v/5,v/5+\alpha,v/5+\beta$ modulo integers.

Suppose $[\omega]^s\ne0$. Apply \eqref{eq:longchain} in these coordinates and put $g_j=\eta^{4a}G_j$. The columns have weights $2(a+j)$ for $R$, with common order at least $v/5$, and satisfy \eqref{eq:binomialjet} by binomial inversion. As $g_0\ne0$, the last two rows of \cref{prop:seventhjet} give $J\in\Z_{\ge0}$ and $s<p+J$, as required.
\end{proof}

\begin{proof}[Completion of the proof of \cref{thm:doublefib}]
The primary estimate and \cref{prop:fifthjet} give
\begin{equation}\label{eq:fifthcut}
             (R_V)_n=0\qquad(n>15c+122+2(p+J-1))
\end{equation}
by iterating multiplication by $[\omega]$ as in \cref{cor:threecutoff}. Use the least prime of the specified residue above the threshold with the given charge bound in place of $c$, taking the larger cutoff over $b=2,3$. The prime number theorem in arithmetic progressions gives linear growth. For the algorithm use \compref{eq:thermal}{13}{(I.2.7)} and \cref{thm:arithmetic,thm:algcat} and keep the specified categories, charges and positive weights.
\end{proof}

\technicalappendix

\section{A finite test for prescribed singular products}\label{app:ope}

The algorithm of \cref{sec:arithmetic} needs a certificate that a finite list of singular products can be realized by a simple VOA. A test of Jacobi on a freely generated algebra would be inconvenient here. Relations among the normally ordered products of the generators must be allowed. We give a finite test using rational functions on the sphere.

For the approach by non-linear conformal algebras see De Sole and Kac \cite[Theorem 3.9 and Remark 6.13]{DSK}. For universal vertex algebras with prescribed $C_1$-relations and calculation of their Zhu algebras see Ding, Jiang and Zhang \cite[Sections 2--5]{DJZ}. We ask for a nonzero simple realization with a distinguished conformal vector. The criterion below bounds the total weight of generator insertions that one has to test and computes the relations in the simple quotient in each weight.

\subsection{Input and criterion}

Take a finite set $\mathcal S$ of letters with weights $h_a\in[1,N]\cap\tfrac12\Z$ for an integer $N\ge2$, including a letter $\omega$ of weight two. Include the vacuum $\vac$ of weight zero separately. Formal words are made by taking arbitrary products $A_m B$, $m\in\Z$, starting from these letters and the vacuum. We distinguish two numbers for such a word. The weight is given by
\[
 h_{A_m B}=h_A+h_B-m-1 .
\]
The sum of the weights of the letters, with repetitions and ignoring the mode indices, is denoted by $l(A)$ for a word $A$. Write $TA=A_{-2}\vac$. A negative word is a string of negative modes of letters on the vacuum, with the empty string allowed. For a negative word $A$ we have $l(A)\le h_A$.

Fix $c\in\C$. For each ordered pair of letters $a,b\in\mathcal S$ prescribe
\[
 a_j b=P_j(a,b)\qquad(j\ge0),
\]
where $P_j(a,b)$ is a linear combination of negative words of weight $h_a+h_b-j-1$. In particular it is zero for $j\ge h_a+h_b$. We require
\begin{equation}\label{eq:stress}
 P_0(\omega,a)=Ta,\qquad P_1(\omega,a)=h_a a,\qquad
 P_2(\omega,a)=0
\end{equation}
and $P_3(\omega,\omega)=(c/2)\vac$. For $a\ne\omega$ we allow arbitrary $P_j(\omega,a)$ for $j\ge3$ subject to the weight convention. Letters in expressions for states may be read as $a_{-1}\vac$.

A realization here is a simple vertex algebra with a Virasoro vector $\omega$ of charge $c$, translation $\omega_0$ and grading $\omega_1$ in $\tfrac12\Z_{\ge0}$ with finite-dimensional pieces and vacuum line in weight zero. We require ordinary locality without signs, integral mode indices, and generation by the specified states in their given weights with the prescribed singular products. For integral letter weights this is exactly a simple VOA of CFT type. We allow half-integral weights for the auxiliary grading in \cref{sec:twogradings}.

\begin{theorem}\label{thm:finitecheck}
For the input just described there is a finite system of polynomial tests over $\Q$ in the prescribed coefficients and $c$ for the existence of a realization. They use symmetry and decay tests through total letter weight $2N$ and scalar collision tests using sphere functions through total letter weight $6N-4$. If the tests hold, the realization is unique up to an isomorphism respecting the generators and is strongly generated by them. For algebraic input one can compute bases and all mode products in any specified weights over the field of the input. For integral letter weights one can also compute the normalized invariant form.
\end{theorem}

A realization allows linear relations among the letters themselves. For example prescribed independence can be checked separately by computing the relations in those weights.

We first give the symmetry and decay tests. The remaining tests use the three-letter collision in \eqref{eq:trirel}. We then propagate symmetry and decay to arbitrary lists before constructing the simple realization. Let $\Phi$ be a rational function of the positions of a list of insertions, linear in the states. In writing such functions we usually suppress the positions. Set $\Phi(\varnothing)=1$ and omit any vacuum insertion. For a composite insertion use the rule
\begin{equation}\label{eq:insert}
 \Phi((A_m B)(z),\ldots)=[x^{-m-1}]\Phi(A(z+x),B(z),\ldots).
\end{equation}
The notation $A(z)$ specifies a position. The Laurent expansion is at $x=0$ with the other positions generic. For a nested word, first perform the coefficient extractions for its innermost mode products. Coefficients for disjoint pairs commute since all other differences of positions are units at the two generic collisions. For a list of letters $a_1,\ldots,a_s$ with $s>0$ define recursively
\begin{equation}\label{eq:spherealgorithm}
 \Phi(a_1,\ldots,a_s)=
  \sum_{i=2}^s\sum_{j\ge0}
    \frac{\Phi(a_2,\ldots,P_j(a_1,a_i),\ldots,a_s)}
         {(z_1-z_i)^{j+1}} .
\end{equation}
The displayed insertion replaces $a_i$ at $z_i$. In this recursion expand each word in place, keeping the order of its letters. Every numerator uses functions on lists of strictly smaller total letter weight. Thus the rule is well defined even before any tests. All functions have poles only at collisions, are translation invariant and are homogeneous of degree minus the sum of the input weights, by the two formulas. In particular the function is zero for nonintegral total weight, since its degree as a nonzero rational function would be integral.

For lists of total letter weight at most $2N$, test symmetry under simultaneous permutation of letters and positions, and the bounds
\begin{equation}\label{eq:letterdecay}
             \Phi=O(z_i^{-2h_{a_i}})\qquad(z_i\to\infty)
\end{equation}
in each position separately. These are finite polynomial tests. After clearing the position denominators, which are independent of the input coefficients, the bounds just set certain leading coefficients to zero. By symmetry we can put either letter first in \eqref{eq:spherealgorithm}. Thus for any ordered pair $a,b$ the coefficient of $(z_a-z_b)^{-j-1}$, $j\ge0$, is given by inserting $P_j(a,b)$ at $z_b$. We call this the prescribed polar part.

\emph{Necessity.}
In a realization take the vacuum matrix coefficients. They are expansions of symmetric rational functions. Indeed multiplying by the pairwise differences to powers $\lfloor h_a+h_b\rfloor$ permits every ordering by locality and the weight bounds. Putting each position innermost excludes negative powers there by creation, so homogeneity gives a polynomial. Associativity gives the prescribed polar parts.

All letters are quasi-primary by \eqref{eq:stress}. The negative strings span by \compref{lem:negativewords}{43}{Lemma~I.5.10}\textup{(2)}, so the weight-one space is spanned by weight-one letters. Hence $L(1)V_1=0$. Commuting $L(1)$ through the fields gives
\begin{equation}\label{eq:mobius}
      \sum_i(z_i^2\partial_{z_i}+2h_{a_i}z_i)\Phi=0 .
\end{equation}
For a nonzero function whose highest power at infinity in $z_i$ is $m$, the coefficient of $z_i^{m+1}$ forces $m=-2h_{a_i}$. This proves \eqref{eq:letterdecay}. Partial fractions now give \eqref{eq:spherealgorithm}, so the calculated functions are the vacuum coefficients.

\subsection{Detection by bounded total weight}

We will propagate symmetry and the bounds \eqref{eq:letterdecay} together. For an outside letter these bounds persist after forming composite insertions elsewhere by \eqref{eq:insert}. Indeed expansion at infinity in the outside position commutes with the internal coefficient extractions, since after removing the leading powers the factors involving the outside position are units at the internal collisions.

\begin{lemma}\label[lemma]{lem:detection}
Let $R$ be a linear combination of words of one weight $d$, possibly negative, with $l(A)\le L$ for its summands $A$. Let $e\in\tfrac12\Z_{\ge0}$. Suppose symmetry and \eqref{eq:letterdecay} hold for lists of letters of total weight at most $L+e$. If $\Phi(R,\ldots)=0$ for all lists of outside letters of total weight at most $\min(d,e)$, it vanishes for every list of outside letters of total weight at most $e$. For $d<0$ no initial vanishing is required. In fact, with $R$ at zero and outside letters $a_i$ of total weight $b\le\min(d,e)$, one need only test vanishing of the coefficients of
\[
           \prod_i z_i^{-2h_{a_i}-n_i},\qquad
           n_i\in\Z_{\ge0},\qquad \sum_i n_i=d-b ,
\]
in one fixed ordered expansion, for instance $|z_1|>\cdots>|z_k|>0$ for $k$ outside letters. This includes the empty list when $d=0$.
\end{lemma}

\begin{proof}
Induct on the total weight $b$ of the outside letters, in steps of $1/2$, starting with $b=0$. Every polar part on a diagonal between outside letters vanishes. In fact, the prescribed polar part replaces the two letters by negative words of strictly smaller total letter weight. The required coefficients therefore vanish by induction, also after forming $R$ at its separate position.

Place $R$ at zero. The only possible finite poles are now at the individual positions $z_i=0$, so the function is a Laurent polynomial. Its degree is $-d-b$. Each exponent is at most $-2h_{a_i}$ by the estimate at infinity, so every monomial has the indicated form. For $b>d$ there are none. Otherwise the tested coefficients exhaust the polynomial, whose expansion is independent of the order. With no outside letters the assertion follows from homogeneity.
\end{proof}

\subsection{The three-letter collision}

Here is the residue rule used also in Appendix~\ref{app:truncated}. For a rational function $H(x,y)$ with possible poles near the origin only on $x=0$, $y=0$ and $x=y$, we have
\begin{equation}\label{eq:localresrule}
 \Res_x\Res_y H-\Res_y\Res_x H
       =\Res_y\Res_{t}H(y+t,y).
\end{equation}
Take the innermost residue first, with the other variable fixed. Indeed moving the $x$-circle from inside the $y$-circle to outside it adds the pole at $x=y$. The argument works coefficientwise for vector-valued functions by clearing the three pole factors.

In both appendices we know the polar parts for collisions involving the first letter $a$. We want the coefficients for two other letters $b,u$. With $a,b,u$ at $z+x,z+y,z$ and the outside insertions suppressed, write $F^a$ for the function calculated with $a$ first. Write $F$ for the functions on smaller lists. Assume that the polar parts for $a$ with $u$ and with $b$ are given by inserting $P_j(a,u)$ and $P_j(a,b)$, respectively, in these smaller functions.

For $p,s\ge0$ put
\begin{equation}\label{eq:trirel}
 R_{p,s}=a_p P_s(b,u)-b_s P_p(a,u)
             -\sum_{j=0}^p\binom pj P_j(a,b)_{p+s-j}u .
\end{equation}
The outer products are formal words. Allow also $s=-1$ when a value $P_{-1}(b,u)$ for the constant term is supplied, as in Appendix~\ref{app:truncated}. Then
\begin{equation}\label{eq:collisionerror}
 [x^{-p-1}]\Big(F(a(z+x),P_s(b,u)(z),\ldots)
             -[y^{-s-1}]F^a\Big)
       =F(R_{p,s}(z),\ldots).
\end{equation}
Indeed the first expression in parentheses gives the first term of \eqref{eq:trirel}. For the second use \eqref{eq:localresrule} on $x^p y^s F^a$. Taking the $x$-residue first at $0$ gives $b_s P_p(a,u)$. At $x=y$ expand $(y+t)^p$ to get the binomial sum. This uses no prescription for the collision of $b,u$. When that collision is also prescribed, the left side is zero. Conversely, vanishing of the insertions on the right for all $p\ge0$ settles the entire polar part at $x=0$.

\emph{The scalar collision tests.}
For every ordered triple put $D=h_a+h_b+h_u$. For $p,s\ge0$ the weight of $R_{p,s}$ is $d=D-p-s-2$, and its summands have total letter weight at most $D-1$. For $d\ge0$ test the vanishing of the coefficients in \cref{lem:detection} for $R_{p,s}$ at zero against all outside lists of total weight at most $d$. In a realization the commutator formula gives $R_{p,s}=0$, so these tests are necessary.

Here is the precise calculation, including the order of the letters before symmetry has been proved. In each outer product in \eqref{eq:trirel} one input is a single letter, respectively $a,b,u$. Put that letter first in \eqref{eq:spherealgorithm}, even when it is the right input, and retain only terms pairing it with a letter of the other input. Keep the remaining letters in their given order. Then make the internal extractions and take the indicated outside coefficients. These are polynomial tests since the denominators of the rational functions are independent of the input coefficients.

Indeed the omitted terms are regular in the difference of the two input positions. Their kernels involve an outside position. After expanding the other input, differences within it are independent of its common translation and all differences with outside positions are units at the collision. Such terms contribute nothing since the outer indices $p,s,p+s-j$ are nonnegative. The insertion of $P_s$, $P_p$ or $P_j$ in \eqref{eq:trirel} has already reduced the letter weight from $D$ to at most $D-1$. Each retained term uses one further prescribed polar product. With the outside letters included, the functions needed on the right of the recursion therefore have total letter weight at most
\[
                        D-2+d\le 6N-4 .
\]

\subsection{Propagation of the tests}

Induct on total letter weight $B$, in steps of $1/2$, starting above $2N$.

\emph{The collision identity at the new weight.}
Keep $D,d$ as above. For a triple in a list of total weight $B$, the functions for inserting $R_{p,s}$ and the remaining letters use total letter weight at most $D-1+B-D=B-1$. Hence they are symmetric by induction and the order chosen in the scalar tests computes the actual coefficients. Apply \cref{lem:detection} with $L=D-1$ and $e=B-D$. For $d\ge0$ we only need the tests with outside weight at most $\min(d,B-D)$. On these lists the unshortened recursion already lies within the induction hypothesis, so discarding its regular terms gives exactly the tested coefficients. For $d<0$ none are needed. Thus $R_{p,s}$ has zero insertion against the entire outside list.

\emph{Collisions away from the first letter.}
Compute $\Phi_a$ by \eqref{eq:spherealgorithm} with $a$ first. It is independent of the order of the remaining letters by induction. For two of these letters $b,u$ use the positions above. Compare, for $s\ge0$,
\[
 [y^{-s-1}]\Phi_a
 \qquad\text{and}\qquad
 \Phi(a(z+x),P_s(b,u)(z),\ldots)
\]
as rational functions of $x$. Both vanish at infinity, the first by partial fractions and the second by \eqref{eq:letterdecay} on smaller lists. The polar parts at the other outside letters agree by disjoint fusions on smaller lists. At $x=0$ the polar parts agree by \eqref{eq:collisionerror} and the vanishing just proved. Thus the two functions agree.

\emph{Symmetry.}
Compare $\Phi_a$ and $\Phi_b$ with two different first letters. All their polar parts agree except possibly at $z_a=z_b$. Indeed for a collision involving just one of $a,b$, take that letter first in the ordered pair. The recursion bounds the remaining pole in each function by $\lfloor h_a+h_b\rfloor$. Thus
\[
                  (z_a-z_b)^{\lfloor h_a+h_b\rfloor}
                         (\Phi_a-\Phi_b)
\]
is a polynomial. Its degree is negative since $B>2N$. Hence it vanishes. This proves symmetry and gives every ordered polar part by the recursion.

\emph{Decay.}
Fix a position $z_a$ and take a coefficient of $z_a^{-j}$ at infinity with $j<2h_a$. Its only possible poles are collisions of the other letters. At each of those collisions the polar parts vanish by \eqref{eq:letterdecay} on the smaller lists obtained by fusion. Thus the coefficient is a polynomial of degree $j-B<0$, so it is zero. This completes the induction.

\subsection{Construction of the simple VOA}

\begin{proof}[Completion of the proof of \cref{thm:finitecheck}]
Assume the tests hold. Form the vector space of words modulo the words, or linear combinations of words, giving zero insertion against every list of outside letters. Use homogeneous relations. Relations in different weights separate by homogeneity. By \eqref{eq:insert} a zero insertion remains zero against arbitrary outside words, so all mode products are well defined on this quotient. By \cref{lem:detection} negative weights vanish, since for each word and each outside list the lemma applies with the corresponding bounds. In weight zero the value with no outside letters suffices, so this weight is the line spanned by $\vac$, which has value one. Lower truncation follows from the grading.

Vacuum, creation and translation follow from omission of a vacuum and Taylor expansion at a generic position. In particular $\Phi((TA)(z),\ldots)=\partial_z\Phi(A(z),\ldots)$ gives the translation operator. For the component Jacobi identity take words $A,B,C$ at $z+x,z+y,z$ and any outside letters. Multiply their function by $x^m y^n(x-y)^r$ for integers $m,n,r$. Apply \eqref{eq:localresrule}. With the three expansions of \eqref{eq:insert} it gives

\begin{align*}
 \sum_{i\ge0}\binom mi(A_{r+i}B)_{m+n-i} C
 =\sum_{i\ge0}(-1)^i\binom ri
   \big(A_{m+r-i}(B_{n+i}C)-(-1)^r B_{n+r-i}(A_{m+i}C)\big)
\end{align*}
against all outside letters, hence in the quotient. Each sum is finite by lower truncation. This proves the vertex algebra axioms.

The prescribed polar parts give the required products on the generators. Thus \eqref{eq:stress} yields the Virasoro relations at $c$ by the commutator formula. Also $\omega_0=T$ and $\omega_1$ is the grading operator on the whole space by their commutators with the generating modes and their actions on the vacuum. By \compref{lem:negativewords}{43}{Lemma~I.5.10}\textup{(2)}, negative words span the quotient. There are only finitely many negative words in each weight. This gives the required grading with finite-dimensional pieces.

To prove simplicity, take a nonzero ideal. It is graded since it is stable under $\omega_1$. A nonzero homogeneous class in it has a nonzero insertion against some list of letters by the definition of the quotient. Expand the letters successively towards this class, starting with the innermost in a chosen order. Some coefficient is nonzero and is the value of a product of modes of the letters on the class with no outside letters. By homogeneity this is a nonzero multiple of the vacuum in weight zero. Thus every nonzero ideal contains the vacuum. In any simple realization the common kernel of all outside evaluations is an ideal by \eqref{eq:insert} and does not contain the vacuum. Thus its word relations are exactly the zero insertions. This proves uniqueness.

Finally, for words of weight $d\ge0$ the relations are computable by testing lists of total weight at most $d$ by \cref{lem:detection}, taking $e$ arbitrary. For a finite list of words these are finite linear systems after clearing denominators. Use a basis among the negative words, then the same tests for the coordinates of any mode product in this basis. For integral letter weights, $L(1)V_1=0$ gives the normalized invariant form by \cite[Theorem 3.1]{LiForm}, and \compref{eq:contract}{11}{(I.2.2)} computes it. Explicitly, for $a,u$ of equal weight $r$ we have $(a,u)\vac=(-1)^r\sum_{j=0}^r(L(1)^ja)_{2r-j-1}u/j!$.
\end{proof}

\section{A finite test for truncated modules}\label{app:truncated}

We give the test used in \cref{sec:arithmetic}. In this appendix a module is a $\Z_{\ge0}$-graded weak module, with modes acting in their prescribed degrees. The grading need not be given by $L(0)$. A truncation at $N$ records the spaces of levels $0,\ldots,N$ and the maps of the generating modes between them. We want to test whether these data occur in an actual module.

Let $V$ be a nontrivial simple $C_2$-cofinite VOA of CFT type. Fix a homogeneous set $X$ containing $\omega$ such that $\{\vac\}\cup X$ represents a basis of $R_V$. Take an integer $B\ge2$ bounding the weights $h_a$ of the letters $a\in X$. Assume we have a finite presentation on these generators with homogeneous relations of weights in $[0,2B]$ and total letter weights at most $2B$. Such data are available by \cref{prop:presentation}. Indeed take $D=\dim R_V$, $B\ge B_D$ as in \compref{eq:BD}{43}{(I.5.13)} and representatives with $L(1)X\subseteq\C\vac$ as in the construction of $P_N$. Then $H_D\le2B$, so the cutoff in \eqref{eq:actualcut} is $2B$. The proof below uses the presentation and the bound $B$ but does not otherwise require quasi-primarity.

\begin{theorem}\label{thm:modtest}
Fix $V,X,B$ as above and an integer $N\ge0$. Given vector spaces $T_0,\ldots,T_N$ and maps
\[
       A^a_{kl}:T_l\longrightarrow T_k
             \qquad(a\in X,\ 0\le k,l\le N),
\]
there are finite polynomial tests for the existence of a module $M$ with $M(l)=T_l$ for $0\le l\le N$ and
\begin{equation}\label{eq:truncmode}
              a_{h_a+l-k-1}|_{T_l}=A^a_{kl}.
\end{equation}
Each test is an identity between finite linear combinations of compositions of the given maps and identity maps. Thus no bases or dimension bounds on the $T_l$ are needed to state the tests. They use rational functions on lists of letters of total weight at most
\[
 \begin{aligned}
     &B\big(B+3+W_N(3B-1)\big),\\
      Q_N&=\lfloor\sqrt{8N+1}\rfloor,\qquad
      W_N(d)=\min\{d+Q_N,\ N+\lfloor\sqrt{4(d+N)+1}\rfloor\}
 \end{aligned}
\]
for the presentation specified above. The coefficients in the tests can be calculated using the presentation and products of $V$ in finitely many weights. For data passing the tests there is a module generated by the given spaces in which every nonzero graded submodule meets their sum nontrivially. Among modules with these two properties it is unique up to an isomorphism fixing the given spaces. When the $T_l$ are finite-dimensional, over a number field containing the input coefficients one can compute bases and mode maps of this module in any specified levels.
\end{theorem}

\subsection{The rational functions to test}

We order lists of letters by the pair
\[
        \left(\sum_i h_{a_i},\,\#\{i\}\right)
\]
in lexicographic order, counting repetitions. For a word in the sense of Appendix~\ref{app:ope} use the list of its letters, omitting the vacuum. Thus the first entry is $l(A)$ for a word $A$ and does not count mode indices. We use the term \emph{smaller list} with respect to this ordering.

For each $a,b\in X$ choose expressions $P_j(a,b)$ for $a_j b$ in words, for $j\ge-1$. Every summand is to have weight $h_a+h_b-j-1$ and a smaller list than $a,b$. For $j\ge0$ take negative strings as before, with $P_j=0$ for $j\ge h_a+h_b$. For $j=-1$ first take the representative modulo $C_2(V)$, a linear combination of single letters. The difference is a sum of $u_{-2}v$ with $\wt u+\wt v=h_a+h_b-1$. Expressing $u,v$ by negative strings gives the required strict decrease. This use of the entire basis of $R_V$ will give a zero at each collision between two outside letters in \cref{lem:moddetect}.

For a list with positions $z_i$, let $F_{kl}$ be a rational function with values in $\operatorname{Hom}(T_l,T_k)$. The intended function is the matrix of the product of fields, acting on $T_l$ with output projected to $T_k$. We specify the recursion below. The empty list has $F_{ll}=1_{T_l}$ and $F_{kl}=0$ for $k\ne l$. Omit the vacuum and form composite insertions by \eqref{eq:insert} with $F_{kl}$ in place of $\Phi$. Use also the normalization
\[
                 G_{kl}=\left(\prod_i z_i^{h_i}\right) F_{kl},
\]
where $h_i$ is the weight of the word inserted at $z_i$. In composite insertions we first use \eqref{eq:insert} on the unnormalized function, then normalize. All rational functions have poles only at zero, infinity and the diagonals. Disjoint insertions commute as in Appendix~\ref{app:ope}.

For every list of letters we want three conditions.
\begin{enumerate}
 \item The functions are symmetric under simultaneous permutation of letters and positions.
 \item For any ordered pair $a,b$ at $w+x,w$, respectively,
 \begin{equation}\label{eq:moddiag}
  [x^{-j-1}]F_{kl}(a(w+x),b(w),\ldots)
       =F_{kl}(P_j(a,b)(w),\ldots)\qquad(j\ge-1).
 \end{equation}
 \item For a letter $a$ at $z$ the powers in $G_{kl}$ are at least $-l$ at zero and at most $k$ at infinity. For $0\le t\le N$ we have
 \begin{align}
  [z^{t-l}]_0 G_{kl}(a(z),\ldots)&=G_{kt}(\ldots)A^a_{tl},\notag\\
  [z^{k-t}]_\infty G_{kl}(a(z),\ldots)&=A^a_{kt}G_{tl}(\ldots).
       \label{eq:modends}
 \end{align}
\end{enumerate}

These conditions are necessary. In a module, locality makes the differently ordered products expansions of a common rational function between fixed grades. Indeed multiply by $\prod_{i<j}(z_i-z_j)^{h_i+h_j}$ so that the factors can be permuted. Putting any specified field innermost bounds its powers below, and putting it outermost bounds them above, giving a Laurent polynomial. Associativity gives \eqref{eq:moddiag}, including the constant term. Equations \eqref{eq:modends} follow by taking the innermost or outermost mode.

There is at most one choice of the functions. Distinguish a first letter $a$ at $z$ and write $I$ for the remaining list with letters $a_i$ at $z_i$. In formulas with $I$ we retain the indicated positions. Define
\begin{align}
 G^a_{kl}(z,I)
 &=\sum_{t=0}^{l} z^{t-l}G_{kt}(I)A^a_{tl}
     +\sum_{t=0}^{k-1} z^{k-t} A^a_{kt}G_{tl}(I)\notag\\
 &\quad+\sum_{i\in I}\sum_{r\ge1}
       \left(\left(\frac{z-z_i}{z_i}\right)^{-r}-(-1)^r\right)
               C_{i,r},\label{eq:modrec}\\
 C_{i,r}
 &=\sum_{j\ge r-1}\binom{h_a}{j+1-r}
       G_{kl}\big(P_j(a,a_i)(z_i),I\setminus\{i\}\big).\notag
\end{align}
The superscript in $G^a$ specifies the distinguished letter. The coefficient of $(z-z_i)^{-r}$ is $z_i^r C_{i,r}$, as required by \eqref{eq:moddiag} after expanding $z^{h_a}$ at $z_i$. The subtraction of $(-1)^r$ makes the double sum in \eqref{eq:modrec} vanish at $z=0$. This sum is bounded at infinity. Thus the formula gives precisely the polar parts for $a$ first and the part of \eqref{eq:modends} with exponents $-l,\ldots,0$ at zero and $1,\ldots,k$ at infinity. These conditions together with the two bounds on powers give uniqueness by partial fractions. The sums are finite and use only smaller lists. One obtains $F^a$ by removing the normalizing factors. In particular $G^a$ is homogeneous of degree $k-l$ under simultaneous scaling, by induction.

Put $L=B+3+W_N(3B-1)$. Compute the functions by \eqref{eq:modrec}, using the first letter of each ordered list, and test conditions (1)--(3) for total letter weight at most $BL$. Once symmetry is known we can put either letter of a pair first in \eqref{eq:modrec}. This gives all the polar parts in \eqref{eq:moddiag}, leaving only its constant term to test for each ordered pair. The following additional tests are needed for the defining relations of $V$. For each relation $R$ of nonnegative weight, require
\begin{equation}\label{eq:modrels}
          F_{kl}(R(w),I)=0
      \quad\text{for all outside lists $I$ of length at most }B+W_N(2B).
\end{equation}
The total letter weight here is at most $2B+B(B+W_N(2B))\le BL$, including the insertion of $R$. They are polynomial after clearing the position denominators, which do not depend on the unknown maps.

\subsection{Bounds for simultaneous collisions}

We prove the two estimates used to propagate the tests. In their statements, conditions on smaller lists are imposed on \emph{all} lists smaller in the above ordering. By a bound for a rational function at a collision we mean a bound with the other positions generic.

\begin{lemma}\label[lemma]{lem:modcluster}
Suppose the diagonal polar parts and the two bounds on powers in (3) hold for a list, as do the equations in \eqref{eq:modends} for exponents $\le0$ at zero and $>0$ at infinity. Assume (1)--(3) on all smaller lists.
\begin{enumerate}
\item If a set of letters of weights $h_i$, $i\in J$, is placed at $w+\epsilon x_i$, with $w\ne0$ generic, the order of $F_{kl}$ at $\epsilon=0$ is at least $-\sum_{i\in J}h_i$.
\item Placing the same letters at $\epsilon x_i$, the powers of $\epsilon$ in $G_{kl}$ are at least $-l$ at zero and at most $k$ at infinity.
\end{enumerate}
The same assertions hold with homogeneous words in place of letters when the underlying lists satisfy these hypotheses.
\end{lemma}

\begin{proof}
Induct on the list. For a nonempty moving set $J$ distinguish a letter $a$ in it. The hypotheses give \eqref{eq:modrec} with this letter first by uniqueness of partial fractions. Each term uses a smaller list. We may thus use both bounds for the composite insertions on the right.

\emph{Collision away from the endpoints.}
The normalizing monomials are units at $w$. Removing $a$ in either of the first two sums improves the bound by $h_a$. In the last sum only $i\in J$ can give a pole in the kernel, of order at most $r$. In $C_{i,r}$ the two letters of weights $h_a,h_i$ have been replaced by a word of weight
\[
                 h_a+h_i-j-1\ \le\ h_a+h_i-r .
\]
This drop of at least $r$ offsets the pole. When $i\notin J$ the insertion is outside the moving set and the kernel is bounded. This proves \textup{(1)}.

\emph{Scaling to an endpoint.}
The diagonal kernels in \eqref{eq:modrec} are bounded at both endpoints, whether or not $z_i$ moves with $z$. For the first two sums the exponents given by induction, including the displayed power of $z$, are
\[
\begin{array}{c|cc}
 &\text{lower bound at zero}&\text{upper bound at infinity}\\ \hline
 z^{t-l}G_{kt},\ t\le l &(t-l)-t=-l &(t-l)+k\le k\\
 z^{k-t}G_{tl},\ t<k &(k-t)-l\ge-l &(k-t)+t=k .
\end{array}
\]
This gives \textup{(2)}.

\emph{Passing to words.}
At the same induction step first apply the bounds to the underlying letters. In \textup{(1)} scale the internal differences by $\epsilon$. Extracting the term of index $m$ in \eqref{eq:insert} then restores a factor $\epsilon^{m+1}$, exactly the change from $h_A+h_C$ to the weight of $A_m C$. In \textup{(2)} use relative coordinates. The normalized insertion of $A_m C$ at $z$ is the coefficient of $u^{-m-1}$ for the normalized insertions at $z(1+u),z$ after multiplication by $(1+u)^{-h_A}$. This extraction is independent of the scale. Both calculations commute with the scale expansion. Indeed after factoring out the scale from internal differences, their poles depend only on the relative positions, and factors involving other groups are units at each internal collision for generic positions. Iterating proves the word assertions.
\end{proof}

\emph{Counting zeros by scaling.}
Suppose a rational function of $n$ positions is regular and zero whenever two of them coincide at a generic point. Fix a center $c$. Move any $r$ positions to $c+\epsilon x_i$ and leave the others fixed. For generic choices, the $r(n-r)$ collisions between moving and fixed positions give distinct zeros in $\epsilon$. If the function is nonzero, its restriction is nonzero for generic choices, as is seen at $\epsilon=1$. Thus if the total pole order on the $\epsilon$-sphere is at most $A+rD$ for every $r$, with $A,D$ nonnegative integers, then
\[
                  r(n-r-D)\le A,\qquad
                  n\le D+\lfloor\sqrt{4A+1}\rfloor .
\]
Indeed, for $n>D$ use $r=\lfloor(n-D)/2\rfloor$, giving $\lfloor(n-D)^2/4\rfloor\le A$. Since an integer square is $0$ or $1$ modulo four, $(n-D)^2\le4A+1$. For vector-valued functions one can take a nonzero scalar component. In particular, when $c=0$ and the only possible poles are at zero and infinity, of order at most $N$ each, this gives $n\le Q_N$.

\begin{lemma}\label[lemma]{lem:moddetect}
Let $R$ be a linear combination of homogeneous words of weight $d$. Suppose (1)--(3) are valid on all underlying lists for inserting $R$ and an outside list $I$, for every $I$ in an initial segment of the ordering, and on all smaller lists. If $d<0$, the insertion is zero. For $d\ge0$ to prove vanishing throughout the segment it suffices to check vanishing for the lists $I$ in that segment of length at most $B+W_N(d)$.
\end{lemma}

\begin{proof}
For $d<0$ use \cref{lem:modcluster}(1) on $R$ at $w$ alone. Indeed the function with $R$ at $w+\epsilon x$ has positive order in $\epsilon$ for generic $w$.

For $d\ge0$ induct on the outside list. At each collision between two outside letters all polar coefficients and the constant coefficient in the unnormalized function vanish. By \eqref{eq:moddiag} they insert $P_j$ with $j\ge-1$, so the new outside lists are strictly smaller. The extractions for $R$ and the pair commute. Thus the normalized function is regular and zero on all these diagonals.

Let $w\ne0$ be the position of $R$. Apply the count twice to the normalized function of the $n$ outside positions. In each case the pole order at infinity is at most $N$ by \cref{lem:modcluster}\textup{(2)}. A fixed translation of the scaled positions does not affect this upper bound, since after removing the leading powers of $\epsilon$ all denominators are units in $\epsilon^{-1}$ for generic $x_i$.
\begin{itemize}
\item At $c=0$ the pole order at $\epsilon=0$ is at most $N$. Each moving letter can also reach $w$, giving at most $r$ poles of order at most $d+B$ by \cref{lem:modcluster}\textup{(1)}. Thus $A=2N$ and $D=d+B$ suffice.
\item At $c=w$ the moving letters collide with $R$ together. The order of the pole at $\epsilon=0$ is at most $d+rB$ by the same lemma. We take the displacement of $R$ to be zero, which keeps the scaled differences nonzero for generic distinct $x_i\ne0$. Each moving letter can also reach zero, giving at most $r$ poles of order at most $N$. Thus $A=d+N$ and $D=B+N$ suffice.
\end{itemize}
Taking the smaller bound gives $n\le B+W_N(d)$ for a nonzero function, as claimed.
\end{proof}

\subsection{Propagation in the presence of two module vectors}

Assume (1)--(3) have passed the finite tests. Fix a list of total weight greater than $BL$ and assume the conditions for all smaller lists. Write $m$ for its length. We have $m>L$ since every weight is at most $B$.

First distinguish $a$ at $z$. Even before symmetry, $G^a_{kl}$ has powers at least $-l$ at zero and at most $k$ at infinity when we scale any subset of the other positions. Indeed the diagonal kernels in \eqref{eq:modrec} are bounded at both endpoints in this scaling. Apply \cref{lem:modcluster}\textup{(2)} to the smaller lists, including the fused words in $C_{i,r}$. The initial level in the first sum is $t\le l$ and the final level in the second is $t<k$, as required.

We next verify \eqref{eq:moddiag} for a pair $b,u$ not containing $a$. Write $z=w+x$, and put $b,u$ at $w+y,w$. Compare
\begin{equation}\label{eq:modcompare}
 [y^{-s-1}] F^a_{kl}(a(w+x),b(w+y),u(w),\ldots)
 \quad\text{and}\quad
 F_{kl}(a(w+x),P_s(b,u)(w),\ldots)
\end{equation}
for $s\ge-1$. The second uses smaller lists, also for $s=-1$. Consider these functions in $z$ and multiply both by $z^{h_a}$. They have the same coefficients of nonpositive powers at zero and positive powers at infinity. Indeed, taking these coefficients for $a$ commutes with the collision away from the endpoints. The first two sums of \eqref{eq:modrec} then give the equality by \eqref{eq:moddiag} on the remaining letters. The polar parts at each remaining outside letter agree by the disjoint collisions on smaller lists.

At $x=0$ use \eqref{eq:collisionerror} on the unnormalized functions, now with $w$ as the collision point. The polar parts for $a$ are prescribed by \eqref{eq:modrec}. Thus for each $p\ge0$ we need only
\begin{equation}\label{eq:modjac}
             F_{kl}(R_{p,s}(w),I)=0 ,
\end{equation}
where $I$ is the list outside the triple and $R_{p,s}$ is given by \eqref{eq:trirel}. Every summand uses a smaller list than $a,b,u$. This is where we need the choice of $P_{-1}$ even when the total letter weight stays the same.

The weight of $R_{p,s}$ is $d=h_a+h_b+h_u-p-s-2\le3B-1$. Apply \cref{lem:moddetect} through the list $I$, since adjoining any summand of $R_{p,s}$ still gives a smaller list than the one under consideration. For $d<0$ we are done. Otherwise the longest outside list needed has
\[
                     B+W_N(d)\le B+W_N(3B-1)
\]
letters. The largest possible $d$ uses $p=0,s=-1$, so this count includes the constant term. Adding back the original triple gives at most $B+3+W_N(3B-1)=L$ letters of total weight at most $BL$, so the tests already give the prescribed collision of $b,u$, including its constant term. Equation \eqref{eq:collisionerror} now gives \eqref{eq:modjac} on all the required short lists. This completes the comparison at $x=0$, and partial fractions prove \eqref{eq:modcompare}.

To compare $G^a$ and $G^b$, regard their difference as a function of the $m-2$ other positions. All diagonal polar parts involving one of these positions agree. At a collision with $a$ or $b$ take that letter first in the ordered pair and use its prescribed polar part in one function and \eqref{eq:modcompare} in the other. At every collision between two of the $m-2$ positions, the difference also vanishes by the constant term of \eqref{eq:modcompare}. Thus there are no poles away from the endpoints. The count about zero forces equality since $m-2>Q_N$. Here $W_N(d)\ge W_N(0)=Q_N$ for $d\ge0$, since $\sqrt{8N+1}\le N+\sqrt{4N+1}$ (immediate for $N=0$ and by squaring for $N\ge1$). Permutations of the other letters were already allowed by induction on the right of \eqref{eq:modrec}. This proves symmetry and, by choosing a third letter first, all of \eqref{eq:moddiag}.

It remains to recover the coefficients in \eqref{eq:modends} omitted from the recursion. We may now use \cref{lem:modcluster}\textup{(2)} for the whole list. In either equation the difference between the two sides is regular and zero on every diagonal between remaining letters, by \eqref{eq:moddiag} through the constant term and the induction hypothesis after fusion.

Scale any subset of the remaining positions by $\epsilon$. In the equation at zero let $r=t-l>0$. To bound the coefficient of $z^r$ at $\epsilon=0$, put $z=\epsilon x$. The joint lower bound is $-l$ and extracting $[x^r]$ multiplies the desired coefficient by $\epsilon^r$, giving the lower bound $-l-r=-t$. At $\epsilon=\infty$ keep $z$ fixed, giving the upper bound $k$. For the equation at infinity use $r=k-t\le0$ and $z=\epsilon x$ at $\epsilon=\infty$. This gives upper bound $k-r=t$, with lower bound $-l$ at zero. These extractions commute with the scale expansions since after removing monomials the moving diagonals give factors $x-x_i$ in the joint scaling, and all remaining factors are units at the two expansion points. The right sides satisfy the same bounds by induction. Thus the count about zero applies to both differences in the $m-1>Q_N$ remaining positions. They vanish, completing the induction.

\subsection{The reconstructed module}

\begin{proof}[Completion of the proof of \cref{thm:modtest}]
If all $T_l$ vanish take the zero module. Otherwise the construction has two steps. We first show that the functions accept states of $V$ as insertions. We then use the functions to decide when two strings of modes on $\bigoplus_l T_l$ represent the same vector. Only the final computation of a basis will need the $T_l$ to be finite dimensional.

\emph{Inserting states of $V$.}
Divide the space of formal words by the homogeneous combinations whose insertions into every $F_{kl}$ vanish against arbitrary outside letters. Disjoint extractions show that they also vanish against outside words, so all products are well defined on the quotient. This is a vertex algebra by the construction in Appendix~\ref{app:ope}. Indeed \cref{lem:moddetect} kills negative weights, omission of the vacuum gives creation and translation, and \eqref{eq:localresrule} at three colliding positions gives Jacobi. The vacuum is nonzero by the empty functions.

By \eqref{eq:modrels} and \cref{lem:moddetect} all defining relations of $V$ vanish. The presentation therefore gives a homomorphism from $V$ onto this vertex algebra. It is injective by simplicity of $V$ and the nonzero vacuum. All insertions now depend only on the states in $V$.

\emph{Evaluating strings.}
Freely apply strings of modes of homogeneous states of $V$ to the $T_l$, with multilinearity. A string on $T_l$ has level $l$ plus the sum of its mode degrees. Its evaluation in $T_k$ is the coefficient of $\prod_i z_i^{-m_i-1}$ in $F_{kl}$ applied to the starting vector, for mode indices $m_i$ in the order of the string, with the outermost variable largest. By homogeneity only level $k$ contributes. Use the quotient rule
\[
   u=0\quad\Longleftrightarrow\quad
   \text{every further string on $u$ evaluates to zero in every $T_k$.}
\]
Here the further string may be empty. The subspace divided out is graded and stable under all modes by construction.

A string of negative level represents zero. In any evaluation scale its positions to zero together, keeping the further positions fixed. Its normalized coefficient would have degree less than $-l$, impossible by \cref{lem:modcluster}\textup{(2)}. Indeed expanding the inverse differences as geometric series first in the common scale and then in the relative positions gives the ordered expansion. This proves lower truncation.

To check module Jacobi insert two fields at $x,y$ between the original string and the further string. Take the prescribed coefficients in the other positions, from the largest inwards for the outer group and from the smallest outwards for the inner group. Each extraction then involves only finite sums and leaves possible denominator factors $x,y,x-y$. Apply \eqref{eq:localresrule} after multiplying by $x^m y^n(x-y)^r$. The two orders of the fields give the two products, and \eqref{eq:insert} at $x=y$ gives the iterate. Thus Jacobi holds in every evaluation. The vacuum acts as the identity, so we have a graded weak module.

The $T_l$ inject by empty evaluation. The first line of \eqref{eq:modends} at the innermost letter in any evaluation gives \eqref{eq:truncmode} when both levels are in $0,\ldots,N$. These spaces exhaust the indicated levels by \compref{lem:pathwords}{209}{Lemma~III.7.2}\textup{(1)}, since every string starting and ending in this range is a sum of paths staying there.

By the quotient rule every nonzero graded submodule meets the indicated levels. Conversely, in any module with this property generated by the given spaces, \eqref{eq:modrec} forces all evaluations. A nonzero homogeneous vector generates a submodule meeting the truncation and so has a nonzero evaluation after further modes. This gives exactly the same quotient, proving uniqueness.

\emph{One matrix for level $s$.}
Now suppose the $T_l$ are finite dimensional and fix their bases. For $s\ge0$ form a block matrix
\[
              E_s=\big(\operatorname{ev}_{T_k}(Q P v)\big)_{Q,(P,v)} .
\]
A column is a string $P$ of positive-degree modes of letters on a basis vector $v\in T_l$, ending at $s$. A row block is a string $Q$ of negative-degree modes of letters, starting at $s$ and stopping as soon as it reaches a level $k\in[0,N]$. Allow the empty string in either role when the starting level already equals the required output level. The total increase is at most $s$ and the total decrease at most $s$. Both lists are finite since a letter and a degree determine the mode.

The columns span level $s$ by \compref{lem:pathwords}{209}{Lemma~III.7.2}\textup{(1)}. In an ordered string the lowering and level-preserving modes act first, within the given truncation. The row blocks separate this level by the same ordering. Indeed any further string ending in the truncation can first be ordered, and in each surviving term the lowering modes must reach the truncation before any raising mode acts. Thus the relations among the proposed vectors are exactly $\ker E_s$. Independent columns give a basis. For any mode product compute the same row evaluations at its output level and solve in that basis. The entries and the linear algebra use only the field of the input.
\end{proof}

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\noindent\textbf{Funding.} This research received no funding.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Use of generative AI.} The author used ChatGPT Astra6.3 to assist with mathematical arguments, computations, literature searches, and the preparation and revision of the manuscript. For the second version of the original preprint, OpenAI Codex assisted with new arguments, source checks, computations and editing. OpenAI Codex also assisted in dividing that preprint into articles, revising arguments and exposition, and preparing the present manuscript. The author has not yet been able to understand this paper.

\renewcommand{\bibpreamble}{%
\noindent For works listed with an arXiv identifier, references to numbered statements, equations and pages use the version indicated here.\par\smallskip}


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\raggedright
\bibitem{ABD}
T. Abe, G. Buhl, C. Dong, Rationality, regularity, and $C_2$-cofiniteness, Trans. Amer. Math. Soc. 356 (2004) 3391--3402, \arx{math/0204021v1}.

\bibitem{BCPT}
J. Berean-Dutcher, C. C\'ordova, J. Parra-Martinez, R. Tuddenham, Computing $F$-symbols from modular data, \arx{2611.24753v1}.

\bibitem{CM}
S. Carnahan, M. Miyamoto, Regularity of fixed-point vertex operator subalgebras, \arx{1603.05645v4}.

\bibitem{CKL}
T. Creutzig, S. Kanade, A.R. Linshaw, Simple current extensions beyond semi-simplicity, Commun. Contemp. Math. 22 (2020) 1950001, \arx{1511.08754v1}.

\bibitem{DB}
A. Davydov, T. Booker, Commutative algebras in Fibonacci categories, \arx{1103.3537v1}.

\bibitem{CMSY}
T. Creutzig, R. McRae, K. Shimizu, H. Yadav, Commutative algebras in Grothendieck--Verdier categories, rigidity, and vertex operator algebras, \arx{2409.14618v2}.

\bibitem{CKM}
T. Creutzig, S. Kanade, R. McRae, Tensor categories for vertex operator superalgebra extensions, Mem. Amer. Math. Soc. 295 (2024), no. 1472, \arx{1705.05017v2}.

\bibitem{DMNO}
A. Davydov, M. M\"uger, D. Nikshych, V. Ostrik, The Witt group of non-degenerate braided fusion categories, J. Reine Angew. Math. 677 (2013) 135--177, \arx{1009.2117v2}.

\bibitem{DSK}
A. De Sole, V.G. Kac, Freely generated vertex algebras and non-linear Lie conformal algebras, Comm. Math. Phys. 254 (2005) 659--694, \arx{math-ph/0312042v3}.

\bibitem{DJZ}
L. Ding, W. Jiang, W. Zhang, Zhu's algebra of a $C_1$-cofinite vertex algebra, \arx{1508.06351v1}.

\bibitem{Dong}
C. Dong, Introduction to vertex operator algebras I, \arx{q-alg/9504017v1}.

\bibitem{DJrat}
C. Dong, C. Jiang, Bimodules and $g$-rationality of vertex operator algebras, Trans. Amer. Math. Soc. 360 (2008) 4235--4262, \arx{math/0607758v1}.

\bibitem{DLMAn}
C. Dong, H. Li, G. Mason, Vertex operator algebras and associative algebras, J. Algebra 206 (1998) 67--96, \arx{q-alg/9612010v2}.

\bibitem{DMG}
C. Dong, G. Mason, On quantum Galois theory, Duke Math. J. 86 (1997) 305--321, \arx{hep-th/9412037v1}.

\bibitem{DMC}
C. Dong, G. Mason, Quantum Galois theory for compact Lie groups, J. Algebra 214 (1999) 92--102, \arx{math/9804103v1}.

\bibitem{DMRank}
C. Dong, G. Mason, Rational vertex operator algebras and the effective central charge, Int. Math. Res. Not. 2004 (2004) 2989--3008, \arx{math/0201318v1}.

\bibitem{DMShift}
C. Dong, G. Mason, Shifted vertex operator algebras, Math. Proc. Cambridge Philos. Soc. 141 (2006) 67--80, \arx{math/0411526v1}.

\bibitem{DSW}
C. Dong, K. Sun, H. Wang, Holomorphic integer-graded vertex operator superalgebras are purely even, \arx{2611.12417v1}.

\bibitem{DGNO}
V. Drinfeld, S. Gelaki, D. Nikshych, V. Ostrik, On braided fusion categories I, \arx{0906.0620v2}.

\bibitem{EMS}
J. van Ekeren, S. M\"oller, N.R. Scheithauer, Construction and classification of holomorphic vertex operator algebras, J. Reine Angew. Math. 759 (2020) 61--99, \arx{1507.08142v3}.

\bibitem{ENO1}
P. Etingof, D. Nikshych, V. Ostrik, On fusion categories, Ann. of Math. (2) 162 (2005) 581--642, \arx{math/0203060v11}.

\bibitem{ENO}
P. Etingof, D. Nikshych, V. Ostrik, Weakly group-theoretical and solvable fusion categories, \arx{0809.3031v2}.

\bibitem{FZ}
I. Frenkel, Y. Zhu, Vertex operator algebras associated to representations of affine and Virasoro algebras, Duke Math. J. 66 (1992) 123--168.

\bibitem{GKvac}
M. Gorelik, V. Kac, On simplicity of vacuum modules, \arx{math-ph/0606002v2}.

\bibitem{HT}
T. Hagge, M. Titsworth, Geometric invariants for fusion categories, \arx{1509.03275v1}.

\bibitem{HA}
Y.-Z. Huang, Associative algebras and the representation theory of grading-restricted vertex algebras, Commun. Contemp. Math. 26 (2024) 2350036, \arx{2009.00262v4}.

\bibitem{HIO}
Y.-Z. Huang, Associative algebras and intertwining operators, Comm. Math. Phys. 396 (2022) 1--44, \arx{2111.06943v2}.

\bibitem{HDiff}
Y.-Z. Huang, Differential equations and intertwining operators, Commun. Contemp. Math. 7 (2005) 375--400, \arx{math/0206206v3}.

\bibitem{HKL}
Y.-Z. Huang, A. Kirillov, Jr., J. Lepowsky, Braided tensor categories and extensions of vertex operator algebras, Comm. Math. Phys. 337 (2015) 1143--1159, \arx{1406.3420v1}.

\bibitem{HL2}
Y.-Z. Huang, J. Lepowsky, A theory of tensor products for module categories for a vertex operator algebra, II, Selecta Math. (N.S.) 1 (1995) 757--786, \arx{hep-th/9309159v2}.

\bibitem{KatzP}
N.M. Katz, $p$-adic properties of modular schemes and modular forms, in: Modular Functions of One Variable III, Lecture Notes in Math. 350, Springer, Berlin, 1973, 69--190.

\bibitem{LiForm}
H. Li, Symmetric invariant bilinear forms on vertex operator algebras, J. Pure Appl. Algebra 96 (1994) 279--297.

\bibitem{LiFusion}
H. Li, Determining fusion rules by $A(V)$-modules and bimodules, J. Algebra 212 (1999) 515--556.

\bibitem{LiReg}
H. Li, Regular representations of vertex operator algebras, Commun. Contemp. Math. 4 (2002) 639--683, \arx{math/9908108v1}.

\bibitem{LiFil}
H. Li, Abelianizing vertex algebras, Comm. Math. Phys. 259 (2005) 391--411, \arx{math/0409140v1}.

\bibitem{LiBim}
H. Li, Regular representations and $A_n(V)$-$A_m(V)$ bimodules, J. Pure Appl. Algebra 227 (2023) 107347, \arx{2205.05481v1}.

\bibitem{MasLat}
G. Mason, Lattice subalgebras of strongly regular vertex operator algebras, \arx{1110.0544v1}.

\bibitem{McOrb}
R. McRae, On the tensor structure of modules for compact orbifold vertex operator algebras, \arx{1810.00747v5}.

\bibitem{McTensor}
R. McRae, Deligne tensor products of categories of modules for vertex operator algebras, \arx{2304.14023v1}.

\bibitem{Nat}
S. Natale, The core of a weakly group-theoretical braided fusion category, \arx{1704.03523v1}.

\bibitem{Ostr3}
V. Ostrik, Pre-modular categories of rank 3, Mosc. Math. J. 8 (2008) 111--118, \arx{math/0503564v2}.

\bibitem{SGAone}
M. Raynaud, G\'eom\'etrie alg\'ebrique et g\'eom\'etrie analytique, Expos\'e XII in A. Grothendieck (dir.), Rev\^etements \'etales et groupe fondamental (SGA 1), Lecture Notes in Math., vol. 224, Springer, 1971, \arx{math/0206203v2}.

\bibitem{Parent}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type, \href{https://hexagonmath.org/2612.07761v2}{Hexagon 2612.07761v2}.

\bibitem{ShenI}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type I: Bulk genera, character vectors and deformations over local rings, companion manuscript.

\bibitem{ShenII}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type II: Generation in the holomorphic case and reconstruction from low weights, companion manuscript.

\bibitem{ShenIII}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type III: Modular data, finiteness criteria and twisted modules, companion manuscript.

\bibitem{Stacks}
The Stacks Project Authors, The Stacks Project, \href{https://stacks.math.columbia.edu/tag/00IP}{Tag 00IP}, \href{https://stacks.math.columbia.edu/tag/02H6}{Tag 02H6}, \href{https://stacks.math.columbia.edu/tag/04GG}{Tag 04GG} and \href{https://stacks.math.columbia.edu/tag/055U}{Tag 055U}.

\bibitem{SY}
J. Sun, R. Yang, Regularity of vertex operator algebras and their fixed-point subalgebras, \arx{2612.16197v1}.
\end{thebibliography}
\end{document}